\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks,pdfauthor={Zhonghan Wang},pdftitle={Algebraic degrees of connectivity changes on isospectral Jacobi paths}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\cO}{\mathcal O}
\newcommand{\eps}{\varepsilon}

\newcommand{\Q}{\mathbb Q}

\newcommand{\TT}{\mathcal T}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\title{Algebraic degrees of connectivity changes\\on isospectral Jacobi paths}
\author{Zhonghan Wang}
\date{\small\href{https://orcid.org/0009-0005-0318-3804}{ORCID 0009-0005-0318-3804}}
\allowdisplaybreaks
\begin{document}
\maketitle
\begin{abstract}
On the space of tridiagonal real symmetric matrices with nonnegative off-diagonal entries and prescribed simple spectrum, consider the sum of squares of the edges. We determine the largest degree of an energy at which the components of nearby levels change, over rational spectra. The answer uses two consecutive generic complex counts. The proof distinguishes a real merger from a stationary value, proves arithmetic transitivity after labelling the eigenvalues, and excludes escaping points of equal energy by a second valuation on leading coefficients. A finite quotient computation gives the counts. Their exponential generating function controls both the exponential rate and a summability bound. We obtain degrees $24,304,5355$ in sizes four through six and a lower bound of $46926$ in size seven.
\end{abstract}

\section{Degrees of real events}
Fix a list of distinct real eigenvalues. The symmetric tridiagonal
matrices with this spectrum have a rich topology \cite{Tomei}.
Inside the chamber with nonnegative edges, cut edges give a natural
stratification by shorter paths. We study a filtration of this chamber
by the total squared edge length. Even when the eigenvalues are all
rational, the level at which two components join can have large
algebraic degree. How large can one such degree be? A count of critical
points alone leaves three difficulties. Several points can have the
same value, a complex value need not occur as a real merger, and
special spectra can have nongeneric critical sets.

\subsection{Definitions}
Write $x_1,\ldots,x_n$ for the diagonal of $J$, $b_i$ for the square of its off-diagonal entry on edge $i$, and $E=\sum b_i$. The real model takes $\sqrt{b_i}\ge0$. The diagonal is unrestricted. A common translation of the diagonal and spectrum preserves the problem. At an energy $s$ in the image call an \emph{event} a failure of bijectivity on path components of at least one inclusion
\[
 E^{-1}(s\pm\eta)\longrightarrow E^{-1}[s-\eta,s+\eta]
\]
for all sufficiently small positive $\eta$. We include the extremes. Use distinct rational eigenvalues and let $D_n$ be the largest degree over $\Q$ of one event. A regular rational linear pencil detecting that number as a finite eigenvalue has size at least this degree, attained by a companion matrix. This convention imposes no requirement to encode all events simultaneously.

Over $K=\Q(\lambda_1,\ldots,\lambda_n)$ with independent labelled roots count full-support (all $b_i\ne0$) critical points in $(x,b)$, without edge signs, with orientation retained. Write $F_n$ for this number, $M_n$ for its reversal-fixed part, $C_n=F_n-M_n$ and $R_n=C_n/2$. Call reversal-fixed points \emph{mirrors} and call a full-support
critical point \emph{with nonconstant diagonal} outside that fixed locus
\emph{ordinary}. For generic spectra in sizes at least three the
constant diagonal is excluded automatically by symmetry of its spectrum
about its mean. In the total space this exclusion is essential.
Criticality here means stationarity along a fixed
spectrum. The counts below are geometric point counts. We will show
that
\[
 M_n=\binom n{\lfloor n/2\rfloor}/(1+\mathbf1_{2\mid n}),\qquad
 F_1=1,\quad F_2=1,\quad F_3=3 .
\]
\begin{theorem}\label{main}
For $n\ge4$,
\[
 D_n=\max\{R_n,R_{n-1}\}.
\]
The nonfixed full-support points form one arithmetic orbit over $K$, and each of their energies has exactly two such preimages, exchanged by reversal. Each of the two terms with $R_j>0$ can be attained by real events, possibly at different spectra. For $n\le3$, $D_n=1$.
\end{theorem}
\begin{theorem}\label{growth}
There is a finite $\alpha\ge21/10$ with
$\lim (D_n/n!)^{1/n}=\alpha$ and
$\sum_{n\ge1} D_n/(n!\alpha^n)<\infty$.
\end{theorem}

\begin{theorem}\label{numbers}
The finite computations in Section~8 and Appendices~A--C give
\[
  D_4=24,\quad D_5=304,\quad D_6=5355,\qquad D_7\ge46926,
  \qquad 3.001004<\alpha\le1210/147.
\]
\end{theorem}

\subsection{Context and method}
Endpoint spectral measures give coordinates for an irreducible
Jacobi matrix. The extension to charts meeting reducible matrices
is developed in \cite{LST}. We use Hankel determinants in the interior
and glue critical loci along cuts. On the real positive mirror
locus the spectrum already determines the matrix
\cite[Lemma 3.2]{GTVZ}. In the complex count all generic parity
splittings have to be retained. The algebraic degree of polynomial
optimization counts critical points under genericity hypotheses
\cite{NR}. In the present problem the objective is fixed, the
constraints share a determinant, and the degree is taken over the
field of \emph{labelled} roots. In particular the compulsory pairing
by reversal affects the answer even before the real question is asked.

On the full real symmetric isospectral orbit Chen \cite[Sections III--IV and VI]{Chen}
studies adjacency of attraction regions for the diagonal potential
$\Psi=\sum_i x_i^2/2$. That analysis assumes distinct means for disjoint
nonempty subsets of the spectrum. On a path $E=\tr(J^2)/2-\Psi$.
The ambient equilibrium condition $[J,\diag(x)]=0$ would force
$x_i=x_{i+1}$ on every nonzero edge. Our ordinary points are
critical only under the path constraint. Even on that constrained
space the question concerns maps of level components and makes no choice of gradient flow.

A different objective on isospectral Jacobi matrices is the squared
diagonal norm of the resolvent \cite{PT}. There is a useful connection.
For large $z$ the coefficient of $z^{-4}$ in the sum of squares of
the diagonal entries of $(zI-J)^{-1}$ is
$\sum x_i^2+2\tr J^2=3\tr J^2-2E$.
Our problem concerns connectivity for this coefficient, whereas
\cite{PT} studies minimization at a fixed spectral parameter.

Sections 2 and 3 analyze the stationarity equations at fixed squared
edges and then label the roots. Section 4 constructs a real saddle
by bringing two endpoint frequencies together. A local expansion
distinguishes the interior permutations, but says nothing directly
about competing solutions at infinity. Section 5 uses the spectral
gradient of the critical value to control their endpoint weights.
Section 6 gives two finite counting procedures. Its upper bound
uses a logarithmic critical-point calculation, related to the method
of \cite{ML}, with a pole of order two and a cyclic mixed-volume
identity of Postnikov \cite{post}. The inequalities of that section
allow us to absorb all the cut faces into the two terms in
Theorem~\ref{main}. Section 7 treats specialization and exponential
growth. Those proofs are independent of the five- and six-vertex
enumerations. Section 8 and the appendices address the numerical
statements separately.

\section{Stationarity and fixed edges}

We use $P_{i:j}=\det(wI-J_{i:j})$, with the empty determinant equal to
one. Write $P=P_{1:n}$ and set
\[
 N=\sum_{i=1}^{n-1} b_i(x_i-x_{i+1})P_{1:i-1}P_{i+2:n},
 \qquad W_i=b_{i-1}-b_i,\qquad b_0=b_n=0 .
\]
A subscript on $N$ restricts this definition to a subpath, with the
exterior edges omitted. We work algebraically with all $b_i\ne0$.
Square roots of the $b_i$ can be chosen locally. Changing their signs
conjugates $J$ by a diagonal sign matrix.

\subsection{Endpoint weights and the critical ideal}
For simple labelled spectrum let $[w_1:\cdots:w_n]$ be the projective
left spectral weights, given by the first diagonal entries of the
spectral projectors. Define $T_0=1$ and
\[
 T_j=\sum_{|I|=j}w_I\Delta_I^2,\qquad
 w_I=\prod_{i\in I}w_i,\qquad
 \Delta_I=\prod_{\substack{i<l\\i,l\in I}}(\lambda_i-\lambda_l),
 \qquad D_v=\sum_i v_i w_i\partial_{w_i}.
\]
The $T_j$ are the leading Gram determinants of the monomials for
$\langle f,g\rangle=\sum_i w_i f(\lambda_i)g(\lambda_i)$ by
Cauchy--Binet. On the open set where they are nonzero, monic
orthogonalization gives squared norms $T_j/T_{j-1}$ in degree $j-1$.
Multiplication by the variable is tridiagonal in this basis by
symmetry of the pairing. Thus
\[
 b_j=T_{j-1}T_{j+1}/T_j^2,\qquad
 x_1+\cdots+x_j=D_\lambda\log T_j .
\]
Indeed the logarithmic derivative is the trace of multiplication
compressed to degrees below $j$, by differentiating the Gram matrix.
Conversely, starting with a full-support $J$, the vectors
$e_1,J e_1,\ldots,J^{j-1}e_1$ form a triangular basis of the first
$j$ coordinate directions. Their Gram determinants are nonzero.
This proves the coordinate assertion over the complex numbers as well
as over the reals (see also \cite{LST} for real coordinates). All
weights are nonzero by $T_n\ne0$. The end-to-end entry of
$(wI-J)^{-1}$ is $\prod_i\sqrt{b_i}/P(w)$. Taking residues and using
the rank-one projectors shows that the right weights are proportional
to $1/(w_i P'(\lambda_i)^2)$.

Let $B_j$ be the strictly upper part of $J^j$ minus its transpose.
The vectors $[B_j,J]$, $1\le j<n$, are symmetric and tridiagonal.
Indeed the entries above the first superdiagonal agree with those of
$[J^j,J]$. A commuting skew matrix vanishes in an orthogonal eigenbasis.
Thus a relation among these vectors gives a diagonal polynomial in
$J$ of degree below $n$ and with zero constant coefficient. A commuting
diagonal is scalar by full support, so evaluation at the $n$ distinct
roots makes the relation trivial. The weight coordinates give fibre
dimension $n-1$, hence these vectors are a frame. Along them,
differentiating $E=(\tr J^2-\sum x_i^2)/2$ gives
\[
 -2\sum_{i=1}^{n-1}(x_i-x_{i+1})\sqrt{b_i}\,(J^j)_{i,i+1}
 =-2[w^{-j-1}]\,N/P
\]
by the adjacent cofactor formula. Also
\[
 \sum_i W_i(wI-J)^{-1}_{ii}=-N/P,\qquad
 G_j:=\sum_i W_i(J^j)_{ii}.
\]
For the first identity, group the diagonal cofactors by $b_i$ and
expand at $i,i+1$. The terms in $b_i b_{i+1}$ cancel in pairs.
As $P$ is monic and $\deg N\le n-2$, triangular elimination identifies
the critical ideal with the coefficients of $N$, equivalently with
$G_1,\ldots,G_{n-1}$. We use these polynomial equations even where
the spectrum ceases to be simple.

\subsection{Mirrors}
Reversal acts by weighted inversion on projective weights. At a fixed
point its differential is minus the identity in logarithmic tangent
coordinates, so invariance of $E$ implies criticality. We call the
fixed paths \emph{mirrors}. Their coefficient equations $N=0$ hold
even at multiple spectra by density of the simple-spectrum open set
in the linear mirror family. Their normalized endpoint weights at
simple spectrum agree,
and their projective weights are proportional to
$\epsilon_i/P'(\lambda_i)$ with $\epsilon_i=\pm1$. Indeed choose
symmetric edge signs so that $J$ commutes with the reversing
permutation. The signs are then the parities of the eigenvectors up
to a common sign, by the end-to-end residue. The parity spaces have
dimensions $\lceil n/2\rceil,\lfloor n/2\rfloor$.

Conversely, split the labelled spectrum in those sizes and let the two
monic polynomials be the products over the parts. In size $2r$ the two
parity restrictions are the left half-path with its last diagonal
shifted by $\pm\sqrt{b_r}$. The polynomial difference is a scalar
multiple of the preceding monic minor. Its leading coefficient gives
the shift difference, and their average gives the unshifted polynomial.
In size $2r+1$ the shorter restriction is the leading $r$-block of
the longer one, whose last squared edge is $2b_r$. In both cases monic
Euclidean division reconstructs the path by the continuant recurrence.
The divisions are generically valid for each split by labelling the
two parity spectra of a real positive mirror path accordingly.
The sign classes distinguish the splits up to exchange in even size.
This proves the formula for $M_n$, with all reconstructed $(x,b)$
rational over the labelled field. Size one is immediate.

\subsection{Lengths and exceptional edge images}

\begin{lemma}\label{components}
Modulo common translation the generic fixed-edge scheme has length
$(n-1)!$. The constant diagonal accounts for
$\nu_n=2^{\lfloor(n-1)/2\rfloor}$. Every full-support component of
the coefficient equations for $N$ dominates edge space except
possibly the mirror. The mirror is generically reduced.
\end{lemma}
\begin{proof}
First fix $x_n=0$. The top diagonal forms of $G_j$ are
$\sum_i W_i x_i^j$. Including the identity $\sum W_i=0$,
Vandermonde inversion forces every equal-value class of a zero to have
weight sum zero. The linear map $b\mapsto W$ is an isomorphism onto
the sum-zero hyperplane. For general $b$ no proper nonempty subset has
sum zero, hence the homogenized system has no point at infinity.
B\'ezout gives the stated total length. At zero the even rows have
order at least two. Indeed their constant terms vanish by stationarity
of constant diagonals and closed walks use an even number of edge
steps. Local intersection multiplicity therefore gives the lower
bound $\nu_n$.

For a path $X$ of size $m$ put
\[
 U_X=(w-x_m)P_{1:m-1}+N_{1:m-1},\qquad
 V_X=U_{\mathrm{rev}X}=(w-x_1)P_{2:m}-N_{2:m}.
\]
Appending $y$ on the right with squared edge $b$ gives a path $Y$
with
\[
 N_Y=(w-y)N_X-bH,\qquad
 H=(y-x_m)P_{1:m-1}+N_{1:m-1}.
\]
On $b\ne0$ stationarity of $Y$ is equivalent to the first two
equations below, and they imply the third by expansion of $P_Y$.
\begin{equation}\label{attach}
 U_X(y)=0,\qquad N_X=b\,H/(w-y),\qquad
 U_Y=P_Y+b\,U_X/(w-y).
\end{equation}
All quotients denote polynomial division by a monic linear factor.
The first equation makes both remainders zero. The first two equations
give a chart extending to $b=0$. We now pin one prefix diagonal at zero.

We record the local length argument used at cuts. With the other
edges generic, complete at an isolated point over the closed cut
parameters, enlarging the residue field if necessary. If there are
$r$ free cut parameters and as many equations as remaining unknowns,
the completed quotient is finite over the power series ring in the
$r$ parameters. Indeed a finite basis modulo the parameters lifts to
generators by completeness, since their ideal is primary to the
maximal ideal. The equations followed by the parameters are a system
of parameters in the ambient regular local ring, hence a regular
sequence. The quotient is consequently free over the parameter ring
(by the local flatness criterion), of rank the special length.
Each minimal component dominates the parameters. For one parameter
the generic lengths of these finite pieces add without overlap.
Equivalently, over the complete discrete valuation ring the original
affine algebra maps onto the product of the completed local pieces,
by surjectivity on the finite special fibre and Nakayama's lemma
applied to the finite cokernel. Equality of the rank sum with the
generic length makes the map an isomorphism on generic fibres.

At $b=0$ the special length is $m!$ since $U_X$ is monic of degree
$m$ over the prefix algebra. This equals the entire generic length,
so every generic branch is accounted for. For the constant prefix,
the reduction of $U_X$ is $wP_{1:m-1}$ at zero diagonal. A
zero-diagonal continuant generically has a simple zero in odd size
and none in even size, by symmetry and specialization to positive
edges with simple spectrum. Coprime factor lifting over the local
Artin prefix algebra thus multiplies its length at $y=0$ by one
for $m+1$ even and by two for $m+1$ odd. Inducting from size one,
the local rank here is $\nu_{m+1}$. The generic constant diagonal
already uses at least that length and specializes here, proving
equality. No nonconstant generic branch can reach this point.

Restore translation and work over the complex numbers. At a general
edge image of an irreducible component choose a partition of the
vertices into a maximal number $p$ of zero-sum blocks. Its block
constraints give image dimension at most $n-p$. By the leading forms
above the diagonal fibre has dimension at most $p$ (its projective
boundary lies in a finite union of spaces of dimension at most
$p-1$). The $n-1$ equations in $2n-1$ variables force equality in
both bounds. Thus the image is dense in the indicated block-sum
space, where the generic zero-sum subsets are exactly unions of
blocks. At a general such edge vector the projective closure of a
$p$-dimensional diagonal fibre component contains the entire
block-constant space at infinity by dimension.

Assume $p>1$. Approach a general direction there along the fibre,
with $x_i/s\to y_A$ on each block $A$, for distinct $y_A$ and
$|s|\to\infty$. Integrate the weighted diagonal resolvent of $J/s$
around a small circle about $y_A$. In the convergent expansion
around the actual scaled diagonal the zeroth integral vanishes by
block sum and one step has no diagonal. Two steps on an internal edge
give zero total residue. Across an edge from $i\in A$ to $j\in B$
the double pole at $x_i/s$ and the simple pole there contribute,
after multiplication by $s^2$, the limit
$b_{\min(i,j)}(W_j-W_i)/(y_A-y_B)^2$. The remaining terms are
$O(1/|s|)$ after scaling. Consequently
\[
 \sum_{B\ne A}\frac{R_{AB}}{(y_A-y_B)^2}=0,\qquad
 R_{AB}=\sum_{\substack{i\in A,\ j\in B\\|i-j|=1}}
 b_{\min(i,j)}(W_j-W_i).
\]
Taking each double-pole coefficient in $y_A$ gives $R_{AB}=0$
identically on the block-sum space.

Read the partition as a word on its blocks. Setting $W_i=-1$,
$W_k=1$ at two occurrences $i<k$ of $A$, zero elsewhere, makes $b$
the indicator of the interval of edges between them. For $k>i+1$,
the equations $R_{AB}=0$ for $B\ne A$ give equality of the letters
at $i+1,k-1$, including the case where one is $A$. There cannot be
a crossing $A,D,A,D$ at $i<j<k<l$. Take consecutive $A$'s bracketing
$j$ and put $B$ equal to the letter at $k-1$, so $B\ne A$.
Superpose the marks $-u,u$ at $i,k$ and $-v,v$ at $j,l$.
In $R_{AB}$ the $uv$ contribution from $k$ is strictly negative,
that from $j$ is nonpositive, and the exterior marks make no
contribution. This contradicts the identity.

For three consecutive occurrences of one letter, the inner-neighbour
rule applied to the outer two makes the two gaps either both empty
or both nonempty. In the latter case their matching outer neighbours
cross the first two occurrences, which is impossible. Thus any
letter occurring at least three times forms a single run. No proper
nonempty prefix can be a union of blocks since its weight sum is
the negative of a nonzero edge square. Noncrossing therefore forces
the first and last letters to agree (otherwise cut after the last
occurrence of the first letter). Iterating the inner-neighbour rule
gives a palindrome. A run of length at least three would be central
and have a matching exterior pair, as $p>1$. Mark that pair by
$-u,u$ and the first two letters of the run by $-v,v$. In the
equation between the exterior letter and the run only the left
boundary contributes to $uv$, again impossible. The blocks are
precisely reversal pairs and possibly a singleton centre.

The edge squares are now symmetric since the weights are
antisymmetric. In the scaled coordinates $x_i/s$, divide row $j$
by $s^j$. At $1/s=0$ the columns in the pair differences are
nonzero multiples of $(j y_A^{j-1})_{j=1}^{n-1}$, hence independent.
By the implicit function theorem a corresponding subset of rows
determines these differences uniquely near the direction in question.
Zero differences solve all rows for arbitrary pair means by symmetry.
This excludes any other component there, since the directions could
be approached inside a dense open subset of the chosen fibre.
To check reducedness also vary the block sums via the edges. Their
columns in the limit are differences of $(y_A^j)_{j=1}^{n-1}$.
Together the columns have rank $n-1$ by confluent Vandermonde
inversion, using the sum constraint as row zero. This rank persists
at large finite scale. Sizes one and two follow directly from the
empty system and $b_1(x_1-x_2)=0$, respectively.
\end{proof}

A constant diagonal forces symmetry of the centred spectrum about
zero, excluded generically in size at least three. The lengths in
Lemma \ref{components} leave no further component in sizes at most
three. This proves the stated small counts. We call the full-support
nonconstant, nonmirror locus \emph{ordinary}.

\section{Arithmetic transitivity}\label{arith}

\begin{proposition}\label{orbit}
In every size $n\ge4$ the ordinary locus is irreducible over $\Q$
and generically reduced. The group of $P$ over its function field is
$S_n$.
\end{proposition}

Irreducibility here concerns the field of definition. In particular
no rational parametrization is assumed. We prove the proposition by
induction, keeping track of the two polynomials needed to open an end
edge. Throughout, a translation can be removed by fixing one diagonal.
Restoring it is a purely transcendental extension with all roots
translated by the same amount.

\subsection{Two small fibres}

Fix $x_n=0$ and reduce at the following two edge tuples in
$\mathbb F_{1009}$. We give substitution certificates, listing
coefficients from the constant term upwards. For $b=(2,31,321)$ take
\[
 f=(861,123,1),\qquad r_2=(24,379),\qquad r_3=(770,63).
\]
For $b=(59,21,996,974)$ take
\[
 \begin{aligned}
 f&=(211,381,883,11,483,66,735,995,827,95,1),\\
 r_2&=(13,989,281,84,804,610,120,129,247,370),\\
 r_3&=(702,419,229,164,885,103,290,668,921,550),\\
 r_4&=(684,396,78,427,454,530,537,29,168,162).
 \end{aligned}
\]
In each case $f$ is irreducible and in the ring modulo $f(z^2)$
the substitution
\[
 x_1=z,\qquad x_i=z r_i(z^2)\ (2\le i<n),\qquad x_n=0
\]
annuls every $G_j$, $1\le j<n$. These finite computations can be
checked by taking powers of the tridiagonal matrix with lower entries
one and upper entries $b_i$, which has the same diagonal moments.
For a squarefree polynomial over $\mathbb F_p$, the degrees of the
gcds with $z^{p^j}-z$ count the total degrees of factors of degree
dividing $j$. This verifies all the factor types here and below,
with squarefreeness checked by the derivative. The accompanying
\texttt{reproduction/algebra/verify.py} performs the substitutions
and all the finite-field checks.

All proper nonempty weight sums are nonzero at the two tuples.
The length computation by leading forms and the constant-diagonal
lower bound work in these residue fields as well. The substitution
gives $2\deg f=(n-1)!-\nu_n$ distinct points since $f(0)\ne0$
and $1009$ is odd. This exhausts the length away from zero. Thus
multiplication by $x_1$ has characteristic polynomial
$z^{\nu_n}f(z^2)$.

For clarity, localize $\mathbb Z[b_1,\ldots,b_{n-1}]$ at the maximal
ideal of the indicated tuple and prime. The same leading forms exclude
infinity in every geometric fibre over this local ring, since all the
proper weight sums are units. Projective closure by homogenizing the
rows therefore gives a finite scheme (proper and quasi-finite).
Its algebra is free of rank $(n-1)!$ by lifting a basis of the special
fibre and comparing generic rank over the domain. Each monic factor
of the generic characteristic polynomial is integral over this
normal base and has coefficients in it. The constant part already
contributes $z^{\nu_n}$, so no generic ordinary point has $x_1=0$.
Each irreducible component over $\Q$ is preserved by
$(x,b)\mapsto(\tau x,\tau^2 b)$ since its product with the scaling
group is irreducible. At $\tau=-1$ this pairs the nonzero $x_1$
values with their negatives on each component, multiplicities included.
Thus each component contributes a monic polynomial in $z^2$,
specializing without degree loss. Irreducibility of $f$ gives one
ordinary component and squarefreeness off zero gives generic
reducedness. Lemma \ref{components} ensures this argument sees every
ordinary component.

\subsection{The initial spectral groups}

The following rows satisfy $N=0$ and have separable, pairwise
coprime $P,U,V$. Entries in their three columns are lists of factor
degrees. Write $d_b$ for the determinant of the coefficients of $N$
in increasing order differentiated against $x_1,\ldots,x_{n-1}$.
For $d_s$ append the coefficients of $P$ in increasing order,
omitting the monic term, and use the variables
$x_1,\ldots,x_n,b_1,\ldots,b_{n-1}$ in that order.
\[
\begin{array}{c|c|c|ccc|cc}
p&x&b&P&U&V&d_b&d_s\\\hline
11&(1,5,8,0)&(10,9,7)&4&1,3&4&1&9\\
11&(1,6,4,0)&(9,3,7)&1,3&4&4&7&4\\
11&(1,9,8,8,0)&(3,9,5,6)&5&1,1,3&1,1,1,2&7&3\\
13&(1,12,9,1,0)&(5,3,11,10)&2,3&5&1,1,3&10&4
\end{array}
\]
Both $N$ and $P$ are affine separately in every variable by their
matching expansions, so centred differences with unit step give
the exact derivatives. Only $d_b$ is needed for the lift.
Lift the edges and last diagonal by adding $p$ times independent
indeterminates to the given integers, and complete their rational
function field for the Gauss extension of the $p$-adic valuation.
The unit $d_b$ permits a unique Hensel lift of the other diagonals.
The free variables have full transcendence degree and the point is
ordinary, so this embeds the ordinary function field. Over the
purely transcendental residue field the displayed finite-field
permutations still act on the roots simultaneously. They lift by
unramified extension and simplicity, and hence belong to the
function-field group.

In size four the subgroup order is divisible by twelve and the
four-cycle excludes the index-two subgroup $A_4$. In size five
the cube of type $(2,3)$ is a transposition. Its conjugates by a
five-cycle connect the five vertices and generate $S_5$. Also $U$
is irreducible in size five by the last row. On adjoining one of its
roots, the spectral group has index dividing five by the tower law.
The third row fixes a root of $U$ and acts as a five-cycle on $P$,
so the index cannot be five. All choices of the root are conjugate.
Reversal gives the same conclusion for $V$.

\subsection{Joining the two end cuts}

Suppose $n=m+1\ge6$. In the preceding sizes we have the proposition
and separability and pairwise coprimality of $P,U,V$. From size five
onwards we also assume that $U,V$ are each irreducible and adjoining
one root of either leaves the spectral group unchanged. We verify
these extra assertions for size $n$ below.

At the right cut $b=0$, over generic remaining edges, the chart
\eqref{attach} exhausts the generic length by Lemma \ref{components}
and its proof. A component over $\Q$ reaching a nonconstant prefix
there sees an ordinary prefix, as the edges are generic.
We first show that any ordinary component missing this option must
reach an ordinary suffix at the left cut.

In this case the prefix is constant, taken to be zero, and $y\ne0$
by the constant length calculation. The component then reaches
\emph{every} nonzero root of the zero-diagonal $P_{1:m-1}$. Indeed
write $B_j$ for the zero-diagonal continuant of size $j$. The
recursion $B_j=w B_{j-1}-b_{j-1}B_{j-2}$ shows that consecutive
terms are coprime over the generic edge field by descent to $B_0=1$.
As they are monic this holds also in the polynomial ring.
In $wB_{j-1}$ and $B_{j-2}$ the only possible common factor is
therefore $w$, occurring once in the gcd precisely for odd $j$.
After removing that factor the equation is primitive linear in the
last edge and hence irreducible, also over the edge field as a
polynomial in $w$ by monicity. The nonzero-root locus over generic
edges is consequently a single closed point over the base field.
The closure of the chosen component contains this locus and all its
specializations in the chart.

Write the path as a left vertex $x$, a middle path $C$ of size
$n-2$, and a right vertex $y$, with exterior edge squares $a,b$.
Close $a$ as well as $b$. Since $P_{1:m-1}$ now becomes
$wP_{2:n-2}$ at constant prefix, we can take $x=0$, $C$ constant
zero and $y$ any nonzero root of $P_{2:n-2}$. Such roots exist and
are simple for generic middle edges by a positive specialization,
so they lift along $a$.

On $x\ne y$ use the equations
\[
 \operatorname{quo}\bigl(N_{1:n},(w-x)(w-y)\bigr)=0,\qquad
 N_{1:n}(x)/a=0,\qquad N_{1:n}(y)/b=0 .
\]
The evaluations after division are polynomial by the cut expansions.
With both edges open this system is equivalent to stationarity by
interpolation of the linear remainder. With only $a$ open it is
the right-cut chart, since the quotient and the evaluation at $x$
kill the entire quotient on division by $w-y$. The other side is
symmetric. At the corner the rows are $N_C$, $(x-y)V_C(x)$ and
$-(y-x)U_C(y)$. Pinning a middle diagonal and taking the middle
edges generic makes the chosen point isolated in the corner fibre.
The two-parameter argument in Lemma \ref{components} applies.
Here one may first pass to the field of the generic middle edges
and then to an algebraic closure. A branch of the chosen component
through the point still has dimension two, since it dominates all
edges and is generically finite after pinning. Completion preserves
this dimension. Thus a two-dimensional minimal branch of the completed
chart lies on that component. By finiteness and dominance, lying
over on this branch gives a prime above $(a)$. Thus $a=0$ and $b$ is generic there. The
suffix stays nonconstant because $y$ differs from the pinned
diagonal at the corner, and its generic edges exclude mirrors.
This proves the assertion about the left cut.

At an ordinary prefix with generic edges the prefix equations have
a simple zero after translation is removed, by generic reducedness
and separability in characteristic zero. Adding $U_X(y)=0$ preserves
simplicity. The ordinary prefix with this attachment root is
irreducible over $\Q$ by the induction hypothesis in size $m$.
Consequently exactly one ordinary component reaches this generic
right-cut locus, and is reduced there. Indeed the simple point has only one local
branch, and this conclusion descends along the single
$\Q$-irreducible attachment locus. The same holds on the left.
To identify the components, take the double cut with $C$ generic
ordinary and choose roots $x$ of $V_C$ and $y$ of $U_C$. They are
distinct, simple, and avoid the middle spectrum. The corner equations
now have an invertible Jacobian in the diagonal variables modulo
translation. Their unique local branch opens in either direction,
giving ordinary prefixes and suffixes since $C$ is ordinary.
This identifies the two components and proves uniqueness and generic
reducedness in size $n$. Only simplicity and coprimality of the three
polynomials in size four are needed when $n=6$.

\subsection{The spectral group at the cuts}

At the generic right cut,
\[
                P_n=U_n=(w-y)P_X,\qquad V_n=(w-y)V_X ,
\]
where $X$ denotes the prefix and $P_n,U_n,V_n$ refer to the full
path. Each polynomial separately has simple roots. Over the residue
field of this cut, obtained by adjoining $y$ to the prefix field,
the group of $P_X$ is $S_m$. Hensel lifting in $b$ gives in the
joint action on $P_n,U_n$ a simultaneous $S_m$ on the roots from
$P_X$, fixing the two labels from $y$. Indeed each simple residual
root lifts uniquely, so every automorphism of the residual splitting
field acts on the lifts over the Laurent series field.

If the spectral group were intransitive, this $S_m$ would force
a unique rational root over the component field. At the generic
right cut that root would equal $y$ after specialization, and at
the left cut it would become $x$. At the ordinary double corner
above, the chart is smooth and its local ring integrally closed.
A rational root of the monic polynomial is regular there. Restriction
along the two cut divisors therefore gives $x=y$ at this corner,
a contradiction. Transitivity and the full point stabilizer give
$S_n$.

\subsection{An independent transposition}

It remains to control the next attachment. We first prove an identity
on an arbitrary path $X$ of size $m$. Write
$Q_L=P_{2:m}$, $Q_R=P_{1:m-1}$ and $D=P_{2:m-1}$. Then
\begin{equation}\label{endidentity}
 U_XQ_L-V_XQ_R
   =D N_X+P_X\bigl((x_1-x_m)D+N_{2:m-1}\bigr).
\end{equation}
For edge $i$ let $q=P_{1:i}$, $r=P_{i+1:m}$,
$q'=P_{2:i}$, $r'=P_{i+1:m-1}$, where primes here mean deletion.
The difference $qr-P_X=b_iP_{1:i-1}P_{i+2:m}$ is a product
separating the endpoint variables. Applying the two negative endpoint
derivatives separately and jointly thus gives
\[
 (q'r-Q_L)(qr'-Q_R)=(qr-P_X)(q'r'-D).
\]
Consequently $qr'Q_L+q'rQ_R-Q_LQ_R=qrD+P_X(q'r'-D)$.
Multiply by $x_i-x_{i+1}$ and sum. On the left this is the
expansion of $U_XQ_L-V_XQ_R$ by telescoping the diagonal differences.
On the right $q'r'-D$ vanishes at the end edges and gives the
interior cut product elsewhere. This proves \eqref{endidentity}.
Also $Q_L Q_R-P_XD=\prod b_i$ by the complementary minor identity
or by continuant recursion. Hence at a stationary spectral root
$\lambda$ of a full-support path,
\[
 U_X(\lambda)=V_X(\lambda)\frac{\prod b_i}{Q_L(\lambda)^2}.
\]

Take a generic ordinary $C$ of size $n-2$ and a root $s$ of $V_C$.
In forming the prefix $X$ open its left edge $a$ from $x=s$.
Hold the middle edges and a pinned diagonal fixed, allowing the
other diagonals to vary by the simple left-cut equations. In the
following limits $C$ without a deformation argument denotes the
initial middle path. At $a=0$,
\[
           P_X=(w-s)P_C,\qquad U_X=(w-s)U_C.
\]
Let $\lambda$ and $y$ be the respective simple roots near $s$.
Write $p=P_C(s)$, $h=U_C(s)$ and $v=V_C'(s)$, now using the prime
for differentiation. All three are nonzero. The left analogue of
\eqref{attach} gives $V_X(\lambda)=a(v+O(a))$ since the quotient
of the moving $V_C$ by $w-x$ tends at $s$ to $v$.
As $Q_L(\lambda)\to p$, the preceding identity gives
\[
 \lambda-y=c a^2+O(a^3),\qquad
 c=\frac{v\prod_{i\ {\rm in}\ C} b_i}{h p^2}\ne0 ,
\]
where the product ranges over the edges of $C$.

Set $b=a^4 t$. To open this right edge even at the coincident limit
$x=y=s$, take the polynomial quotient of $N_X-b\,\operatorname{quo}
(H,w-y)$ by $w-x$, and its evaluation at $x$ divided by $a$,
together with $U_X(y)=0$. These equations are regular since
$N_X(x)=aV_C(x)$ for the moving middle path. At $a=0$ they give
the middle equations, $V_C(x)=0$ and $(y-x)U_C(y)=0$, with
invertible Jacobian at $x=y=s$.
Let $L$ be an algebraic closure of the initial middle function field.
The formal implicit function theorem gives solutions in $L[t][[a]]$,
because the constant Jacobian is independent of $t$. They differ
from the $t=0$ solutions by $O(a^3)$. The prefix root $\lambda$
moves with them, and the separation from $y$ still has the same
leading term. The full field embeds in the resulting series field
since the edges (including $a,a^4t$) are independent and the solution
is ordinary.

The following reductions are modulo $a$ after division by the
indicated powers. They hold coefficientwise as polynomials in $z$.
\[
 \begin{aligned}
 a^{-4}P_n(\lambda+a^2 z)&\longrightarrow p z(z+c),\\
 a^{-4}U_n(\lambda+a^2 z)&\longrightarrow p z(z+c)+th,\\
 a^{-2}V_n(\lambda+a z)&\longrightarrow z(p z+v).
 \end{aligned}
\]
Indeed $P_n=(w-y)P_X-bP_{1:m-1}$ and the minor multiplying $b$
vanishes at $s$ in the limit since it contains the isolated left
vertex. In \eqref{attach} the quotient $U_X/(w-y)$ tends there to
$h$. For the third line use $V_n=(w-y)V_X$ at $t=0$ and the
$O(a^3)$ perturbation. All roots away from $s$ reduce to simple
roots of $P_C$ in each polynomial. Indeed the double cut gives
$N_{2:n}=(w-s)N_C=0$ and $V_n=(w-s)^2P_C$ there. Reversal gives
the same reduction for $U_n$.

We specify the common labelling used for the two specializations.
At $a=t=0$ each displayed residual quadratic has two simple roots.
Hensel lifting these scaled equations and the distant roots gives
all three root lists in $L[[a,t]]$. In $L((a))((t))$, reducing first
at $t=0$ identifies the two near roots of $U_n$ with $y$ and
$\lambda$ on the right cut. In particular the one with scaled
constant $-c$ is $y$. The simultaneous $S_m$ described above acts
with precisely this labelling. To see this, embed the generic
right-cut residue field by the prefix series and the specified $y$.
The prefix edges are independent and the attachment is irreducible,
so the embedding is injective. Extend it to the residual splitting
field of $P_X$ by its simple lifts near the left cut. Substituting
$b=a^4t$ in the right-cut Hensel lifts then gives these same lists
for $P_n,U_n$ by uniqueness in $t$.

Now view the same series in $L((t))((a))$, over $L(t)((a))$.
All coefficients of the path lie in this smaller field. The only
residual extension needed for the root lists is the quadratic
extension of $L(t)$ with discriminant $p^2c^2-4pht$, a nonsquare
by its simple zero. Its two square roots lie in $L[[t]]$. Uniqueness
of simple lifting in $a$ shows that the nontrivial automorphism of
this extension exchanges just the two near roots of $U_n$ and
fixes all roots of $P_n,V_n$. Restricting to the joint splitting
field gives this permutation in the arithmetic group.

Conjugating by lifts of the simultaneous $S_m$ yields every
transposition of the $y$-label with another label of $U_n$, acting
trivially on $P_n,V_n$. These transpositions generate the entire
factor acting on $U_n$ alone. Reversing the path exchanges the two
attachment polynomials and preserves the spectral polynomial. It
therefore gives the entire factor on $V_n$ alone. Lift any permutation
on $P_n$ and cancel its two attachment permutations by these pure
factors. This gives the remaining factor and hence the joint group
$S_n^3$ for $n\ge6$. In particular the three polynomials
are separable, pairwise coprime, and adjoining one attachment root
leaves the full spectral group. This closes the induction and proves
Proposition \ref{orbit}.\qed

\section{An exposed saddle and its energy prefix}\label{saddle}
We now take $n\ge4$. The local calculation takes place in the
space of all diagonal entries and squared edges. Set $k=n-1$, $m=k-1$, $A=\prod_{i=1}^m\mu_i$, $\delta=t^k/A$. Use spectrum $\pm\delta,\mu_1,\ldots,\mu_m$ after translation, numbering the ordinary roots by the desired interior order. Near diagonal $(0,\mu_1,\ldots,\mu_m,0)$ put $b_j=t^2 z_j$. With interior determinant $P_0$ and resolvent $G$, factor
\[
 f_L=w-x_1-b_1G_{11}=(w-c_L)L_L,\quad
 f_R=w-x_n-b_kG_{mm}=(w-c_R)L_R .
\]
The $L$'s are units. The other spectral roots and $c_L,c_R$ are diagonal coordinates at zero edges by the identity Jacobian up to permutation. The Schur complement gives
$(w-c_L)(w-c_R)=\prod b_j\,B(w)$ at $w=\pm\delta$, where $B=1/(P_0^2L_LL_R)$. Indeed the squared off-diagonal
entry of the two-by-two Schur complement is $\prod b_j/P_0^2$,
by the extreme cofactor of the interior. All functions in this chart
are analytic in squared edges and diagonal coordinates. This follows
also from the continuant recursion, including at a cut. Write $c_{L,R}=h\pm\delta u$. Subtraction solves
$h=-\prod b_j(B(\delta)-B(-\delta))/(4\delta)=O(t^{2k})$ by an analytic divided difference. Averaging gives
\begin{equation}\label{schur}
 \prod z_j=\frac{1-u^2+h^2/\delta^2}{A^2(B(\delta)+B(-\delta))/2}.
\end{equation}
Eliminate $z_k$ near all ones and $u=0$. The initial scaled energy
$\Phi_0=\sum_{j<k}z_j+(1-u^2)/\prod_{j<k}z_j$
has Hessian $(-2)\oplus(I+\mathbf1\mathbf1^t)$ in $u,\log z_j$. This gives a unique simple stationary germ $e=kt^2+o(t^2)$. The implicit function theorem applies twice, since the derivative
of the constraint in $z_k$ at the base point is one and the displayed
Hessian is nonsingular. For fixed nonzero $t$ these are actual fibre
coordinates, so simplicity here is simplicity of the critical scheme.
It is ordinary for $n\ge4$. Varying the roots and restoring translation proves spectral dominance. Proposition \ref{orbit} and separability now give one reduced arithmetic orbit over the labelled field, since ordering the roots has full degree $n!$ on the component.

For real distinct nonzero $\mu_i$ the saddle is an event. In $E\le(k+1)t^2$ Weyl's bound locks each ordinary root to one diagonal position throughout a connected set: the off-diagonal norm is $O(t)$. Both remaining diagonals tend to zero. The subtraction equation gives $h=O(t^{2k})$ uniformly, since
the divided difference is bounded before introducing $u$.
The average equation then bounds $u^2$ because the $z_j$ are
bounded and $\delta^2=t^{2k}/A^2$. At the saddle section $u=u_*(t)$ any point of energy at most $e$ has limiting product one and sum at most $k$, forcing all $z_j\to1$ by AM--GM. The section is strictly convex locally in log coordinates, so no point below the saddle crosses it. The negative direction has a nonzero $u$-component because
the Hessian restricted to the section is positive definite.
The two descending arcs in the Morse chart are therefore disconnected at the lower level and joined in the band. This reasoning persists on an open spectral set by the strict local minimum and compact exclusion outside its neighbourhood. One may append a distant isolated eigenvalue at the right. Set its bridge square to $t^2 Z$, solve its diagonal by the simple root equation and subtract $t^2 Z/(w-x_{\rm extra})$ in $f_R$. The initial energy becomes $\Phi_0+Z$. The same section argument forces $Z\to0$ and the derivative in $Z$ stays positive, so the old merger also survives on this face. In fact the energy on the section is increasing
in $Z$ at fixed remaining coordinates in the entire small chart.
The extra eigenvalue stays in its own position by the same Weyl
bound. This gives an open set of choices also in the enlarged
spectral space.

\begin{lemma}\label{prefix}
Through orders strictly below $k$, $e/t^2$ has only even powers. At $2j<k$ the new interior labels are precisely those at depth $j$ from either end. For either new label $\mu_i$,
\[
 \left.\mu_i^2[t^{2j}](e/t^2)\right|_{\mu_i=0}
 =-\prod_{a\in B_i}\mu_a^{-2},
\]
where $B_i$ consists of the shallower labels on its own side. Its contribution depends only on these labels and itself, and is regular at $\mu_i=\infty$.
\end{lemma}
\begin{proof}
Up to $O(t^k)$ replace $\delta,c_L,c_R$ by zero in the denominator of \eqref{schur}. Write $F_L=1/L_L(0)$ and similarly $F_R$ at those parameters. On every cut $b_\ell=0$ the whole characteristic polynomial is $w^2\prod(w-\mu_i)$. Comparing the coefficient at zero after division by $w^2$ gives $P_0(0)^2/A^2=F_L^2F_R^2$. The error off the cuts is divisible by $\prod b_j$. Thus $\prod z_j=(1-u^2)F_LF_R+O(t^k)$. On a cut $F_L$ is the zero-root weight of the left block by the endpoint resolvent, independent of everything beyond the cut. Hence its nonconstant monomials below degree $k$ have initial-segment support. The first one reaching label $j$ is $b_1\cdots b_j$.

Cut after that label. With $P_j=w\prod_{a\le j}(w-\mu_a)$ the two endpoint weights of $\mu_j$ satisfy $p_j q_j=b_1\cdots b_j/P_j'(\mu_j)^2$, $q_j(0)=1$. In $F_L=1-\sum p_i$ this gives the asserted pole. For $i<j$ the projector remains analytic at the collision with the diagonal still independent, and its first entry vanishes identically at zero edges. Substitution therefore uses only proper-subset coefficients of the diagonal. Each is regular by cutting a missing edge, separating the colliding labels. At infinity divide the characteristic equation at the distant root by its leading power and the finite equations by $-\mu_j$, using the last diagonal minus $\mu_j$ as variable. Equivalently solve that shift by its end Schur equation and the remaining finite roots by the shortened path. The limiting diagonal Jacobian is invertible. The zero-root cofactor ratio is regular there too.

Elimination of $z_k$ multiplies the new term by one at the initial critical point. Corrections to that point of the same order multiply the zero gradient, and earlier corrections depend only on earlier labels by the invertible Hessian. This proves the lemma and its right-hand version.
\end{proof}
Thus the poles of each coefficient in previously unseen variables
identify the next labels. The first layer determines a pair. Choose its orientation. Subsequently the two pole coefficients distinguish the two sides as rational functions of independent labels. A single unused centre is forced. Thus the prefix suffices up to reversal. The stronger question of reading one coefficient is treated separately in \cite{companion} and is unused here.

\section{Excluding other preimages}\label{pair}
We work over Puiseux series with algebraically closed coefficient field over $\Q(\mu)$ and $v(t)=1$. Adding the common translation gives an injection of the labelled spectral field. Here $t$ is algebraic over the field generated by the gap and the
translated interior frequencies. A finite algebraic extension embeds
in a Puiseux field after extending constants, so all conjugates can be
considered in one such field. Any ordinary solution of energy $e$ has the same spectral derivatives $\gamma_i$ by separability: derivations on the rational function field
extend uniquely to any finite algebraic extension, and in particular
to the common value field. Put
\[
 d=\delta(\gamma_+-\gamma_-)/2=t\partial_t e/(2k)\sim t^2,\quad
 g_i=\gamma_i/d,\qquad \sigma_i=g_i-2/\mu_i
\]
for ordinary labels in the last definition. Translation gives $g_\pm=\pm1/\delta-\sum_i g_i/2$ with the sum over ordinary labels. The chain rule gives $\sigma_i=(\partial_{\mu_i}e)_t/d$. For depth $h_i=\min(i,k-i)$, Lemma \ref{prefix} implies
$\sigma_i=O(t^{2h_i})$, with nonzero leading coefficient $c_i$ at $2h_i<k$. This coefficient uses only that label and shallower ones, and tends to zero as $\mu_i\to\infty$.

For any competing preimage let $H$ have eigenvalues $g_i$ in the eigenbasis of $J$. Over the generic spectrum the critical scheme is finite and
\'etale after shrinking the base. A tangent vector on the ambient
tridiagonal space is a sum of the lift of its spectral variation along
the critical branch and a tangent to the isospectral fibre. The second
summand kills $dE$, and the first differentiates the common value.
Thus stationarity gives $dE=\sum\gamma_i\,d\lambda_i$ for arbitrary tridiagonal variations. Hence $H_{ii}=0$, $H_{i,i+1}=J_{i,i+1}/d$. Write $\Pi_j$ for projection onto the first $j$ coordinates. In the Gram determinant for $T_j$, changing weights by $\exp(sg+r\lambda)$ inserts the leading compression of $\exp(sH+rJ)$ in an orthonormal polynomial basis. Differentiating its log gives
\begin{equation}\label{mixed}
 D_gT_j=0,\qquad D_\lambda D_gT_j/T_j
 =\tr(\Pi_j J(1-\Pi_j)H\Pi_j)=b_j/d .
\end{equation}
These hold from either end. No boundedness of the competing matrix is assumed.

Normalize first $w_+=1$, $v(w_-)\ge0$ by interchanging the pair and replacing $\delta$ by $-\delta$ if needed. Write $u_i=v(w_i)$ on ordinary labels. If $s=v(w_+-w_-)<k$, the group containing exactly one sign, summed over both possibilities with ordinary set $I$ has order $\sum_I u_i+s-k$ in $D_gT_j$. No signs cost at least $\sum_I u_i$ and both cost at least $\sum_I u_i+2k$. Taking $I=\{i:u_i\le s-k\}$ and $j=|I|+1$ makes this single-sign group uniquely lowest. Thus normalize $w_++w_-=2$ with difference $O(\delta)$. A negative set of ordinary orders would now be uniquely lowest at its own size, with nonzero coefficient proportional to its reciprocal sum. Applying this also at the right, where ordinary orders are $2k-u_i$, gives $0\le u_i\le2k$.

Put $S_I=\sum_{i\in I}1/\mu_i$, $V_I=w_I\Delta_I^2\prod_I\mu_i^2$ and $C=(w_+-w_-)/(2\delta)-\sum_i g_i/2$. In $D_gT_j/2$ the groups with one, zero and two signs respectively are
\begin{equation}\label{groups}
 V_I(C+\textstyle\sum_I\sigma_i+O(t^{2k})),\quad
 w_I\Delta_I^2(S_I+\tfrac12\textstyle\sum_I\sigma_i),\quad O(t^{2k}w_I).
\end{equation}
Indeed the linear term from $\prod_I(1\mp\delta/\mu_i)^2$ cancels $2S_I$. If the set of order-zero ordinary weights has size $r>0$, $j=r+1$ gives $C=o(1)$ and $j=r$ then leaves only the nonzero reciprocal sum. Reversal excludes order $2k$. Now $j=1$ gives $C=o(1)$.

\subsection{One layer}
Induct simultaneously at both ends for $2h<k$. At the left let $A$ be the previously identified labels of orders $2,\ldots,2(h-1)$ with corresponding depths, in this order. Write $A_l$ for the first $l$. The remaining orders exceed $2(h-1)$. For $j\le h$ the leading term of $T_j$ is $2V_{A_{j-1}}$ from the two single choices. In the mixed derivative the ordinary sum multiplies a vanishing leading bracket in \eqref{groups}, and the signed root times its reciprocal gives the same leading term as $T_j$. Thus $b_j\sim t^2$ by \eqref{mixed}. Starting with $T_1\sim2$ gives $T_j\sim2^jt^{j(j-1)}$ through $h+1$ and
\[
 [t^{2l}]w_a=\frac{2}{\mu_a^2\prod_{b\in A_{l-1}}(\mu_a-\mu_b)^2},
 \quad a\in A_l\setminus A_{l-1},\quad l<h.
\]
The smallest remaining order $u$ satisfies $u\le2h$ by $T_{h+1}$, since each term costs at least $v(w_A)+u$. Let $S$ attain $u$, $r=|S|$, and
$z_i=([t^u]w_i)\mu_i^2\prod_{a\in A}(\mu_i-\mu_a)^2$ on $S$. If $u=2h$ then $\sum_S z_i=2$.

Set $C_A=C+\sum_A\sigma_a$. At $j=h$, \eqref{groups} gives $v(C_A)\ge u$. Replacing a shallower $a$ costs at least $u-2h_a$, paid together with the omitted $\sigma_a$ of order $2h_a$. Further replacements cost strictly more. A previously identified right label has order $2k-2h_i$, so its small $\sigma_i$ cannot lower this bound. No sign costs at least $u$ extra and both cost at least $2k-2(h-1)$. The coefficient of $C_A$ after division by $V_A$ remains a unit.

Put $c=[t^u]C_A$, $\epsilon_i=[t^u]\sigma_i$ on $S$, $z_I=\prod_I z_i$. At $j=h+l$, $0\le l\le r$, the coefficient of $t^{(l+1)u}$ in $D_gT_j/(2V_A)$ is
\begin{equation}\label{layer}
 0=\sum_{\substack{I\subseteq S\\|I|=l}}z_I\Delta_I^2(c+\sum_I\epsilon_i)
 +\sum_{\substack{J\subseteq S\\|J|=l+1}}z_J\Delta_J^2 F_A(J),
\end{equation}
where
\[
 F_A(J)=\frac{S_A+S_J}{\prod_{A\cup J}\mu_i^2}
 -\sum_{a\in A}\frac{\theta_a}{\prod_{i\in J}(\mu_i-\mu_a)^2},
 \qquad
 \theta_a=\frac{c_a}{([t^{2h_a}]w_a)\mu_a^2\prod_{b\in A\setminus\{a\}}(\mu_a-\mu_b)^2}.
\]
The two parts of $F_A$ are the zero-sign term and the single omission of $a$ with $-\sigma_a$. Multiple omissions have an additional positive cost, two signs cost at least $2k-u>u$ beyond $lu$, and any later weight contributing its own $\sigma_i$ has $u_i-u+2h_i>u$. For the last assertion, a later label still unassigned at both ends
has depth at least $h$. A label assigned at the opposite end has
$u_i+2h_i=2k$. With two signs and $l=0$ the term is absent for $h=1$,
and otherwise its extra cost is at least $2k-2(h-1)$. These estimates
also put the $O(t^{2k})$ remainder strictly above the extracted order.
This accounts for all terms. For nonempty $J$, $F_A(J)$ has a third-order pole at any $\mu_i=0$ with $i\in J$, as $\theta_a$ uses only earlier layers. If $u<2h$ all $\epsilon_i=0$. Taking $l=r,r-1$ gives first $c=0$ then $F_A(S)=0$, impossible. Likewise $S$ must contain a depth-$h$ label. The two ends have disjoint such sets since $2h<k$, so each contains exactly one depth-$h$ label $p$.

\subsection{A valuation of the leading coefficients}
Suppose $B=S\setminus\{p\}$ is nonempty. The last two rows give $c=-c_p$ and
\[
 z_p=\frac{c_p}{\prod_{i\in B}(\mu_p-\mu_i)^2 F_A(S)}.
\]
For $0\le l<|B|$, split \eqref{layer} according to membership of $p$:
\[
 \sum_{\substack{I\subseteq B\\|I|=l}}z_I\Delta_I^2
 \left(-c_p+z_p\prod_{i\in I}(\mu_p-\mu_i)^2F_A(I\cup\{p\})\right)
 +\sum_{\substack{J\subseteq B\\|J|=l+1}}z_J\Delta_J^2 F_A(J)=0 .
\]
Extend the valuation $\mu_p\to\infty$ to the algebraic leading coefficients, fixing other labels. Then $F_A(I\cup\{p\})=O(\mu_p^{-2})$ and $F_A(S)\sim\mu_p^{-2}F_A(B)$. Thus $z_p\to0$ and the bracket is $-c_p(1+o(1))$. If any $z_i$ in $B$ has order below the positive order of $c_p$, take all such indices as $J_0$ and $l=|J_0|-1$. The $J_0$ term in the second sum is uniquely lowest since its $F_A$ is independent of $\mu_p$ and nonzero. Thus all $z_i\to0$, contradicting their sum two. This second valuation is applied only after taking the first coefficients.

If $k$ is even the one remaining central label has order $k$ by the same $T_{j+1}$ calculation at $j=k/2$ (each is at most $k$ and the two orders sum to $2k$). All ordinary orders are now strictly layered from the left. The mixed derivative argument gives every $b_j\sim t^2$, and $D_\lambda\log T_j$ recovers limiting diagonal $(0,\text{a permutation of }\mu,0)$. The resulting diagonal limit puts the point in the chart with
coordinates $c_L,c_R$. Before dividing by $\delta$, subtract the
two spectral equations again to get $h=O(t^{2k})$. The average
equation \eqref{schur}, with $\prod z_j\to1$ and
$A^2 B(0)\to1$, gives $u^2=o(1)$. Each permutation has one local solution and Lemma \ref{prefix} leaves exactly the reversal pair. Arithmetic transitivity transports this fibre size to every ordinary value. In particular the minimal polynomial of an ordinary energy over $K$ has degree $R_n$.

\section{A finite count and two inequalities}\label{count}
One exact algorithm uses the ideal over $K$ generated by the coefficients of $N,P-\prod(w-\lambda_i)$ and $q\prod b_i-1$ in $x,b,q$. Complete a Gr\"obner basis in any graded order by successively adjoining nonzero reduced critical pairs. Leading ideals strictly increase until termination. Count standard monomials by enumerating below the first pure power of each variable in the leading ideal. The preceding results give a finite reduced generic fibre, so its dimension is $F_n$. This is a terminating symbolic rule without prior point counts. It does not assert an efficient scalar recurrence.

\begin{proposition}[Bounded coefficient recurrence]\label{rec}
For $n\ge2$, starting with $F_1=1$, the following power-series recursion also determines $F_n$ without knowing an affine count or enumerating degenerations.
\end{proposition}
\begin{proof}
Set $d=n-1$, $w_n=1$, $z_j=w_j$ for $j\le d$, $a_i=T_i$, $p_i=D_\lambda T_i$. Let $Q=\sum_{i=1}^n(h_i-h_{i-1})^2/2$ with $h_0=0,h_n=\sum\lambda_i$, so $\nabla Q=Lh-r$ with tridiagonal $L$ having diagonal 2 and adjacent entries $-1$. Set $h=L^{-1}(r+\diag(a)y)$. Use the $2d$ rows $f$ given by
\[
 a_i h_i-p_i,\qquad \sum_i y_i(\partial_{z_j}p_i-h_i\partial_{z_j}a_i).
\]
On $V=\prod z_j\prod a_i\ne0$ the first rows solve uniquely for $y$ and the others are the derivatives of $Q(p/a)$ by the chain rule. On $(\mathbb P^1)^d\times\mathbb P^d$ let $X_j,Y$ denote the respective hyperplanes, $X=\sum X_j$ and $Z=X_1\cdots X_dY^d$. Homogenize the rows to $L_i=2X+e_iY$ with $e_i=1$ on the first half and 2 on the rest. Set
\[
 K_0=[Z]\prod L_i,\quad P_*=(d+2)X+Y,\quad
 H=[Z]P_*\sum_i\prod_{j\ne i} L_j
\]
in the ring with $X_j^2=Y^{d+1}=0$.

Split each start row $g_i$ into two distinct linear factors per $z_j$ and $e_i$ general hyperplanes in $y$. Use distinct finite roots in each coordinate and hyperplanes $1+\sum_{j=1}^d a^j y_j=0$ with distinct nonzero $a$. Choosing one factor per row, once per $z_j$ and $d$ times in $y$, gives exactly $K_0$ simple finite starts by Vandermonde. For $f(t)=(1-t)g+tf$ lift each start $v_0$ in $v=(z,y)$ by
\[
 v_l=-Dg(v_0)^{-1}[t^l]f(t,v_0+\cdots+v_{l-1}t^{l-1}),\quad 1\le l\le2H.
\]
Homogenize $V$ to $P_*$, so it vanishes also at every coordinate infinity. Take a general section $W$ of that class and independent $c$. Reconstruct the sum of $V/(V+cW)$ over the lifted starts as a rational function $R(t)$ of numerator and denominator degrees at most $H$. Then
\[
 F_n=\lim_{c\to0}\lim_{t\to1} R(t).
\]

Indeed the dominating curves over the parameter line account for all generic solutions by the simple starts and properness. On their normalizations the denominator has total zero degree at most $H$ by intersecting with a general linearly equivalent section and applying multihomogeneous B\'ezout with row classes $L_i+[{\rm point}]$. Even with vertical components these general intersections on the dominating curves are isolated away from exceptional fibres. Taking traces cannot increase the total polar degree, since a parameter of ramification index $e$ retains only powers divisible by $e$. Thus reconstruction exists and cross multiplication gives uniqueness through $2H$. At $t=1$, choose $W$ nonzero at the finitely many limits on the dominating curves. Boundary terms then vanish for generic $c$, whereas each desired simple open point persists and contributes one as $c\to0$. Reversing the limits would lose this distinction.
\end{proof}

\begin{lemma}\label{collide}
With $f(z)=\sum_{j\ge1}F_jz^j/j!$ and $A_j=j![z^j](1-f)^{-1}$,
\[
 F_n\ge(n-2)![z^{n-2}]f'^2((1-f)^{-2}-1),\qquad F_{n+2}\ge2A_n .
\]
The first inequality uses $n\ge2$, the second $n\ge1$. For $a\ge b\ge4$,
\[
 2R_{a+b}\ge4(b-1)\binom{a+b-2}{a-1}F_a F_{b-1},
 \qquad R_{a+2}\ge2R_a\quad(a\ge4).
\]
\end{lemma}
\begin{proof}
Use $k+1$ ordered nonempty blocks, $k\ge2$, with one common frequency $\lambda$ in the two end blocks only and all other labels disjoint. Choose any simple critical point in each block. Split the two frequencies as $\lambda\pm\theta^k$, and set bridge squares $\beta_j=\theta^2Y_j$. In block eigenbases retain the two resonant modes. Flipping the sign of a bridge conjugates by a sign on all subsequent blocks, so the two Schur diagonals are even and the off-diagonal is odd in every bridge. Factor the diagonal units as in Section \ref{saddle}. Traversing each bridge once is the unique shortest route. The squared coupling after division by $\prod\beta_j$ and the units has limit
\[
 B_0=p_0p_k\prod_{i=1}^{k-1}
 \frac{\prod_{\ell\ \mathrm{internal\ to}\ i}b_\ell}{P_i(\lambda)^2}\ne0,
\]
where $p_0,p_k$ are facing weights and $P_i$ the interior block polynomials. The other roots and the two effective roots replace the block spectral variables by an identity Jacobian at the cut. Their half-difference is $\theta^k u$ and the mean shift is $O(\theta^{2k})$ by subtraction. The remaining leading constraint is $\prod Y_j=C(1-u^2)$ with $C=1/B_0$.

At fixed block coordinates $v$ the energy is
\[
 E_0(v)+\theta^2\left(\sum A'_j(v)Y_j+\mathbf1_{k=2}\Delta(v)u\right)+O(\theta^3),
\]
where $\Delta$ is the difference of end energy derivatives at the common root and $A'_j$ is the single-bridge derivative at fixed spectra. Neighbouring blocks have disjoint spectra. Indeed joining two blocks shifts a simple root $\rho$ by $\beta p_\rho\sum_\tau p_\tau/(\rho-\tau)$ to first order by the two-block determinant. Compensate these shifts using block spectral derivatives. Translating interior blocks independently far apart and away from both ends gives $A'_j\to1$, $|C|\to\infty$ with $\Delta$ fixed. Thus all required nonvanishings hold generically for every choice by finiteness.

Solve the block equations first by the invertible block Hessians, changing $v$ by $O(\theta^2)$. With $T=C\prod A'_j$, the logarithmic bridge equations give $A'_j Y_j=s$, $s^k=T(1-u^2)$ and $\mathbf1_{k=2}\Delta=2us/(1-u^2)$. Their logarithmic Hessian is $s(I+\mathbf1\mathbf1^t)$. For $k>2$ take $u=0$, yielding $k$ simple roots with remaining derivative $-2s$. For $k=2$ the equations reduce to
$u=\Delta s/(2T)$ and $s^2(1+\Delta^2/(4T))=T$,
again simple. Thus there are $k$ lifts per choice. The limiting cut recovers the blocks and their labels, and $s$ distinguishes the lifts. There is no sign factor.

The end series are $f'$ and the middle sequence contributes $\sum_{k\ge2} k f^{k-1}$. Singleton ends give the second bound, and a single ordinary middle with singleton ends gives the last one. Finally use sizes $(a,1,b-1)$ and their reversals. The end sizes differ, excluding mirrors. There are $(b-1)\binom{a+b-2}{a-1}$ assignments per orientation and two lifts each.
\end{proof}

\begin{lemma}\label{toric}
For $n=d+1\ge2$,
\[
 F_n\le\TT_n=\frac{d!}{n}[u^d]\left(\frac{1+u-u^2}{(1-u)^2}\right)^n
 \le\frac{3d!}{10n}(1210/147)^n .
\]
\end{lemma}
\begin{proof}
On the weight torus take graph equations $T_i h_i=D_\lambda T_i$ for $1\le i\le d$, with $h_0=0,h_n=\sum\lambda$. The function $Q=\sum(h_i-h_{i-1})^2/2$ differs from $-E$ by a constant. Compactify weights by the smooth permutohedral toric variety $X$, whose permutation charts have coordinates $w_{\pi(j+1)}/w_{\pi(j)}$. Both sides' weight sections have hypersimplex class $H_i$ (divide by the product of the first $i$ weights in each chart). These classes are base point free.

Compactify $h$ by the common refinement $Y$ of $(\mathbb P^1)^d$ and $\mathbb P^d$ obtained by ordering negative coordinates in each orthant. This is the successive subdivision along infinity faces, smooth since nested negative subset indicators together with the positive axes form lattice bases. Let $l_i$ be the single-coordinate point classes and $L$ the projective hyperplane pullback. The infinity divisor is reduced of class $L$ since every negative subset ray has minimum $-1$. We have $l_i^2=0$ and $\int_Y L^{d-|I|}\prod_{i\in I}l_i=1$ by fixing those coordinates at general finite constants then intersecting with general linear equations.

Deform the graph to independent general sections of $H_i+l_i$. By Bertini on all strata this gives a smooth complete intersection $Z$ transverse to the boundary $D$ induced by the full toric boundary of $X$ and infinity on $Y$. Use the section
$dQ_{\rm gen}+\sum v_j\,d\log(w_j/w_n)$ of $\Omega_Z^1(\log D)(2L)$ for a general affine quadratic and constants $v_j$. At finite $h$ these sections span by affine linear terms and logarithmic characters. At infinity write $Q_{\rm gen}=U/(t_1\cdots t_r)^2$ in boundary parameters. After clearing poles any logarithmic normal coefficient equals $-2U$ on that stratum. Simultaneous vanishing would require a singular zero of the restriction of $U$, excluded by Bertini for the pulled-back system of quadrics on projective infinity. The top Chern number thus counts the general zeros and bounds our simple open zeros, which persist under deformation on the smooth open graph.

Full toric log cotangent bundles are trivial. Removing the zero-coordinate divisors of $Y$ gives total Chern class $\prod(1-l_i)$ by the residue sequence. Log conormal adjunction and the twist therefore give
\[
 \int_{X\times Y}\frac1{1-2L}\prod_{i=1}^d
 \frac{(H_i+l_i)(1-l_i)}{1-H_i-l_i}.
\]
Each factor expands as $\sum_{a\ge1}H_i^a+l_i(1+\sum_{a\ge1}a H_i^a)$. Integrating over $Y$ gives weights $w(0)=1,w(a)=a+2$ for $a>0$. The remaining intersections $\int_X\prod H_i^{c_i}$ are mixed Eulerian numbers by the toric volume formula. Append a zero to $c$, $|c|=d$. By \cite[Theorem 16.4]{post} the sum over cyclic shifts ending in zero equals $d!$. Each orbit has size $n$ since a repeated word would have a repetition count dividing both $n$ and $n-1$, contains a zero, and has constant weight product. This yields the coefficient formula. Evaluate the nonnegative series at $3/10$ for the last bound.
\end{proof}

\begin{lemma}\label{fold}
For $a\ge b\ge4$ we have $R_{a+b}>R_aR_b$.
\end{lemma}
\begin{proof}
By Lemma \ref{collide} it suffices to show
$8(b-1)\binom{2b-2}{b-1}F_{b-1}>\TT_b$.
Define $g_1,g_2,g_3=1,1,3$ and take equality in the first collision bound thereafter with $g$ in place of $F$. Positivity gives $g_j\le F_j$. For $4\le b\le43$ the smallest ratio using $g$ is $1440/408$ at four. For clarity the integer recurrence in the script uses $B_0=1$,
\[
 g_n=\sum_{i+j=n-2}\binom{n-2}i(B_iB_j-g_{i+1}g_{j+1}),\quad
 B_{n-1}=g_n+\sum_{r=1}^{n-1}\binom{n-1}r g_r B_{n-1-r},
\]
using the second row also at sizes two and three.

Take $p=\sum_{j=1}^{21}g_j z^j/j!$, $c=21/10$. Direct integer substitution gives $p(1/c)>1$ and $B_i/i!\ge(4/5)c^i$ for $0\le i\le20$. These are the initial coefficients of $B=p'/(1-p)$, so $B=p'+pB$ extends the bound to all orders. For $b\ge44$, $b-3>40=\deg(p'^2)$, giving
$F_{b-1}\ge(b-3)!(16/25)(b-2)c^{b-3}$
by the first collision inequality restricted to $p$. Using $\binom{2m}m\ge4^m/(2\sqrt m)$ (induct on $m$) gives a ratio at least
\[
 \frac{32}{15c^3}\frac b{\sqrt{b-1}}
 \left(\frac{4c}{1210/147}\right)^b>1 .
\]
The exponential base exceeds one and the prefactor exceeds one already at 44.
\end{proof}

\section{Real events and growth}\label{real}
\begin{proof}[Proof of Theorem \ref{main}]
The saddle in Section \ref{saddle} belongs to an open real set. Hilbert irreducibility with weak approximation \cite[Chapter 3, Theorem 3.5.3]{serre} preserves the degree of its irreducible energy polynomial and avoids denominators and exceptional loci on a rational specialization within this set. Indeed reducibility outside the discriminant locus is a thin
condition, by the covers parametrizing proper monic factors of each
possible degree. Transitivity excludes degree-one components.
The thin set can be avoided on a product of open sets at finitely
many new finite places. Ordinary weak approximation also imposes
the prescribed real open set. This realizes $R_n$. Use the appended isolated eigenvalue for $R_{n-1}$ when $n-1\ge4$, specializing the old roots within the open set first and then choosing the extra rational root.

Over a generic spectrum, the relative interior of each cut face is a product of full-support paths on disjoint labelled subsets. A face critical value is a sum of block critical values. Mirror and singleton terms are rational in the labels. Its degree is at most the product of the ordinary $R_j$ factors. Fold two such factors by Lemma \ref{fold} until just one remains. If its size is $r$, then $n-r$ is even or odd, and $R_{a+2}\ge2R_a$ gives the required maximum. The empty product costs one. These generic polynomial relations specialize on a common nonempty open set since the fibres there are finite and the choices finite.

We justify passing to exceptional simple spectra. The real isospectral family is proper over compact sets of spectra by the trace-square bound. On each face the spectral map is a submersion by independent endpoint charts. Locally it is a trivial family of manifolds with corners: lift base vector fields tangent to all incident faces in corner coordinates and patch by a partition of unity. Here one can use the actual nonnegative edges since the block spectral derivatives already have full rank. Away from face critical values take a free coordinate $y$ on the
smallest face through each point with $E_y\ne0$. In an adapted
neighbourhood the field $\partial_y/E_y$ is tangent to every incident
face and has energy derivative one. A partition of unity preserves
both properties. On a compact regular band the resulting flow gives
a product with the energy interval. There are finitely many face critical values by semialgebraicity and Sard's theorem.

An event $s$ must be approached by face critical values for nearby generic spectra. Indeed choose the offending side and reflect energy if necessary so it is the lower side. Inside any sufficiently small neighbourhood of $s$ choose seven strictly nested intervals $I_0,\ldots,I_6$, the first three wholly on the lower side and the last four straddling $s$. In the fixed trivialization alternate old and nearby energies starting with old. Their inverse images remain nested by uniform closeness. On components the maps $0\to2$ and $4\to6$ are bijections and $2\to4$ fails bijectivity by product bands on the regular parts. If the nearby spectrum had no face critical value in this neighbourhood, $1\to3$ and $3\to5$ would be bijections. Then $2\to3$ is injective from $0\to2$ and $1\to3$, and surjective from $1\to3$. Likewise $3\to4$ is injective from $3\to5$ and surjective from $4\to6$ and $3\to5$. This contradicts $2\to4$.

Choose a rational line through the specified rational spectrum meeting the good open set. Along a sequence tending to the original spectrum one of the finitely many cleared face polynomials applies repeatedly. Divide out its greatest common power of the line parameter at zero. The nonzero rational polynomial left at zero vanishes at $s$ and has degree no larger than before. This also proves the small-size assertion.
\end{proof}

\begin{proof}[Proof of Theorem \ref{growth}]
Write $a_j=A_j/j!$. Concatenating compositions gives $a_{r+s}\ge a_ra_s$. Lemma \ref{toric} gives positive convergence radius for $f$ and hence for $(1-f)^{-1}$. Thus $\alpha=\lim a_j^{1/j}$ exists and is finite. Since $F_j\le A_j$ and $F_{j+2}\ge2A_j$, the normalized $F_j$ have the same exponential rate. The polynomial $p$ above forces $\alpha\ge21/10$ by comparison with $(1-p)^{-1}$. The mirror counts are at most $2^j$, so the same rate holds for $R_j$ and $D_j$. For $0<z<1/\alpha$, the nonnegative sum $\sum_{l\ge0} f(z)^l$ converges, hence $f(z)<1$. Monotone convergence gives $f(1/\alpha)\le1$. The maximum in Theorem \ref{main} is bounded by the sum, whose two normalized series converge by this inequality and an index shift.
\end{proof}

\section{Four vertices and the scope of numerical inputs}\label{four}
Centre the roots and write $P=w^4-Tw^2-Cw+D$. Set
$x=(s+u,-s+v,-s-v,s-u)$, $b=(l,h,r)$,
$p=v/u$, $k=2s/u$, $q=k^2$, $\alpha_0=1-p$, $\beta=1+p$.
These are local symbols. Generically $u p\alpha_0\beta\ne0$ by the first size-four sample in Section~\ref{arith}
($u=1/2$ and $p=-3$ modulo 11). Evaluating $N$ at the two outer diagonals and using its leading coefficient gives
\[
 l/u^2=((1-k)^2-p^2)/\alpha_0,\quad
 r/u^2=((1+k)^2-p^2)/\alpha_0,\quad
 h/u^2=-\beta(\alpha_0^2-q)/(p\alpha_0).
\]
Write $G=p^3+3p^2+3p-1$, $J_0=p^3-p^2-5p+1$,
$\theta=2\alpha_0G+(2+7p-p^2)q$, $Y=4(p\alpha_0-1+p^2)$, $Z=-\alpha_0-4$ and
\[
 B=p((Y+Zq)^2-4q(4-\alpha_0^2)^2)+4(q-4)\beta\alpha_0(\alpha_0^2-q).
\]
Substituting into the characteristic coefficients gives
$T/u^2=\theta/(2p\alpha_0)$,
$C/u^3=k\beta(J_0-q)/(p\alpha_0)$ and $D/u^4=B/(16p\alpha_0^2)$.
Thus the following cubic and quadratic in $q$ vanish:
\[
 U=C^2\theta^3-8T^3p\alpha_0\beta^2q(J_0-q)^2,\qquad
 V=4D\theta^2-T^2pB .
\]
Their Sylvester determinant is $p^6(p^2-1)^3 F(p)$ with $\deg F=24$ and leading coefficient $64T^6\operatorname{disc}(P)$. For a short exact verification set $T=1$. Degrees in $C^2,D$ are at most two and three from the row counts. The script checks divisibility, degree and leading coefficient on $\{0,1,4\}\times\{0,1,2,3\}$. Homogeneity restores $T$.

At ordered roots $(-6,-2,3,5)$ the reduction of $F$ modulo 43 is irreducible of degree 24. The common root $q$ is unique at each generic $p$ occurring on
this locus. Indeed, the zero of the determinant in $p$ is simple,
since the residual factor is separable and the prefactors are units.
Two distinct common roots would give two independent evaluation
vectors in the kernel of the Sylvester matrix (or its transpose).
All cofactors would vanish, forcing the derivative of the determinant
to vanish as well. Now $\theta$ recovers $u^2$, and the cubic
coefficient recovers $k$ after one chooses $u$. The two choices
are exchanged by reversal. Every conjugate of $p$ occurs by extension
of embeddings, so the 24 conjugates already give exactly 48 points.

For an independent check on the value field write $U=f+gq+h_0q^2+iq^3$, $V=c+dq+eq^2$. Reducing $e^2U$ gives $Aq+B_0$ with
$A=ge^2-h_0de+i(d^2-ce)$ and $B_0=fe^2-h_0ce+icd$.
Put $M=2\alpha_0 GA-(2+7p-p^2)B_0$,
$L=M-p\alpha_0(2(1+p^2)A-B_0)$. Then $M(E/T)=L$ since $E=T-u^2(1+p^2+q/2)$. In the residue field the constant coefficients of $M^{43^j}L-L^{43^j}M$ for $j=1,2,3,4,6,8,12$ are $37,12,3,35,29,24,9$. Thus $M$ is nonzero and the ratio has degree 24. Monic normalization works over the local ordered-root ring at this specialization since the leading coefficient is a unit. Irreducibility lifts by integrality, and the independence of the first 24 powers of the ratio lifts by the nonzero determinant modulo the maximal ideal. Consequently the generic energy has degree exactly 24. Theorem \ref{main} gives $D_4=24$.

\subsection{Enumeration and growth}
\begin{proof}[Proof of Theorem~\ref{numbers}]
The four-vertex argument gives $F_4=2\cdot24+3=51$.
Appendix~\ref{five} gives $F_5=618$.
Appendix~\ref{six} gives $10710$ oriented ordinary points, hence
$F_6=10720$. The count uses two inequalities. The affine certificates
exhibit $5355$ distinct energies, each with its reversed pair. In a
common deformation the boundary consumes at least $10140+4980$
of the $25830$ available units after division by the edge signs.
The remaining $10710$ units therefore account for exactly these pairs.
Subtracting the mirror counts $10,10$ in the last two sizes and
dividing by two gives $304,5355$. The two consecutive values in
Theorem~\ref{main} are thereby ordered for these sizes. The
seven-vertex bound and the strict lower bound on $\alpha$ are proved
in Appendix~\ref{marks}. The upper bound follows from
Lemma~\ref{toric} by taking normalized roots.
\end{proof}

The recurrence in Proposition~\ref{rec} has large intermediate
degrees. It remains open here to give a small scalar recurrence,
to identify $\alpha$ exactly, or to show that $R_n$ is eventually
increasing. For a real spectrum, deciding \emph{which} critical
points give mergers poses an additional problem even if the
generic degree is known.

\appendix
\section{The count on five vertices}\label{five}
\begin{proposition}
The generic ordered fibre on five vertices contains precisely 608 ordinary points. Thus $R_5=D_5=304$.
\end{proposition}
We give the details of the upper bound since affine length at a modular sample alone would not bound the generic count. The calculations in this appendix use the directory \texttt{reproduction/five}.

\subsection{Two finite algebras}
Work at $p=1009$ and $\lambda^0=(-43,-16,-7,25,41)$. Put
$$
 F(z)=\prod(z-\lambda_i^0)=z^5-Tz^3-Cz^2+D z+R,\qquad
 (T,C,D,R)=(212,200,442,372)\pmod p .
$$
Use diagonal $(a,b,c,d,e)$ and edge squares $(l,h,g,r)$. For the lower bound the data in \texttt{rur608.txt} specify a monic squarefree polynomial of degree 608 and coordinates in its quotient algebra. The verifier \texttt{verify\_rur.py} evaluates the four coefficients of $N$ and the four centred spectral equations, checks separation by a linear form and tests invertibility of the Jacobian determinant, the edges and the end difference. The determinant test uses coordinates modulo translation. Over the algebraic closure each point therefore lifts uniquely over the complete local base with the four independent spectral parameters perturbed. This gives the claimed generic lower bound. A second implementation, \texttt{lower.cjs}, uses 304 energy roots and a quadratic extension.

For the upper bound set the trace to zero. Write the diagonal as
$(A+u,B+v,-2(A+B),B-v,A-u)$, and take the edges
$(L+i,E/2-L+j,E/2-L-j,L-i)$ with $2E=\sum(\lambda_i^0)^2-\sum x_i^2$.
Use the three remaining characteristic coefficients, the sums
$\sum b_i(x_i^q-x_{i+1}^q)$ for $q=1,2$, the two polynomial evaluations
$N(a)/l,-N(e)/r$ after cancelling, and $N(0),N(1)$. The two sums kill the top two coefficients of $N$. These nine rows are all necessary on full support.

Here are the finite checks in \texttt{upper.cjs}. Order monomials in the seven coordinates by weights $(1,1,1,1,2,2,2)$, breaking ties by reverse exponent comparisons in a fixed permutation. Reduce input rows, monomial multiples and differences of multiples with equal leading terms, retaining rows through weight 13. There are 708 monomials outside the leading multiples, all of weight at most nine. Each product of one of them by one variable has weight at most eleven and reduces into their span. Induction proves the dimension bound even if the critical-pair list was incomplete. For the zero spectrum, imposing in turn $a-c=1$ and $b-c=1$, the same calculation through weight eleven reduces $hg$ to zero in both cases. The keys use radix 32 and all exponents are below 32. Each elimination accumulates at most the number of columns times $1009^2$ before reduction, safely within exact integer range. Reversal covers the two other charts. A separate check
(\texttt{alternate.sing}) eliminates $e,r$ by trace and trace square,
uses the four coefficients of $N$ directly, and computes a standard
basis. It gives dimension zero, length 708, and zero remainders
for $hg$ in both normalized charts.

Take independent Gauss variables $t_i$ over the $p$-adics and perturb the first four roots to $\lambda_i^0+p t_i$, completing by trace. Extend the discrete valuation to a finite splitting field. This is a generic centred spectrum. There are 100 additional integral points of the nine equations:
\begin{itemize}
\item 30 of type $2+1+2$, with each pair realized by equal diagonals and squared half-gap;
\item 60 of types $2+3,3+2$, choosing the pair and the antisymmetric root of the mirror triple;
\item 10 full mirrors. For the degree-two antisymmetric polynomial $G$ and complementary cubic $H$, cancel the quadratic coefficient in $H-(z-c)G$. The linear coefficients are
$783,632,892,299,142,831,957,101,803,716$ modulo $p$. The remainder is $-2h(z-a)$, and $G=(z-a)(z-b)-l$ then gives the rest.
\end{itemize}
The end edges are nonzero, and $N$ vanishes blockwise. All points are distinct before reduction. Once integrality of ordinary points is proved, evaluate polynomials over the valuation ring simultaneously on all these and the ordinary points. The image is a submodule of a finite free module, hence free, of rank the number of points by interpolation over the fraction field. Modulo the maximal ideal this image is a quotient of the 708-dimensional algebra after scalar extension. This counts even points that coalesce under reduction.

\subsection{Ruling out poles}
Suppose instead that some coordinates have poles. Scale the diagonal by $\epsilon$, the squares by $\epsilon^2$, so all are integral with at least one unit before further translation, and $|\epsilon|<1$. Write $m$ for the new mean, so $\chi(z)=\prod(z-m-\epsilon\lambda_i)$, where $\lambda_i$ are the perturbed roots. We use valuation absolute values, $O$ for bounded ratio, $o$ for ratio of positive valuation, and $\sim$ for ratio reducing to one. A scale denotes any element of the indicated absolute value.

Put $P=(z-a)(z-b)-l,\ S=(z-d)(z-e)-r,\ Q=(z-c)S-g(z-e)$ and $X=(a-b)l$. The continuants give
\begin{align*}
 \chi&=PQ-h(z-a)S,\quad N=XQ+PK+h(z-a)D',\\
 K&=(c-d)g(z-e)+(d-e)r(z-c),\quad D'=(b-c)S-(d-e)r.
\end{align*}
Consequently for $X\ne0$
\begin{equation}\label{doublefactor}
 \chi+hV=-P^2K/X,\qquad V=(z-a)(S+P D'/X).
\end{equation}
Let $\rho$ have the largest magnitude among $\epsilon$ and the displacements from $m$ of the two roots of $P$. If $V(m+\rho w)$ reduces after scalar normalization to a nonzero constant, evaluation at either root shows $hV=O(\rho^5)$ coefficientwise in $w$. Divide \eqref{doublefactor} by $\rho^5$. Monic division preserves divisibility by the square of the reduced quadratic $P(m+\rho w)/\rho^2$. For $\epsilon=o(\rho)$ this forces the quadratic to be $w^2$ since the left side reduces to $w^5$ plus a constant, contradicting the choice of scale. Otherwise use $\rho=\epsilon$. No constant translate of $F$ has a squared quadratic factor: $F'$ is squarefree and the determinant of the coefficient rows of $1,F,F^2,F^3$ modulo $F'$ is 302, so the four critical values differ.

\paragraph{Nonconstant reduced diagonal.}
Centre at zero. The two zero-spectrum charts give $hg=0$ in the residue field. By reversing take $h=0$ there. Both blocks are nilpotent, so $b=-a,l=-a^2$. If $gr\ne0$ we must have $a\ne0$: otherwise the right triple is stationary and its two end evaluations force equal end diagonals. That common value is an eigenvalue, so trace and nilpotence force all diagonals zero. Now $S$ and $Q=z^3$ are coprime by the continuant recursion. Thus $X$ is a unit and $V$ reduces to a nonzero constant on the scale above, impossible. If $g\ne0,r=0$ then $e=0,d=-c,g=-c^2$ and $a^3+c^3=0$. The cancelled equation $N(e)/r=0$ gives $Xc=0$, a contradiction.

It remains that $h=g=0$ after reduction. Then $c=0,d=-e,r=-e^2,a^3=e^3\ne0$ there. Back in the valuation ring put $P=z^2+p'z+q,S=z^2+t'z+w,c=p'+t'$ and $B=(d-e)r$. Write $\eta=\max(|h|,|g|)$. In
$$
 N=X((z-c)S-g(z-e))+B((z-c)P-h(z-a))
 +(b-c)h(z-a)S+(c-d)g(z-e)P
$$
the leading three coefficients give $X+B,t'-p',w-q=O(\eta)$ successively. At $z=c$ we get $ge\sim ha$. For $|\rho|=\max(|\epsilon|,|p'|,\sqrt{|q|})$ the quadratic coefficient of $\chi=(z-c)PS-h(z-a)S-g(z-e)P$ gives $2ah+o(\eta)=O(\rho^3)$. After scaling, $\chi(\rho z)/\rho^5$ reduces to
$P_0((z-2p_0)P_0+\mathrm{const})$, $P_0=z^2+p_0z+q_0$. If $\epsilon=o(\rho)$ this forces $P_0=z^2$, impossible. Otherwise take $\rho=\epsilon$. A pair $x,y$ of roots of $F$ must satisfy $2xy-2(x+y)^2+T=0$ by the cubic coefficient. None does.

\paragraph{Constant reduced diagonal.}
Translate so $c=0$. Now all diagonals reduce to zero. Set $x=a-b,\ Z=(e-d)r,\ Y=X+bh$. The following equations will be used in the valuation ring:
\begin{align}
 Y&=Z+dg,\qquad aX-eZ+(b-d)Y=0,\label{rows5}\\
 J_0&=(a-d)aX+lY-gX=(e-b)eZ+rY-hZ,\label{j5}\\
 (a-e)J_0&=raX-leZ,\quad
 (a-e)((a-d)ax+(b+d-a)g)=ra(a-b-e+d).\label{k5}
\end{align}
Indeed the first three follow from the top three coefficients of $N$ by triangular elimination. The last identity is the cancelled end evaluation. Multiplying it by $l$ and using $Y=Z+dg$ yields the other identity. Alternatively these are the entries of the commuting multiplier obtained by multiplying each off-diagonal entry by the intervening edge product.

At reduction $l+h+g+r=lg+lr+hr=0$. If $h$ is a unit, rescale to $h=1$. Then the reduced squares are
$(t,1,-(1+t)^2,t(t+1))$. If $h$ reduces to zero then $l$ does also, giving the reversal of $t=-1$. Let $s$ be the largest diagonal magnitude. We have $s\ge|\epsilon|^3$ by the quadratic coefficient and $C\ne0$.

If $t(t+1)\ne0$, divide the diagonal by its scale and work with its leading coefficients. The constant term of $\chi$ is $o(s)$, giving $ahr+elg=0$. Equations \eqref{rows5}--\eqref{j5} give
\begin{align*}
 a&=Y+(1/t-1)X,& b&=Y-X,\\
 d&=(t-1)Y/(t+1)-X,& e&=(2t-1)Y/(t+1)-(2t+1)X/t .
\end{align*}
Thus $(X,Y)$ is proportional to $(t(t-1),t^2+t+1)$. With this normalization the quadratic terms of the second equation in \eqref{rows5} and the first in \eqref{k5}, multiplied by $t(t+1)$, give
$t(5t^4-2t^3+4t+2)=3t^4(t+1)(t+2)=0$, impossible.

At $t=0$ the first two equations give $d=-b+o(s)$ then $b,d=o(s)$. The cancelled evaluations at both ends give
$a(a-e)=o(s^2)$ and $e(e-a)=o(s^2)$. At least one of $a,e$ has magnitude $s$, so $a\sim e$. Put $A=a,\ R_*=\max(|A|,|\epsilon|)$. Equation \eqref{j5} gives $r\sim-l$. Now $d=-b+O(Al)+o(b)$ and $2A^2l+2b^2=o(\max(|A^2l|,|b|^2))$ by \eqref{rows5}. Thus $l\sim-b^2/A^2$ and $d\sim-b$. Expand
\begin{align*}
\chi={}&(z-a)(z-e)[z^3-(b+d)z^2+(bd-h-g)z+hd+gb]\\
&-l(z-e)[z(z-d)-g]-r(z-a)[z(z-b)-h]+lr z.
\end{align*}
The cubic coefficient gives $h+g=O(\max(|l|,R_*^2))$, the quadratic gives $b=O(R_*^3)$ by absorbing $O(Al)=o(b)$, and the constant gives $Al=O(R_*^5)$ since the two terms of this scale add. If $A=o(\epsilon)$ then $|b|=|\epsilon|^3$, contradicting $|Al|=|b^2/A|$. With scale $A$ the limiting polynomial is
$(z-1)^2(z^3-Vz-2k)+2k^2(z-1)$ for $k,V$ the reductions of $b/A^3,(h+g)/A^2$. This cannot be $(z-2/5)^5$. With scale $\epsilon$ instead, write $A,k,V$ for the corresponding reduced coordinates. For $c_j=[z^j]F(z-2A/5)$ we need
$A=5\lambda_i^0/3,\ V=A^2-c_3,\ k=AV-c_2/2,\ c_1=4Ak-A^2V+2k^2/A^2$.
All five tests fail.

\paragraph{The remaining end chart.}
Normalize $r=1,\ g=-1+\sigma$ with $l,h,\sigma$ reducing to zero. The first two equations of \eqref{rows5} give $e-2d=o(s)$ and $e^2-2d^2=o(s^2)$, hence $d,e=o(s)$. Put $R_*=\max(s,|\epsilon|),\ U=a+b,\ W=ab-l$. The coefficients of degrees three through zero are
\begin{align*}
 &W+U(d+e)+de-\sigma-h,\qquad ge-U(de-\sigma)-W(d+e)+h(a+d+e),\\
 &-Uge+W(de-\sigma)+h(1-de-a(d+e)),\qquad Wge+ha(de-1).
\end{align*}
They are $O(R_*^j)$ for $j=2,3,4,5$ respectively. The first gives $\sigma=-l-h+O(R_*^2)$. The second and \eqref{rows5} imply $d,e=O(s(|l|+|h|)+R_*^3)$. In the third absorb terms in $h$ with small coefficients to obtain $h=O((R_*^2+|l|)^2)$. Rewriting \eqref{j5} and the end equation using \eqref{rows5} gives
\begin{align}
 xl[(a-d)a+l-\sigma]+bh(l-1)-(e-b)eZ+hZ&=0,\label{side1}\\
 x[(a-e)((a-d)a-\sigma)-e+al]+ed(1-\sigma)+abh&=0.\label{side2}
\end{align}
If $|l|>R_*^2$ in valuation order (strictly larger magnitude), then $\sigma\sim-l,\ h\sim l^2$. We need $s|l|\ge R_*^3$: otherwise $s<|\epsilon|$ and the constant equation gives $e=o(R_*^3)$, contradicting the quadratic coefficient $-C$ after scaling. Thus $d,e=O(s|l|)$. The second of \eqref{rows5} divided by $l$ and \eqref{side1} divided by $l^2$ give $a^2-b^2=o(s^2)$ and $2(a-b)-b=o(s)$, impossible.

Now $l,\sigma=O(R_*^2),\ h=O(R_*^4),\ d,e=O(R_*^3)$. Denote the leading coordinates at these bounds by $L,V,H,D',E'$ respectively and those of $a,b$ at the first power by $A,B$. Set $X_0=(A-B)L,\ K_1=A^2+L-V$. Then
\begin{align*}
 X_0&=E'-2D',& (A+B)X_0&=0,& (A-B)(AK_1-E')&=0,& K_1X_0&=BH,
\end{align*}
\begin{align*}
 \chi_0(z)&=[(z-A)(z-B)-L](z^3-Vz-E')+H(z-A).
\end{align*}
If $|\epsilon|<R_*$ then $\chi_0=(z-(A+B)/5)^5$ and $(A,B)\ne(0,0)$. When $A=B$ one has $H=0$ and the cubic would have zero root sum, impossible. When $A\ne B,L=0$ one has $B=4A\ne0$ from the root $A$, then $H=0$, giving another root. Otherwise $B=-A\ne0$ and coefficient comparison gives $L=-A^2,\ E'=V=H=0$. Both roots of $P$ and the mean are then smaller than the scale. In \eqref{doublefactor} we have $X\sim-2a^3$, $S$ reduces to $-1$, $D'=O(R_*)$ (here denoting the polynomial), and $P=o(R_*^2)$ at the smaller scale $\rho$. Thus $V(z)/a$ in that equation reduces to one, already excluded.

Finally use scale $\epsilon$. Put $m_0=(A+B)/5,\ c_j=[z^j]F(z-m_0)$, so $\chi_0=F(z-m_0)$.
\begin{enumerate}
\item $A\ne B,\ L\ne0$. Then $B=-A,\ E'=C,\ A^2+L=(T+C/A)/2,\ H=-2LC/A$. The constant and linear terms require a common root of
$$
 4CA^3+(2R-3TC)A-3C^2,\quad
 -8CA^3+(4D-T^2)A^2+4TCA+5C^2 .
$$
Their gcd is constant.
\item $A\ne B,\ L=0$. If $H=0$ then $E'=A(A^2-V)$ makes $A$ a double root. Hence $B=0,\ A=5\lambda_i^0/4$. None has $c_2+A^3+2Ac_3=0$.
\item $A=B\ne0$. Here $H=0$. For two distinct sample roots $v,w$ one needs
$m_0=(v+w)/3,\ A=5m_0/2,\ L=(v-w)^2/4,\ V=A^2-L-c_3,\ E'=2AV-c_2$.
In all ten cases $LE'\ne0$ and $E'\ne A(3L-V+A^2)$. Yet \eqref{side1} gives $h=O(|x|R_*^3+R_*^6)$ and the second equation in \eqref{rows5} reads
$(a+b-d)xl=eZ-(b-d)bh$. Thus
$|x|R_*^3=O(R_*^6+|x|R_*^5)$, giving $x=O(R_*^3)$.
Hence $h=O(R_*^6)$, and reducing that second equation at order six gives $X_1=\overline{x/\epsilon^3}=E'^2/(4AL)$. Equation \eqref{side2} at order six gives $X_1(AK_1-E')+E'^2/2=0$, precisely the excluded equality.
\item $A=B=0$. Here $E'=C,\ L=R/C,\ V=T-L,\ H=D-LV$, with $LE'H\ne0$. Since $s<R_*$, the term $eZ$ of \eqref{rows5} forces $s\ge R_*^2$. Then \eqref{side2} gives $ex=O(s^2 R_*^2+R_*^6)=o(sR_*^3)$. Thus $x=o(s)$ and \eqref{side1} gives $bh=o(sR_*^4)$ although $|b|=s$.
\end{enumerate}
All residues and pair tests above are evaluated in the last block of \texttt{upper.cjs}. This exhausts the poles. The dimension argument gives $708-100=608$ as required. \qed

\section{Collisions with marked double roots}\label{marks}

\begin{proposition}\label{markedbounds}
For a generic labelled simple spectrum,
\[
 F_7\ge93886,\qquad R_7\ge46926 .
\]
With the additional lower bound $F_6\ge10720$, the growth constant
of Theorem~\ref{growth} satisfies $\alpha>3.001004$.
\end{proposition}

We keep some prescribed double roots while splitting a further pair.
This allows points constructed in one collision to serve as starting
points in the next. We count over the complex numbers, in the variables
$(x,b)$, retaining the order of the path. All numerical inputs below
are lower bounds.

\subsection{The critical points used in the construction}

For $r$ labelled double roots and $n-2r$ labelled
single roots, all centres distinct and generic, let $T_{n,r}$ count only
full-support critical points with invertible isospectral Hessian.
Other parts of the critical locus can have positive dimension.
Indeed, the nonleading coefficients of $P$ and $P_{2:n}$ are local
coordinates even with multiple roots. Successive monic divisions recover
the diagonal entries and the negatives of the edge squares as leading
remainder coefficients, with all the required divisors nonzero.
More explicitly, division of $P_{i:n}$ by $P_{i+1:n}$ gives quotient
$w-x_i$ and remainder $-b_iP_{i+2:n}$.

The critical equations remain $N=0$. The cyclic vector $e_1$ makes
every commuting matrix a polynomial in $J$, so a commuting skew matrix
vanishes. The usual commutators with the strict upper parts of $J^j$
minus their transposes, $1\le j<n$, therefore remain independent.
A relation would give a diagonal polynomial commuting with $J$, hence
a scalar, impossible by cyclicity for a nonzero combination of these
powers. They span the spectral fibre tangent space, and differentiation
of $E$ in this frame gives the coefficients of $N/P$ at infinity up
to a common nonzero factor. Thus the Hessian test at a critical point
is precisely invertibility of the joint Jacobian of the spectral and
$N$ rows. The open locus passing this test is quasi-finite over the
space of centres and has a well-defined generic count. By generic
simplicity for simple spectra, $T_{n,0}=F_n$. Any finite set of such
points persists upon splitting a double root, whence
$T_{n,r+1}\le T_{n,r}$. Here and below a construction on a nonempty
analytic open set bounds the generic count, since that set meets the
Zariski open set of constant count.

Write $\gamma_s$ for the derivative of the critical energy with
respect to a single root $s$ with all other centres fixed. Call a
block \emph{eligible} if its length is at least two and either its
spectrum is simple or it uses one of the multiple-root samples below.
We will need $\gamma_s\ne0$ generically for each single root of each
chosen eligible block. For a path $X$ of length $m$ set
\[
 U_X(w)=(w-x_m)P_{1:m-1}(w)+N_{1:m-1}(w).
\]
At a simple root $s$ we have
\begin{equation}\label{markres}
 U_X(s)=P_X'(s)p_{s,R}\gamma_s ,
\end{equation}
where $p_{s,R}$ denotes the last diagonal entry of the spectral
projector. It is nonzero by the continuant recursion.

To see this first for simple spectrum, append a vertex $y$ outside
the spectrum by an edge of square $\beta$, obtaining $Y$. Let $Q$
project onto its mode $\nu$ near $y$. Use the flow
$\dot Y=[Q_+-Q_+^t,Y]/2$, with $Q_+$ the strict upper part.
Commutation of $Q$ with $Y$ gives
$\dot\beta/\beta=Q_{m+1,m+1}-Q_{mm}=1+O(\beta)$.
The old block varies by $O(\beta)$, by the projector expansion at
the cut. The adjacent cofactor formula gives
$\dot E_Y=-N_Y(\nu)/P_Y'(\nu)$. Since $N_X=0$, the attachment
expansion of $N_Y$ gives $\lim\dot E_Y/\beta=U_X(y)/P_X(y)$.
On the other hand the root of $Y$ near $s$ is
$s+\beta p_{s,R}/(s-y)+O(\beta^2)$ by the determinant formula.
Constancy along the flow implies
$\dot s=-\beta p_{s,R}/(s-y)+O(\beta^2)$ for the old block roots.
By criticality $\dot E_X=\sum_s\gamma_s\dot s$. Hence
\[
 U_X(y)/P_X(y)=1+\sum_s p_{s,R}\gamma_s/(y-s).
\]
Take residues. When the other roots coalesce, the invertible joint
Jacobian allows analytic continuation in the spectral coefficients.
The derivative for the isolated simple root and its projector both
extend, proving \eqref{markres} in this case too.

For generic ordinary points the coprimality of $U_X$ and $P_X$
proved in Section~\ref{arith} suffices. For mirrors with at least four
vertices, specialize the two parity spectra to those of the
zero-diagonal path with all edge squares one. The mirror inverse by
monic divisions is regular there. From
$2E=\sum_s s^2-\sum_i x_i^2$ we have $\gamma_s=s$ there.
Either parity class contains a nonzero root and its labels can be
permuted freely. For lengths two and three the mirror energies are
$(a-b)^2/4$ and $-(a-b)(c-b)$, respectively, with $b$ the
antisymmetric root in the latter case. All required derivatives are
generically nonzero. For a singleton we set $\gamma_s=0$.

\paragraph{Initial values.}
Use the simple-spectrum lower bounds $1,1,3,51,618,10720$ in
lengths one through six as established before the seven-vertex step
in the proof of Theorem~\ref{numbers}.
The last input is used only in the growth calculation.
The multiple-root samples are
\[
\begin{array}{cclr}
m&r&\text{roots}&\text{points}\\ \hline
3&1&(1,1,-2)&1\\
4&1&(1,1,2,-4)&35\\
4&2&(1,1,-1,-1)&16\\
5&1&(1,1,4,10,-16)&462\\
5&2&(1,1,4,4,-10)&298
\end{array}
\]
Here are details for verifying the samples using the files in
\texttt{reproduction/seven}. Eliminate one diagonal by trace zero
and use the remaining $m-1$ spectral coefficients and all $m-1$
coefficients of $N$ as rows. Let $H$ be their Jacobian determinant
and $B=\prod b_i$. In lengths three and four,
\texttt{double\_sing.py} forms the continuants modulo $1009$ and
$32003$ separately, saturates these rows by $BH$, and computes the
quotient dimensions in the table. In each quotient adjoining any
of $B,H,U_X(s)$ for $s$ single gives the unit ideal. In particular
the points are reduced.

In length five the rows of \texttt{double5.txt} and
\texttt{twin5.txt} encode polynomials in increasing degree over
$\mathbb F_{1009}$. The first row gives a monic squarefree polynomial
in $z$ of degree $462$ or $298$. The next eight give the four
diagonals relative to the middle one, in path order, and four edge
squares. Insert zero in the middle and subtract the diagonal mean.
Modulo the first row, \texttt{verify5.py} checks the equations and
the identity
\[
 2z=\sum_{i=0}^6 39^i v_i,\quad
 (v_0,\ldots,v_6)=(x_1+x_5,x_2+x_4,x_1-x_5,x_2-x_4,
 b_1+b_4,b_1-b_4,b_2-b_3).
\]
Thus distinct roots yield distinct points. The gcd tests for $B,H$
and each $U_X(s)$ give one. The two calculations use the same
Jacobian test, invariant under the invertible change of trace chart.
Each solution lifts by Hensel's lemma over an unramified extension
with the indicated integral spectrum fixed. The isolated lifts are
algebraic, and the Jacobian and attachment units persist under generic
variation of the centres, including common translation. This proves
the stated lower bounds and the derivative condition by
\eqref{markres}. No upper bound on a generic fibre is inferred from
these samples.

\subsection{Placements and the recurrence}

Let $I_{n,r}$ be the initial bounds just listed, zero elsewhere.
Use $0\le r\le8$, setting $L_{n,9}=0$. Impossible indices have value
zero. When $s=n-2r-2\ge0$, distinguish two single roots
$\rho\pm\delta$. At $\delta=0$ place one copy of $\rho$ at each
end of an ordered list of $k+1$ nonempty blocks of lengths
$g_0,\ldots,g_k$ summing to $n$, with $k\ge2$. Put $e_{ih}$ double
centres in blocks $i,h$, $0\le i\le h\le k$, placing both copies
in block $i$ if $i=h$. Require $\sum e_{ih}=r$ and
\[
 u_i=g_i-\mathbf1_{i=0}-\mathbf1_{i=k}-2e_{ii}
      -\sum_{h<i} e_{hi}-\sum_{h>i}e_{ih}\ge0 .
\]
These are the numbers of remaining single labels. There are
$p=\sum_{i<h}e_{ih}$ split double centres. Bridge $i$ joins blocks
$i,i+1$. Impose two restrictions.
\begin{enumerate}
\item Adjacent blocks share at most one centre. A shared centre makes
the bridge \emph{special} unless both blocks are singletons. A special
bridge must have at least one eligible incident block. Let $q$ count
these bridges and call all other bridges ordinary.
\item Mark $[i,i+2]$ once if $e_{i,i+2}>0$ and both intervening
bridges are ordinary. Distinct marked intervals may share an endpoint
but no bridge.
\end{enumerate}
In increasing order of $n$ and, for given $n$, decreasing order of
$r$, define
\begin{align}
 B_{n,r}&=\sum
 \frac{s!\,r!}{\prod_i u_i!\prod_{i\le h}e_{ih}!}\,
 (k+q)2^{p-q}\prod_i L_{g_i,e_{ii}},\label{marksum}\\
 L_{n,r}&=\max\{I_{n,r},\,L_{n,r+1}+B_{n,r}\}.\label{markmax}
\end{align}
The sum runs over the allowed placements and is zero for $s<0$.
Use the initial samples whenever they attain the maximum. This holds
for every positive multiple-root entry through size five, as the
small table below verifies. Thus eligibility for a nonsingleton block
with positive count means $e_{ii}=0$ or $g_i\le5$.

\subsection{Simultaneous local spectral constraints}

We prove $L_{n,r}\le T_{n,r}$ by induction. Choose one of the counted
points in each block, with spectral coefficients and internal
isospectral coordinates $v$ as above. Denote the bridge squares by
$\beta_j$. For each split centre $\lambda$ in blocks $i<h$, and
also for $\rho$ in blocks $0,k$, retain the two corresponding simple
eigenlines of the separate blocks. Their symmetric bilinear forms
are nondegenerate by orthogonality of distinct generalized eigenspaces,
so normalized vectors can be chosen analytically. Work in disjoint
frequency discs, eliminating the complementary subspace by Schur
complement separately in each disc. Its resolvent is regular there,
even if it contains other multiple eigenvalues.

After removing units the local determinant has the form
\begin{equation}\label{markschur}
 (w-c_i)(w-c_h)-P_{ih}^{*}\mathcal B(w),
 \qquad P_{ih}^{*}=\prod_{i\le j<h}\beta_j .
\end{equation}
Here $c_i,c_h$ are the nearby zeros of the two Schur diagonal entries,
each factored by its simple linear factor. All quantities are local to
the centre under consideration. Changing one bridge sign conjugates
the path by a sign change on its right. Thus the diagonals are even
and the off-diagonal is odd exactly in the bridges between the lines.
The shortest term traverses each intervening bridge once. The
end-to-end resolvent of an intermediate block $a$ is the product
of its edges divided by its characteristic polynomial $P_a$.
Consequently at the cut, evaluated at $\lambda$,
\[
 \mathcal B_{\lambda,0}
 =p_{\lambda,i,R}p_{\lambda,h,L}
   \prod_{i<a<h}\frac{\prod_{\nu\ {\rm internal\ to}\ a} b_\nu}
                          {P_a(\lambda)^2}\ne0 .
\]
The same formula holds for $\rho$. These expansions are analytic in
the bridge squares. Replace the corresponding block roots by their
$c_i,c_h$, all unsplit double factors by the coefficients of the
nearby total monic quadratic factors, and the remaining single roots
by their nearby total roots. At the cut this is the identity in block
factor coordinates. These coordinates exist by coprimality of factors
at different centres within a block. The change is therefore locally
invertible, and we fix all total factors just introduced.

Set $K=k+q$, $\delta=\theta^K$, and take
\[
 \beta_j=\theta^2Y_j\quad\text{on ordinary bridges},\qquad
 \beta_j=\theta^4 Z_j^2\quad\text{on special bridges}
\]
with nonzero leading values. For a split exact double root write
$c_i,c_h=\lambda+h_\lambda\pm v_\lambda$. Vanishing of
\eqref{markschur} and its $w$-derivative at $\lambda$ gives
\[
 h_\lambda=-P_{ih}^{*}\mathcal B'(\lambda)/2,\qquad
 v_\lambda^2=h_\lambda^2-P_{ih}^{*}\mathcal B(\lambda).
\]
Let $d$ be the number of intervening bridges plus the number of
special ones among them. Divide $h_\lambda,v_\lambda$ by
$\theta^{2d},\theta^d$, respectively. The resulting equations at zero
solve first for the scaled mean and then for a nonzero square root.
For a special bridge use the one convention
$v_\lambda/\theta^2\to\sqrt{-\mathcal B_{\lambda,0}}\,Z_j$,
allowing both signs of $Z_j$. This gives a local chart at every
nonzero value with no duplication.

For the main pair put $c_0,c_k=\rho+h_\rho\pm\delta u$.
Subtracting the two evaluations at $\rho\pm\delta$ gives
$h_\rho=-P_{0k}^{*}(\mathcal B(\rho+\delta)-
\mathcal B(\rho-\delta))/(4\delta)=O(\theta^{2K})$.
Their average divided by $\delta^2$ gives the leading constraint
\begin{equation}\label{markconstraint}
 \prod_{\rm ord}Y_j\prod_{\rm sp} Z_j^2=C(1-u^2),\qquad
 C=1/\mathcal B_{\rho,0}.
\end{equation}
In the scaled equations the limiting $\mathcal B$ terms depend only
on the original cut points and $v$. Thus one can solve first for a
bridge variable by \eqref{markconstraint}, then for every scaled
mean and the chosen square roots, with invertible joint Jacobian.
All divisions above extend analytically to $\theta=0$. For nonzero
$\theta$ the remaining $k-1$ bridge variables, $u$ and $v$ are local
coordinates on the prescribed spectral fibre.

\subsection{Critical points on the scaled fibre}

Write $E_0(v)$ for the sum of the cut energies. In the local chart,
$E=E_0(v)+\theta^2\Phi+O(\theta^3)$. Indeed $d=1$ occurs only for
two adjacent singletons with the same root. At zero bridges their
energies vanish identically in their two diagonals, including all
second derivatives. Their $O(\theta)$ shifts affect a term linear in
a bridge square only at order three or higher. For $d\ge2$ the mean
shift is negligible and only $d=2$ contributes a root difference
at order two. The main pair contributes such a difference only for
$K=2$. Since the Hessian of $E_0$ at the selected point $v_0$ is
invertible, the internal critical equations determine
$v=v_0+O(\theta^2)$ analytically. In the reduced energy we can thus
evaluate $\Phi$ at $v_0$.

For an ordinary bridge let $A_j$ denote the linear response of energy
to its square at fixed effective roots and other spectral factors.
Opening this bridge alone suffices. If the adjacent spectra are
disjoint, their union remains fixed, since an effective root with
its other copy disconnected is a root of the joined pair. If two
singletons share a root the response is exactly one. Write
\[
 D_\lambda=(\gamma_{\lambda,i}-\gamma_{\lambda,h})
            \sqrt{-\mathcal B_{\lambda,0}},\qquad
 \Delta=\gamma_{\rho,0}-\gamma_{\rho,k}.
\]
On a special bridge $j$ abbreviate its $D_\lambda$ by $D_j$.
The preceding expansion yields, on \eqref{markconstraint},
\begin{equation}\label{markenergy}
 \Phi=\sum_{\rm ord} A_jY_j+\sum_{\rm sp}D_jZ_j
 +\sum_{[i,i+2]\ {\rm marked}}\ \sum_{\lambda\ {\rm split\ there}}
   D_\lambda S_\lambda+\mathbf1_{K=2}\Delta u,\qquad
 S_\lambda^2=Y_iY_{i+1}.
\end{equation}
Indeed the special bridge squares themselves have order four, and
the remaining splits with $d=2$ are exactly the marked ones.
For each of these $S_\lambda$ is the leading scaled half-difference
divided by $\sqrt{-\mathcal B_{\lambda,0}}$.

On a marked interval with $\ell$ split centres take $S$ equal to
the first $S_\lambda$, and choose the $2^{\ell-1}$ relative signs
of the others. Put $Y_i=S z$, $Y_{i+1}=S/z$. This is reversible
on the chosen square-root sheet. The constraint uses only $S^2$,
and the corresponding energy is
\[
 S(A_i z+A_{i+1}/z+D),
\]
where $D$ is the signed sum of the $D_\lambda$. The two simple
stationary ratios satisfy $z^2=A_{i+1}/A_i$ and give the coefficients
$A_*=D\pm2\sqrt{A_iA_{i+1}}$ of $S$. This takes place independently
on the edge-disjoint intervals. After eliminating the ratios the
problem is
\[
 \sum_j a_j z_j+\mathbf1_{K=2}\Delta u,\qquad
 \prod_j z_j^{m_j}=C(1-u^2),\qquad \sum_j m_j=K.
\]
The unpaired ordinary bridges have weight one, the special bridges
and combined intervals weight two. Put
$U=C\prod_j(a_j/m_j)^{m_j}$.

\paragraph{Nonvanishing.}
Every $D_j$ on a special bridge is generically nonzero. The blocks
share only the one root, and dilating the eligible one about that
root multiplies its nonzero derivative by the dilation factor,
leaving the other derivative fixed. For disjoint adjacent spectra
translate one of the blocks by $L$. Then $A_j=1+O(1/L)$.
In fact the joined polynomial for blocks with polynomials $P,Q$
is $PQ-\beta P^-Q^-$, where the superscript deletes the facing
endpoint. To keep $PQ$ fixed to first order one needs
$\dot P=P^-Q^-/Q\bmod P$ and the analogous expression for $\dot Q$.
In coordinates translated with each block these corrections are
$O(1/L)$, since $Q^-/Q$ has that order in the finite algebra
modulo $P$, by expansion at infinity, also when $P$ has repeated
roots. The internal energy derivatives in centred coefficients stay
fixed by translation and criticality. This gives the asserted response
including the direct contribution one.

On a marked interval the middle block shares no root with either
end. Otherwise the bridge would be special or the two incident blocks
would be singletons, impossible since the interval endpoint already
carries a root shared at distance two. Translating the middle block
far away sends both bridge responses to one and each $D_\lambda$
to zero by the displayed formula for $\mathcal B_{\lambda,0}$.
Thus every $A_*$ is generically nonzero. For $K=2$ both bridges
are ordinary and the middle block again has disjoint spectrum from
both ends, since each end contains $\rho$. The same translation
gives $|C|\to\infty$, with $\Delta$ unchanged and
$U/C\to1$ whether or not the interval is marked. Hence
$4U+\Delta^2\ne0$ generically.

These tests concern algebraic functions of just the indicated blocks.
Any labels shared with outside blocks vary with the tested labels.
Projection to the indicated centres is dominant, and on each local
block branch the indicated translation or dilation transports a
critical point by the same operation. Thus these tests exclude
identical vanishing on every branch in question. Finitely many choices
can be accommodated simultaneously for a fixed $n$.

\paragraph{Multiplicity of the construction.}
The constrained critical equations in logarithmic coordinates are
\[
 a_j z_j=m_j t,\qquad t^K=U(1-u^2),\qquad
 \mathbf1_{K=2}\Delta=\frac{2ut}{1-u^2}.
\]
For $K>2$ take $u=0$, giving $K$ simple solutions.
For $K=2$ they reduce to
$u=\Delta t/(2U)$ and $t^2(1+\Delta^2/(4U))=U$, giving two
simple solutions. All have $t\ne0$ and $u^2\ne1$. For fixed $u$
the restricted Hessian is $t\sum m_j(d\log z_j)^2$ on
$\sum m_j\,d\log z_j=0$, nonsingular since $\sum m_j=K\ne0$.
Elimination leaves the simple scalar equation in $u$ for $K>2$,
or the invertible two-equation system in $t,u$ for $K=2$.
The eliminated ratios have nonzero second derivatives as well.
Thus the leading reduced critical points are nondegenerate.
After division of the reduced gradient by $\theta^2$, the implicit
function theorem gives actual nondegenerate points for small nonzero
$\theta$. All bridges are then nonzero.

There are $K$ solutions per set of choices, $2^\ell$ choices on a
marked interval including its ratio, and two signs for each remaining
split centre off the special bridges. The special signs are already
recorded by $Z_j$. For each cut fix all square roots of nonzero
limiting constants once. Even if the signed derivative sums vanish,
the oriented half-differences give the marked $S$ and special $Z_j$,
so the ratio $Y_i/S$ is determined. Indeed the effective roots read from the solution
recover the signed leading half-differences, even when two leading
bridge squares coincide. Together with the bridge squares these
recover the ratios, the remaining signs and $t$. Thus each choice of
blocks gives $K2^{p-q}$ distinct points. The limiting zero edges
determine the cuts, block points and root assignments. The two
multinomial factors in \eqref{marksum} distribute the labels, with
no ordering of the two copies of a double root. Take one sufficiently
small nonzero $\delta$ and a fixed $K$th root for each $K$. All
these points coexist. Points persisting from $L_{n,r+1}$ have
full support in the limit and are disjoint from them. This proves
\eqref{markmax} as a lower bound and completes the induction.

\subsection{Finite counts and tabulation}

Direct summation of \eqref{marksum} gives the following entries.
\[
\begin{array}{c|rrr|rrr}
 n&B_{n,0}&B_{n,1}&B_{n,2}&L_{n,0}&L_{n,1}&L_{n,2}\\ \hline
 4&16&12&0&51&35&16\\
 5&144&104&0&618&462&298\\
 6&2184&1612&1014&10720&2626&1014\\
 7&40926&31236&21724&93886&52960&21724
\end{array}
\]
For these rows $L_{n,r}=0$ for $r\ge3$. Each placement in size seven
uses only blocks of size at most five. In particular the six-vertex
input is unnecessary for this row. Since $M_7=35$ and the ordinary
count is even, $R_7\ge\lceil(93886-35)/2\rceil=46926$.

For the growth calculation use \eqref{markmax} in all sizes with
the same cutoff $r\le8$. The file \texttt{table.txt} contains the
entries through $n=96$ starting at $n=0$. We give a method to
recompute the table without enumerating all compositions.
In a prefix of length $m$ containing the first $\rho$, let $c$ double
labels be complete and $a,b,d$ labels have one occurrence in the
last, penultimate or earlier blocks respectively. Then
$s'=m-1-2c-a-b-d$ ordinary single labels have been used. Record also
the last block type (singleton, eligible, other), whether the last
bridge was special, and whether the last two bridges formed a marked
interval.

Append a block of length $g$ closing $i,j,l$ labels from the three
groups, containing $t$ new complete labels and starting $u$ new
labels. With $\epsilon=1$ for the final block and zero otherwise,
require $v=g-2t-i-j-l-u-\epsilon\ge0$. The new state is
\[
 (c',a',b',d')=(c+t+i+j+l,u,a-i,b-j+d-l).
\]
Use nonnegative counts with at most eight labels in total, $i\le1$,
and enforce the two placement restrictions by the stored flags.
The final block requires at least two earlier blocks and no remaining
open labels. With $\sigma$ indicating a new special bridge, multiply by
\[
 M=L_{g,t}\binom{s'+v}{s'}\binom ai\binom bj\binom dl
 \frac{(c+a+b+d+t+u)!}{(c+a+b+d)!\,t!\,u!}\,
 2^{i+j+l-\sigma}.
\]
This chooses which labels close and partitions the enlarged label
set into old, complete new and open new labels. The first block uses
$L_{g,t}\binom{t+u}t$ with one place reserved for $\rho$.
Carry the count and its sum weighted by the accumulated bridge weight,
updating $(V,W)$ by $(MV,M(W+(1+\sigma)V))$, initially $W=0$.
Taking the final weighted sum gives \eqref{marksum}. This is the
calculation in \texttt{dp.py}. Alternatively give the four groups
independent label sets, so that the first block uses $L_{g,t}$.
Replace the three closing binomials and the factorial ratio by
\[
 \frac{c'!}{c!\,t!\,i!\,j!\,l!}\binom{d'}{b-j}.
\]
This partitions the completed set by origin, and separates the
newly aged labels from the older ones in $d'$. At the end only the
completed set remains. The latter calculation is implemented in
\texttt{check\_dp.cpp}, with direct short sums in \texttt{many.py}.

\subsection{A lower bound for the growth constant}

Use the lower-bound series
\[
 f=\sum_{n\ge1}L_{n,0}\frac{x^n}{n!},\qquad
 h=\sum_{n\ge2}L_{n,1}\frac{x^{n-2}}{(n-2)!},\qquad
 j=\sum_{n\ge4}L_{n,2}\frac{x^{n-4}}{(n-4)!}.
\]
Since $L_{n,r}\le T_{n,r}\le F_n$, these series and their derivatives
converge for $0<x<1/\alpha$. Moreover $f(x)<1$ there by comparison
with the full series in the proof of Theorem~\ref{growth}. Set
$g=f'$, $k=h'$, $a=(1-f)^{-1}$ and $S=a^2-1$.
Coefficientwise,
\begin{align}
 f''&\ge h+g^2 S,\label{markf}\\
 h''&\ge j+2gkS+2g^2ha^3+2(f'')^2S \notag\\
    &\hspace{1.5em}{}+2g^2 f''a^2(4a-1)+2g^4a^3(3a-1)+2g^2a^3 .
 \label{markh}
\end{align}
Indeed, with $m\ge1$ interior blocks the bridge weight in \eqref{markf}
is $m+1$, giving $\sum_{m\ge1}(m+1)f^m=S$.
Each endpoint carries one distinguished root and contributes $g$.
In \eqref{markh} there is one exact double label. Keeping it in one
block gives $2gkS+2g^2ha^3$ by choosing an end or one of the $m$
interior blocks. If split, first give it weight $2(m+1)$ in every
position. Choosing two ends, one end and one interior, or two
interiors gives respectively
\[
 2(f'')^2S,\qquad 8g^2 f''a^3,\qquad 6g^4a^4,
\]
using the multiplicities $1,2m,\binom m2$. A special bridge changes
$2(m+1)$ to $m+2$, a loss of $m$. The two end adjacencies therefore
cost $2g^2 f''a^2$, and the $m-1$ interior adjacencies cost
$2g^2(g^2-1)a^3$, since two adjacent singletons retain the old
weight. All nonsingleton blocks in a split placement here have simple
spectrum. Subtracting the losses gives \eqref{markh}.

For $0\le f<1$ define
\[
 J=h+g^2S,\qquad
 U=j+2S(gk+J^2)+2g^2ha^3+2g^2Ja^2(4a-1)
       +2g^4a^3(3a-1)+2g^2a^3 .
\]
The right sides increase weakly in all nonnegative arguments. Thus
$(f,g,h,k)'\ge(g,J,k,U)$. Track also $W_i=j^{(i)}$ for
$0\le i\le24$, using $W_i'=W_{i+1}$ for $i<24$ and $W_{24}'\ge0$.
All true derivatives are nondecreasing by positivity of coefficients.

For clarity we specify the complete rational comparison in
\texttt{precise.py}. Write $D=10^{14}$, $H=40000000$,
$[y]_D=\lfloor Dy\rfloor/D$ and $x_0=8/25$. Initialize each
derivative of order $i$ in series $r$ by
\[
 \left[\sum_{n=2r+i}^{96}
 L_{n,r}\frac{x_0^{n-2r-i}}{(n-2r-i)!}\right]_D .
\]
Use the pairs $(r,i)=(0,0),(0,1),(1,0),(1,1)$ and
$(2,0),\ldots,(2,24)$. At each step take $a=[1/(1-f)]_D$,
$S=[a^2]_D-1$, $J=h+[g^2S]_D$. In $U$ use $j=W_0$ and round
each of the five other displayed summands down separately by
$[\,\cdot\,]_D$. Increase each component by $[y/H]_D$ using its
indicated derivative lower bound $y$ at the old state, keeping
$W_{24}$ fixed. As $a\ge1$ and all summands are nonnegative, these
operations preserve lower bounds. Integration over each step
justifies the comparison by the left endpoint value of the derivative.

After $528872$ steps the terminal entries in \texttt{precise.expected}
are
\[
 x_*=\frac{1666109}{5000000},\qquad
 D f_{\rm low}=90905727311742,\qquad
 D g_{\rm low}=130914439712324349261 .
\]
If $1/\alpha\le x_*$ the claim already follows. Otherwise the lower
comparison is valid throughout, so $f(x_*)\ge9/10$ and
$g(x_*)\ge1309144$. By \eqref{markf}, $(1/g)'\le-S\le-99$
from $x_*$ to the radius. Positivity of $1/g$ therefore forces
\[
 \frac1\alpha\le x_*+\frac{1}{99\cdot1309144}
 =\frac{26992061058613}{81003285000000}
 <\frac{10^6}{3001004}.
\]
This proves the asserted strict bound.

\clearpage
\section{The six-vertex fibre}\label{six}
\let\sixsection\subsection
\let\sixsubsection\subsubsection
\newcommand{\sixno}[1]{C.#1}
\begin{theorem}
For generic centred spectral coefficients, the full-support critical system
on the labelled six-vertex path has $10710$ nonfixed points in diagonal and
squared-edge coordinates. Their $5355$ energies distinguish reversal pairs.
Including the ten fixed points gives $F_6=10720$.
\end{theorem}
We prove the nonfixed count directly. The fixed count uses the formula
$M_6=\binom63/2$ from the mirror count. The passage to real events at
rational spectra is a separate step in the proof of the main theorem. The rational coefficients
used below for certification serve only to exhibit complex points.

\sixsection{Equations and the two bounds}
Put $b_i=\alpha_i^2$ and write $x_i$ for diagonal entries. Empty
continuants equal one and a singleton gives $w-x_i$. Use
\[
 P_{i:j}=(w-x_j)P_{i:j-1}-b_{j-1}P_{i:j-2},\quad
 \chi=P_{1:n},\quad
 N=\sum_{i<n} b_i(x_i-x_{i+1}) P_{1:i-1}P_{i+2:n}.
\]
The system is $N=0$ with $\chi$ prescribed. Full support means
$\prod b_i\ne0$. Fixed means that $x$ and $b$ are both palindromes.
We always centre before matching the spectrum. If the displayed
polynomial has roots of mean $m$, this means replacing $w$ by $w+m$.
Write $[w^i]$ for coefficient extraction.

\sixsubsection{An upper bound for the degree before fixing the spectrum}
We need only an inequality on the cycle left after discarding cut,
constant-diagonal and fixed components. Retain translations temporarily.
Put $W_i=b_{i-1}-b_i$ with $b_0=b_n=0$. For the tridiagonal matrix $J$
with edges $\alpha_i$, expansion of
$\operatorname{tr}(\operatorname{diag}(W)(wI-J)^{-1})=-N/\chi$
by cofactors, then at infinity, identifies the coefficient ideal of $N$
with that of $G_j=\sum_i W_i(J^j)_{ii}$, $1\le j<n$.
These are polynomials in $x,b$ by closed walks.

At a generic point of a component let $p$ be the maximum number of parts
of a partition on each of which $W$ sums to zero. Fix such a partition.
The projection to $b$ has dimension at most $n-p$, since $b\mapsto W$
is a linear isomorphism onto the total-sum-zero space. The top diagonal
terms $\sum W_i x_i^j$ together with $j=0$ force each level set of $x$ to
have zero sum by Vandermonde inversion. Thus the fibre at infinity is
contained in a finite union of projective spaces of dimension at most
$p-1$. The affine fibre has dimension at most $p$. There are $n-1$
equations on $2n-1$ variables, so both bounds are equalities and the
system is a pure complete intersection. The projected $W$ is general in
the part-sum space. Its only zero sums are unions of parts. Consequently
the fibre closure at infinity contains the entire projective space of
partwise constant diagonals, by dimension.

If a cut is identically zero, its prefix is a union of parts. Taking
distinct limiting labels on the parts at infinity separates the block
spectra across all cuts. Indeed the scaled matrix tends to a diagonal
matrix and each part lies within one block. Hence generically the block
polynomials are coprime, and $N/\chi$ splits into block fractions.
Each cut component is therefore a product of full-support block
components by dimension. Conversely such products have dimension $n$
and are components.

Their multiplicities multiply in squared-edge coordinates. Translate
the blocks by large distinct multiples of $s$, and integrate the resolvent
trace above for $J/s$ around the individual clusters, dividing by $2\pi i$.
The integrals are in the local analytic ideal of the $G_j$, and vanish
on the whole cut plane. Their Jacobian in the cut squares tends to the
path incidence matrix on blocks. Indeed the diagonal term gives the
block sum of $W$, and the other closed walks have at least two steps off
the diagonal, giving $O(s^{-2})$ also after differentiation in the cut
squares. The expansion converges uniformly there and involves only
even edge powers. Deleting one row gives a unit minor. Write the chosen integrals as a matrix times the column
of cut squares, using their vanishing on the cut plane. On that plane
the matrix is precisely the invertible minor just obtained. Inverting
it in the local ring puts every cut square in the ideal. Modulo them the coprime
fraction decomposition recovers exactly the block ideals.

Give $x,b$ weights $1,2$. Weighted degree is the leading Hilbert-series
coefficient at $1$. The equations have weights $3,\ldots,n+1$, so
the total degree is $A_n=(n+1)!/2^n$. For full-support degree $B_n$
including multiplicity, product decomposition gives
$A_n=\sum_{k=1}^n B_k A_{n-k}$ with $A_0=1$. The numbers $2^n B_n$
are $2,2,8,44,296,2312$. Passing to actual edges multiplies degree by
$2^{n-1}$ by the free basis of squarefree edge monomials. Removing
translation changes no degree.

For $n=6$ the constant-diagonal plane has multiplicity at least four.
Indeed, fixing generic $b$ and $x_6=0$ gives an isolated origin by
the same highest-term argument. Even $j=2,4$ have order at least two
by closed-walk parity and $N(0,b)=0$. The other three orders are at
least one. The product lower bound follows by perturbing the initial
forms to a regular sequence and conserving local length.
The fixed locus contributes at least four further degrees, one for
each pair of relative signs on the two reflected edge pairs. These four
linear spaces have the full component dimension and are distinct from
the constant-diagonal component. Hence the retained degree is at most
$2312/2-4-4=1148$. This uses no irreducibility assertion.

\sixsubsection{A finite affine certificate}
Take uncentred coordinates $(a,b,0,d,e,f)$ followed by the five squares,
and subtract the mean from the diagonal. Prescribe
\[
 w^6+(-55w^4+77w^3-29w^2+51w-91)/100.
\]
Let $G$ denote the five coefficients of $N$ followed by the last five
spectral coefficient residuals, in descending order. The file
\texttt{centres.dat} gives ten complex coordinates per line as pairs of
integers divided by $D=6\cdot10^{88}$. Use the real-plus-imaginary
absolute-value norm and the maximum coordinate norm. For
$\rho=10^{-58}$, \texttt{affine.cjs} constructs a rational complex
matrix $B$ at each centre $v$ and checks
\[
 \|BG(v)\|<\rho/4,\qquad
 \|I-BG'(v)\|+\rho\|B\|\,\sup_{\|u-v\|\le\rho}\|G''(u)\|<1/2
\]
row by row, using the corresponding row norms of $B$. In particular
$B$ and the derivative throughout the ball are invertible. The map
$u\mapsto u-BG(u)$ contracts the closed ball into itself.

For clarity, the program expands $\chi$ by tiling the path with $w$,
negative centred diagonals and negative edge squares. Multiplying each
term by the sum of $x_{i+1}-x_i$ over its selected edges gives $N$ after
summation. This marks one edge, leaving independent tilings on either
side. There are $169$ tilings by the recursion $t_n=2t_{n-1}+t_{n-2}$
with $t_0=1,t_1=2$. Each term has at most seven affine factors,
each of norm at most $6K$ and derivative norm at most six for
$K=2+\lfloor\|v\|\rfloor$. Thus
$169\cdot7\cdot6\cdot36(6K)^5$ bounds each second derivative as a
bilinear form. All acceptance tests use integers. Truncation only
suggests $B$.

As a cross-check, the program evaluates both polynomials by the
continuant recurrence after reversal at seven distinct arguments at
each centre. It verifies the same characteristic polynomial and the
negative numerator. These identities also follow termwise by reflecting
the tilings, so reversal preserves simplicity at the certified roots.
All $2722$ balls avoid the five zero squares and $a=f$. The energy
$\sum b_i$ varies by at most $5\rho$. Including conjugates when the
imaginary part exceeds that radius in absolute value gives $2633$
additional energy balls. The minimum centre distance exceeds
$7\cdot10^{-6}$. Reversal gives a distinct second point for each
energy. These simple solutions persist under independent perturbations
of the five coefficients, with distinct energies between pairs. This
proves the lower bound $10710$ for a general spectrum.

\sixsubsection{One projective deformation}
Adjoin the spectral scale $\eps$ to the retained centred cone in
actual edges, and projectivize. Its dimension is five. Take independent
general degree-$j$ forms $d_j$ in the actual edges and centred diagonals.
Use the same family everywhere,
\[
 [w^{6-j}]\chi=c_j\eps^j+\eta^j d_j(x,\alpha),\qquad
 \eps=\eta z,\qquad 2\le j\le6 .
\]
For general nonzero $\eta$ the intersection is finite. Away from the
vertex the five form values vary independently, and the vertex is
excluded by $c$. The same incidence dimension argument avoids each
proper lower-dimensional exceptional set. The total available count,
divided by $32$, is at most $1148\cdot720/32=25830$.
At $\eta=0$ the chart $\eps\ne0$ is the generic affine problem. That
fibre is finite by dimension on each component, taking an empty fibre
on nondominant ones. Each distinct nonfixed point persists with at
least its $32$ sign lifts by local intersection conservation. Equivalently
one can work at smooth general points of each dominant reduced component.

At infinity write $D_j=c_jz^j+d_j(x^0,\alpha^0)$ at the limiting base.
When the base moves, its dependence in $D_j$ is retained. At any one
base the five evaluations are independently surjective by powers of a
nonvanishing linear form. No simultaneous interpolation at different
points is needed. In fixed-base calculations we homogenize with a
variable $v_0$ of weight one, multiplying the second summand by $v_0^j$.
At $v_0=0,z\ne0$ set $z=1$. In each weighted count below the spectral
source has dimension one less than the target after this normalization,
so misses general $c$. At $z=v_0=0$ we check nilpotence separately.
At finite points the incidence variety over a smooth source is smooth
by evaluation, of dimension equal to parameter dimension. Generic
smoothness gives simple roots and avoids proper lower-dimensional
subsets, including $z=0$. This applies componentwise, with multiple
components treated by length where specified. Weighted counts follow
by pulling back each coordinate by its weight power and dividing by
the product of the weights, with stabilizer orders at exceptional points.

A transverse special witness persists for a complex open set of
parameters and hence on a nonempty Zariski open set by constructibility
of the existence of a prescribed number of distinct regular roots.
All the finitely many open requirements intersect in the same irreducible
parameter space. Bounded spectral targets can be treated as parameters
in eliminations and substituted back before lifting. After one common
finite base change in $\eta$, every small square with nonzero scaled
limit has two analytic square roots after extracting its power. Simple
initial solutions lift by the implicit function theorem. At isolated
multiple roots we conserve the whole local length of the square system
in scaled coordinates, by local flatness of an isolated complete
intersection in a one-parameter deformation. All chart changes are
invertible for $\eta\ne0$ up to the stated finite covers. We count only
full-support nonconstant nonfixed lifts, so no assumption on the
component of a boundary point is needed.
In particular, at a nonzero parameter all divided factors are units
in the relevant local ring and the chosen nonzero square roots are
local coordinates on an \'etale cover. The local equations therefore
compute the intersection length on the retained complete-intersection
locus. A cluster of length two uses two units of the degree bound
even if it stays supported at a single point.
With a diagonal normalization there are $32$ sign choices. With one
actual edge fixed to one there are $16$. In moving actual-edge curves
some signs are already counted. Division by $32$ is made on the
aggregate, without requiring sign symmetry of the perturbation.

\paragraph{Uniform choice of perturbation and order of lifting.}
We detail the quantifiers behind this argument. Let
$\mathcal P=\prod_{j=2}^6(\CC\times H_j)$, where $H_j$ is the
space of homogeneous forms of degree $j$ on the centred coordinates
and actual edges. This is an irreducible affine space. For a fixed
signed base $b\ne0$, the map to $(c_j,d_j(b))_{j=2}^6$ is onto:
choose $\ell(b)=1$ and use multiples of $\ell^j$. Thus each
nonempty Zariski open requirement on these ten numbers has dense
open inverse image, even if two such evaluations are dependent.
Where a later target is needed to avoid zero at several previously
determined initial roots, fix the earlier data first. A nonzero
slope in the unused target at each root excludes only finitely
many proper affine hyperplanes in its coefficient space. This
applies in particular to the weak square in KJ.

For moving bases, work on local sections of the scaling action.
After eliminating unit pivots, suppose the remaining source has
dimension $r$ and the $r$ conditions have rank $r$ in the parameters
at each point of the designated smooth locus. Then the incidence
there is smooth of dimension $\dim\mathcal P$. Components that
do not dominate $\mathcal P$ are avoided, and on the others a
general fibre is smooth of dimension zero in characteristic zero.
For any exceptional stratum of dimension $e$ it suffices to have
rank greater than $e$ along the stratum, by the same dimension
estimate. Only the rank at a single point is used, not evaluation
onto the product of all its neighbours. The loci where these
rank tests are unavailable must be examined separately, as in the
weighted base calculations below. The derivatives in source
coordinates include variation of the evaluated forms.

All the lower bounds concern finite tuples of initial data. They
can be imposed together by intersecting finitely many dense opens
in $\mathcal P$. At the ordinary endpoint the two last families
will first be imposed as a \emph{single} such condition. The
auxiliary specialization used there is fixed before this step.
On the resulting open one can first take general $c$ and then
general forms, since the projection of a nonempty open of this
product contains a nonempty open.

Fix these data. In each normalized chart keep the spectral targets
as independent variables during any division and add the equations
equating them to the actual moving targets. A square of order
$\lambda$ with limiting coefficient $u\ne0$ is lifted using
$\alpha=\eta^{\lambda/2}a$ and $a^2=u+o(1)$.
After a common root substitution the derivative $2a$ is a unit.
For positive order these signs cannot change the limiting
evaluation. For order zero they are part of the base. At an
isolated zero of the scaled square system, adjoining the deformation
parameter and then setting it to zero gives a system of parameters
in the regular local ambient ring. It is a regular sequence in
either order. Thus the parameter is a nonzerodivisor in the
deformed quotient, finite locally over the parameter disc after
shrinking around the isolated cluster. It is then flat, so the
length is conserved. Use a single sufficiently small nonzero
parameter for all these finite clusters. Finiteness of the global
intersection holds there as well: the bad incidence for nonzero
parameter is generically avoided in the product with the parameter
line, hence for a general fixed tuple only finitely many nonzero
parameter values need be excluded.

We use two recurring calculations. A centred product of a squared
monic quadratic and a monic quadratic, plus a free constant, cannot
be $w^6$ unless the constant is zero and both factors are powers of $w$.
A nonzero constant would give a squarefree difference.
A second calculation concerns an isolated base where elimination of
the second, third and sixth spectral rows leaves initial forms
\[
 D_4-D_2^2/4,\qquad D_5-D_2D_3/2
 \tag{\sixno{1}}
\]
in $z,v_0$. These are generally coprime, as seen by taking
$D_2=D_3=0,D_4=z^4,D_5=v_0^5$. The local length is $20$.
Throughout, letters are local to their chart and orders refer to
$\eta$ unless another parameter is specified.

\sixsection{Nonzero limiting diagonals}
\sixsubsection{A four-block and a pair}
Normalize $x_1+x_2=1$. On the nilpotent four-block put
$a=(P+R)/2,d=(P-R)/2,b=1-a,c=-1-d$ and squares
$(ab-q,H,cd-u)$ with $2q=1+H-PH$, $2u=1+H+PH$.
Impose the constant coefficient of the four-block characteristic
polynomial and the linear and constant coefficients of its numerator.
The other characteristic conditions already hold. Write $\alpha$ for
the quadratic numerator coefficient. In \texttt{nonzero.py}, function
\texttt{four\_two} checks simple zeros $(P,R,H)$ modulo two primes,
with all squares and $\alpha$ units. At $47$ they have $P=0$ and
$(R,H)=(25,35),(28,40),(33,22),(35,29)$. At $4021$ take both first
signs in
\[
 (\pm3355,2359,3022),\quad(\pm3595,2496,2706),\quad
 (\pm3487,3215,3597),\quad(\pm2615,3999,1842).
\]
At $P=0$ the linear numerator row vanishes identically, so the first
four lift with $P=0$ and are distinct from the other eight.
Here and below simple finite-field points lift in unramified local
extensions and give isolated algebraic solutions in characteristic
zero, hence complex solutions. Attach $(y,-y)$ with square $-y^2$
and $2y^3=\alpha$.

Locally the four characteristic coefficients and the lower two
coefficients of its monic numerator $W$ are coordinates by the same
Jacobian. The pair has coordinates $R_2=w^2+pw+q$ and numerator
$\beta$, with derivative $-6y^2$ at fixed $R_2$. At bridge square
$h=0$ the numerator gives $\beta=-\alpha$, then $P_{1:4}=WR_2$.
Trace gives $[w]W=-2p$. These unit eliminations persist with $O(h)$
corrections. Hence $\chi=R_2^2(w^2-2pw+u)+hC(w)$ with $u=W(0)$ and
$C(0)\ne0$ at the base by the consecutive continuant recursion.
The weights of $p,q,u,h$ are $1,2,2,6$. The squared-quadratic test
gives $720/24=30$ per base, with nonzero bridge by the independent
constant target. Both orientations give $12\cdot3\cdot2\cdot30=2160$.

\sixsubsection{Three pairs}
Set $A_1=1,A_2=B,A_3=C$. At scale $s$ use pair diagonals
$(A_i,-A_i-sp_i)$, internal square $-A_i^2-sp_i A_i-s^2 q_i$,
$P_i=w^2+p_iw+q_i$ and $\sum p_i=0$. Write $X,Y,Z$ for the internal
squares times the respective diagonal differences. For bridges
$-s^4H/B,-s^4J/(BC)$ the leading terms of $\chi(sw)/s^6,N(sw)/s^4$
are
\[
 P_1P_2P_3-HP_3-JP_1,\qquad
 X(P_2P_3-J)+YP_1P_3+Z(P_1P_2-H),
 \tag{\sixno{2}}
\]
where $(X,Y,Z)=-2(1,B^3,C^3)$ at zero. These follow by continuing
the six-term recurrence.

For later rescalings it is useful to keep the exact correction terms.
Write the two bridge squares as $s^4d,s^4e$, and put
$U_i=sw-A_i$, $V_i=sw+A_i+sp_i$,
$B_i=-A_i-sp_i-A_{i+1}$ for $i=1,2$ in the last definition.
Grouping matchings by their bridge subset gives
\begin{align*}
 s^{-6}\chi(sw)&=P_1P_2P_3-dU_1V_2P_3-eU_2V_3P_1+s^2deU_1V_3,\\
 s^{-4}N(sw)&=X(P_2P_3-eU_2V_3)+YP_1P_3+Z(P_1P_2-dU_1V_2)\\
 &\quad+s^2dB_1U_1(V_2P_3-s^2eV_3)
       +s^2eB_2V_3(P_1U_2-s^2dU_1).
\end{align*}
Here $X,Y,Z$ retain their full dependence on $s$.

\paragraph{Distinct traces.}
Take $s=\eta$. Restore homogeneous $[A:B:C]$ on
$E=\{A^3+B^3+C^3=0\}$. The cubic numerator row and trace give
$(i,k,j)=(p_1,p_2,p_3)=\tau(C^3-B^3,A^3-C^3,B^3-A^3)$.
The next two rows give $q_\nu=q+p_\nu^2$ by Vandermonde inversion.
Set $f=ik+ij+kj$, $b=ikj=k(k^2+f)$,
$D=q-f$, $S=H+J$, $T=Hj+Ji$. Direct expansion gives
\[
 D=(D_2-2f)/3,\quad S=f^2+3Df+3D^2-D_4,\quad T=-D_2b-D_5.
\]
The remaining equations are
\begin{align*}
 -2b-D_3&=0,\\
 (2fS-3kT-D(3k^2+f)(3k^2+4f))/\tau&=0,\\
 b^2+D^2(f+D)+kT+(k^2-D)S-D_6&=0 .
\end{align*}
The middle division is polynomial. On the projective bundle of lines
in $\cO_E(-2)\oplus\cO_E(1)\oplus\cO_E$ with coordinates
$(\tau,z,v_0)$ let $H'$ be the dual tautological class and $F$ the
plane class from $E$. The three classes are $3H'+3F,5H'+8F,6H'+6F$.
Indeed $\tau$ has class $H'-2F$. The coordinate divisors have empty
common intersection, so $(H'-2F)(H'+F)H'=0$ and $F^2=0$,
$\int (H')^2F=3$.

At $\tau=0$ one needs $D_3=(A^3-C^3)D_5=0$ and
$D_6=DD_4-2D^3$. Three independent conditions on two parameters
are avoided, and when $A^3=C^3$ two conditions on one parameter
remain. At $\tau\ne0,z=v_0=0$ one obtains $b=f^2(10f+9k^2)=0$,
forcing $f=k=0$, impossible. Elsewhere the target rows $3$, $4$
or $5$, and $6$ vary independently since $f,k$ do not vanish together.
This excludes $v_0=0$ and any finite exceptional base set, including
collisions and $ABC=0$. Generally the line in $S,T$ misses the origin
for general $D$, so neither bridge is forced zero. For clarity, on $z=1,v_0=0$ the first equation gives
$b=-c_3/2$. After multiplying the middle equation by $\tau\ne0$,
the minors in $(c_3,c_4,c_6)$ and $(c_3,c_5,c_6)$ are $-2f$ and $3k$.
The source here has just two dimensions, one on $E$ and one for
$\tau$. At $z=v_0=0$ instead, $D=-2f/3$, $S=f^2/3$, $T=b=0$,
and the last equation reduces to $f^2(10f+9k^2)/27=0$.
The class product is $3\cdot90(1+8/5+1+1)=1242$. Internal signs and bridge signs
contribute $8\cdot4/32=1$.

On each internal sign sheet the nonzero limiting edges are
$\pm\sqrt{-1}\,(A,B,C)$ coordinatewise. Thus every $d_j$ restricts
to a form of degree $j$ on the plane cubic. When $ABC\ne0$ and
$\tau\ne0$, the trace and cubic equations have independent
differentials in the $p_i$. The quadratic and linear numerator rows
then give two independent conditions on the $q_i$, with coefficient
rows proportional to $(A^3,B^3,C^3)$ and $(A^3i,B^3k,C^3j)$.
The change from $(H,J)$ to $(S,T)$ has determinant $i-j$ up to sign.
For a general base, $D(3k^2+f)(3k^2+4f)\ne0$ for general $D$, so
the line in $(S,T)$ cannot equal the image of either $H=0$ or $J=0$.
The exceptional finite base set is avoided by the three independent
evaluations above. More explicitly, on a fixed fibre away from
$\tau=0$ and $z=v_0=0$, use rows $3,6$ and either $4$ or $5$,
with coefficients in the middle equation proportional to $-2f,3k$.
This argument uses evaluations at one moving point at a time.
The same incidence argument applies for every sign sheet with the
original common tuple of forms.

\paragraph{Zero traces.}
For $p_i=0$ the cone on $E$ with extra coordinate $z$ meets
$D_3=D_5=0$ in $45$ transverse points. The vertex and any prescribed
finite set of rulings are avoided by independent evaluations.
Put $(a,k,j)=(Y-Z,Z-X,X-Y)$, $f=ak+aj+kj$, $b=akj$,
$V=Xa^2+Yk^2+Zj^2=-9XYZ$. Now
\[
 q_i=M+t(a,k,j)_i,\quad M=D_2/3,\qquad
 ZH+XJ=t^2V,\quad H+J=3M^2+t^2f-D_4 .
\]
The constant spectral row
$M^3+Mt^2f+t^3b-M(H+J)-t(Hj+Ja)=D_6$
is cubic in $t$. Indeed, setting $U=3M^2+t^2f-D_4$ gives
$kH=t^2V-XU$ and $kJ=ZU-t^2V$. The cubic coefficient is
\[
 b-\frac{j(V-Xf)+a(Zf-V)}{k}=\frac{2a^2j^2}{X-Z},
\]
where the last equality uses $Y=-X-Z$.
Independent $D_6$ gives three simple roots avoiding $tHJ=0$.
In the direction $p=\lambda(a,k,j)$ the linear numerator row has
derivative $2tV\ne0$. This gives $135$ further points.

\paragraph{One small end.}
Normalize $q_2=1$, so $s^2$ is the original middle constant.
Start with $p_i=0$, $(q_1,q_3,H,J)=(0,-1,0,-1)$ and
$B_0^3=C_0^3=-1/2$. Given $s,x=q_1,H,T_2=[w^4]\chi(sw)/s^6$,
solve the numerator, trace and $T_2$ equations. In the linearization,
the quartic row fixes $Y+Z$, the odd rows and trace fix the $p_i$,
the spectral row fixes $q_3$, then the constant and quadratic rows
fix $J,Z-Y$. If $Q,K$ are the scaled last four-block characteristic
polynomial and numerator, the full numerator reads $XQ+P_1K+HG_1$.
Thus the scaled characteristic polynomial is $P_1^2 M-HV$ with
$M=-K/X$ and $V(0)\to-1$.

For $x=H=T_2=0$, $P_1=w^2+pw$, $M=w^2-2pw+3p^2$.
Solving $Q=P_1M,K=-XM$ through degree five in $s$ gives
\[
 p=\frac{B_0 C_0(C_0-B_0)}6s^3+
 \left(\frac{73B_0^2 C_0^2}{36}+\frac{5B_0}{48}+
 \frac{C_0}{48}\right)s^5+O(s^7).
\]
Function \texttt{endpair} solves each order by the same linearization
over the nine-dimensional cubic-pair algebra. The symmetry
$(s,p_i)\mapsto(-s,-p_i)$ bounds the corrections by
$O(s(|x|+|H|+|T_2|))$. Write the first term as $\kappa s^m$,
$m=3$ for unequal roots and $m=5$ otherwise, when $\kappa=-8B_0/9$.
Set $\rho=\eta/s$, $s=\eta^{1/(m+1)}u$,
$(x,H,T_2)=(\rho^2 v,\rho^6 k,\rho^2D_2)$.
Then $p/\rho\to t=\kappa u^{m+1}$ and at scale $\eta$ the spectrum is
\[
 (w^2+tw+v)^2(w^2-2tw+D_2-2v+3t^2)+k .
\]
The same quadratic test gives $30$ roots with $tk\ne0$.
Each gives $m+1$ choices, and exactly two representations by $s$.
Both orientations give $30\cdot6\cdot4=720$ and $30\cdot3\cdot6=540$.

\paragraph{Bridge cancellation.}
Set $H=1$, $s^4=-Bb_2$, $p_i=q_i=0$ initially, $J=-1$,
$B_0^3=-2,C_0^3=1$. With $\rho=\eta/s$ and targets
$T_j=\rho^j D_j$, omit the linear numerator row and third spectral
row. The remaining nine equations determine $(p_i,q_i,J,Y,Z)$
including trace. Function \texttt{cancelpair} finds determinant
$-144$ and, at $s=0$, linear numerator coefficient
\[
 -2T_5(T_6-T_2T_4/3+2T_2^3/27)+O(\rho^{12})
\]
with third spectral coefficient $O(\rho^{11})$. The computation
substitutes in (\sixno{2}) and cancels each residual weight with the inverse
constant Jacobian. The derivative of that numerator coefficient
in $s$ at the base is $-X(2/B_0-1-1/C_0)$ by the two bridge products.
Its derivatives in the nine dependent variables vanish there.
The displayed derivative is nonzero by absolute values.
Thus $s=\rho^{11}$ times a unit for each of the three simple
roots of $D_3=0$, taking the bracket and $D_5$ nonzero.
Since $\eta=s\rho$, the cover gives $9\cdot3\cdot12/4=81$.
All four choices of $s$ preserve this chart.

Indeed, if $s$ is replaced by $\zeta s$ for $\zeta^4=1$, the
$p_i,q_i,\rho$ are multiplied by $\zeta^{-1},\zeta^{-2},\zeta^{-1}$
respectively, with $H,J$ unchanged. In the small-end chart the
subgroup $\zeta^2=1$ is exactly the group preserving $q_2=1$.
These actions are free for $s\ne0$, independently of edge signs.
For cancellation, setting $\eta=\lambda^{12}$ and
$s=\lambda^{11}u$ gives $\rho=\lambda/u$. After division by
$\rho^3$ the third spectral equation limits to $D_3=0$.
After division by $\rho^{11}$ the linear numerator equation
has the form $a u^{12}-2D_5(D_6-D_2D_4/3+2D_2^3/27)=0$,
where $a=-X(2/B_0-1-1/C_0)\ne0$.
Thus the scale equation is simple at all twelve choices.
The divisions are valid for the full targets since the expansions
were obtained first with the scaled targets independent.
The bridge orders distinguish these rows. The first two have
$(4,4)$, cancellation has $(11/3,11/3)$, and a small end has
$((4+6m)/(m+1),4/(m+1))$ up to reversal.

\sixsubsection{Two pairs separated by two singletons}
Let the outer left diagonal entries of the three pairs be $1,x_3,C$,
$C_0^3=-1$. First put $x_3=\eta u$, $x_4=\eta v$, middle square
$\eta^2 T$, bridges $-\eta^3 H,\eta^3J/C$. For scaled outer quadratics
$P,Q$ put $m=w-u,n=w-v$. The initial equations have
\[
 \chi_0=PQ(mn-T)-HQn-JPm+HJ,\quad
 N_0/2=P(mn-T)-Hn-Q(mn-T)+Jm .
\]
The highest numerator coefficient first fixes $C_0$ with nonzero
derivative. The next two give $Q=P$, then $J=H,u=v$ on $H\ne0$.
By trace $P=w^2+uw+q$. The spectrum
$[P(w-u)-H]^2-TP^2$ gives $720/(2\cdot3\cdot2)=60$.
At nilpotence both monic cubics obtained using $\sqrt T$ are $w^3$.
Thus $T=q-u^2=-uq-H=0$. At the sole projective base $u=1$ put
$a=q-1,b=-q-H$. The rows
$2a-T=D_2,2b-2T=D_3,b^2-Tq^2=D_6$
solve with $T$ of order at least six and leave (\sixno{1}).
Choose the two $C_0\ne-1$ to exclude reflection. This gives
$2(60-20)=80$ with $HT\ne0$.

Next put $\eta=\tau^4$, $\sigma=x_3=\tau u$, $\rho=\eta/\sigma$,
and use the three pair polynomials $P=w^2+pw+q$,
$R=w^2+p_2w+q_2$, $Q=w^2+p_3w+q_3$ at scale $\eta$.
Take bridges $-\eta^4 H/\sigma,\eta^4 J/(C\sigma)$,
$2H=-K+\rho L$, $2J=K+\rho L$.
The top numerator row gives $C=C_0(1+u^3\tau^3/3)+O(\tau^4)$.
The next two solve $Q=P+O(\tau^3)$, since modulo $\tau^3$
they come from $R(P-Q)$. Thus $p_2\to-2p$ by trace.
Modulo $R$ divide the scaled numerator by $-2\rho$. Its limit is
\[
 L-Kw+Kp+u^4(P^2\bmod R-K/2).
\]
In detail, putting $Q-P=\tau^3(\Delta p\,w+\Delta q)$, the
unreduced limit differs from $L-Kw+Kp+u^4(P^2-K/2)$ by
$uR(\Delta p\,w+\Delta q-u^3P)$, as checked by \texttt{centre}.
Thus the constant term includes $-u^4K/2$ and determines $L$.
The linear term gives $K=6u^4p(q-q_2+3p^2)$.
The limiting spectrum $P(PR+K)$ forces $P=R=w^2,K=0$ at
nilpotence. Weights $1,2,2,4$ give $45$ roots away from the vanishing
factors. All four choices of $u$ are distinct diagonal coordinates.
The leading middle diagonals are opposite and nonzero. This gives
$3\cdot4\cdot45=540$.

\sixsubsection{Two triples and their degenerations}
Let $L,R$ be the block polynomials, $X,Y$ their numerators in path
order, $h=b_3$, $T_L=P_{1:2},T_R=P_{5:6}$ and
$X_2=b_1(x_1-x_2),Y_2=b_5(x_5-x_6)$. Exactly
\begin{align*}
 \chi&=LR-hT_LT_R,\quad N=XR+YL+hD,\\
 D&=(x_3-x_4)T_LT_R-X_2T_R-Y_2T_L .
\end{align*}
Read each triple from the outer end. With nilpotent diagonal
$(a,-a-c,c)$ and $A=c-a\ne0$, the squares are $a^3/A,-c^3/A$
and the numerator in that order is $pw+q$, where
\[
 Ap=2a^4+a^3c+ac^3+2c^4,\qquad
 Aq=-ac(a+c)(2a^2-ac+2c^2).
\]
If $A=0$, nilpotence gives $a=c=0$. The two displayed forms have no
common projective root, and $q^3/p^4$ is nonconstant on directions.
Thus the map to $(p,q)\ne(0,0)$ has finite fibres. Away from ramification
these and the characteristic coefficients are coordinates, since
the two remaining characteristic rows after trace have edge determinant
$\pm A$. This holds also at $q=0$ by its five simple directions.

\paragraph{The moving curve.}
Match $p,q$ of the two triples read from outside. In $\PP^7$ after
both traces, block nilpotence and matching have degrees $2,3,2,3,3,4$.
They form a complete intersection by finite fibres off zero and
affine dimension two at zero. The degree is $432$. Every nonzero
component dominates the common $(p,q)$ plane before projectivizing,
so is generically reduced. The fixed portion has degree $4\cdot6$,
from the left block complete intersection and four relative signs.
At zero diagonals there are four lines, each of multiplicity two.
Indeed at general outer squares $u,v$ the left block has
$c=a+a^3/u$ and $p=6ua+O(a^3),q=-6ua^2+O(a^4)$.
Matching the other block gives outer diagonal $(u/v)a+O(a^3)$
and a remaining quadratic coefficient $-6u(1-u/v)\ne0$.
The residual curve therefore has degree $432-24-8=400$.

For clarity, a nilpotent triple with numerator zero has zero
diagonals and two opposite squares. A nonzero numerator has only
finitely many preimages, also in actual edges, since the direction
is determined up to a finite set by $q^3/p^4$ (use the poles for
$p=0$), and the scale is then finite. This bounds the affine
dimension by two on both strata. Hence the six homogeneous equations
have the expected codimension, and each component away from the
zero fibre dominates the numerator plane. At its general point
the two blocks are unramified, and the four choices of relative
signs on the diagonal copy of the triple locus are disjoint.
At a general point of each zero line, the outer squares are local
coordinates in place of the outer edges, since they are nonzero.
The two characteristic equations per block first determine the
inner square and the inner diagonal for fixed outer data.
The linear and quadratic matching calculation therefore measures
the full transverse length. The residual curve has no component
over $q=0$, so that locus and all intersections with the removed
curves give only finitely many exceptional rulings after adjoining $z$.

For $q\ne0$ the map $(U,V)\mapsto XU+VL$ on degrees at most
$2,1$ is invertible since $X,L$ are coprime. Thus $R=L+O(h)$,
$Y=-X+O(h)$ and $[w^2]L=O(h)$ by trace. With
$[w]L=\eta^2 u,L(0)=\eta^3 v,h=\eta^6 H$, the spectrum is
$(w^3+uw+v)^2+\kappa H$ where $\kappa=-T_L(0)T_R(0)\ne0$
by consecutive continuants. Solve $u=D_2/2,v=D_3/2$ and
$\kappa H=D_6-v^2$. Intersect (\sixno{1}) on the projective cone over
the degree-$400$ curve with extra coordinate $z$. The vertex is
excluded by $c$ and independent $d_4,d_5$ avoid all exceptional
rulings. The bridge is nonzero by $d_6$. Internal signs are already
counted, so the contribution is $400\cdot4\cdot5\cdot2/32=500$.

\paragraph{Five directions at $q=0$.}
Call the three directions with both squares nonzero I, the direction
$c=0$ J, and $a=0$ K. For each ordered pair of directions there
are three relative scales from matching $p$. Write
$X=\alpha(w-r),Y=\beta(w-s),\Delta=r-s$,
$P=(L-L(r))/(w-r)$, $k=L(r)$. The top row determines
$\beta=-\alpha+O(h)$ and the quotient by $w-r$ determines
$R=L+\Delta P+O(h)$. Trace gives $[w]P=(r+s)/2+O(h)$.
The remainder is
\[
 \beta\Delta k+hD(r)=0. \tag{\sixno{3}}
\]
For J the inner square $g$ satisfies $r=c+O(g)$ and
$L(c)=-g(c-a)$, so $k$ is $g$ times a unit and $T_L=P+O(g)$.
For K the outer square $l$ similarly gives $r=a+O(l)$, $k/l$
a unit, and $T_L(r),X_2$ divisible by $l$. Divide (\sixno{3}) by $l$
to solve $\Delta=O(h)$. These statements follow by deleting the
isolated vertex in the continuant and numerator.

In the $q=0$ charts the local coordinates may be taken to be the
three coefficients of each block and its two numerator coefficients,
before removing the common scale. Fix the nonzero left slope $\alpha$
locally by this scale. If a diagonal normalization is preferred, this
is a local change of section with invertible derivative along the
scaling orbit. After replacing $L$ by $(w-r)P+k$, the equations for
the top coefficient, quotient and trace have successive pivots
$1,\alpha I_3,2$ up to signs. At J and K the derivative of
$L(r)$ in the cut square at the nilpotent base is respectively
$-(c-a)$ and $-(a-c)$, since $L'(0)=0$.
For K on the right in KK, $R(s)=k+O(h)$ by the quotient formula.
Both outer squares therefore have a nonzero coefficient of order
three whenever the scaled $r^3+ur+v$ is nonzero.

For II give $r,s,P(0),k,h$ weights $1,1,2,3,6$.
Equation (\sixno{3}) sets the leading $k=0$ on $\Delta\ne0$.
The spectrum is $(w-r)(w-s)P^2+\kappa H$, with $H$ the scaled
bridge. The squared-quadratic test gives $60$ per base and
$r\ne s$ breaks any reflection. The total is $27\cdot60=1620$.

For JI the unit $D(0)=-\alpha T_R(0)$ at the base gives
$h\sim-\Delta k/T_R(0)$ of order four. At leading order
\[
 P=w^2+(r+s)w/2+u,\quad R=(w-s)P+k,\quad
 \chi_0=R^2-\Delta(w-s)P^2 . \tag{\sixno{4}}
\]
Weights $1,1,2,3$ give $120$. At nilpotence $k=0$ forces all zero.
If $\Delta k\ne0$, setting $w=t^2+s$ factors the expression into
coprime $R\pm\sqrt{\Delta}\,tP$. They must be $(t\pm q)^6$ with
$q^2=-s\ne0$. Comparing even and odd parts forces the same
coefficient $[t^4]R=[t^2]P$ to equal $15q^2$ and $10q^2/3$.
Thus only $\Delta=0$ remains with base $r=s=u=k=1$.
In the chart $r=1$, write $V=[w]R,W=R(0)$. Rows two, three
and six determine $V,W,\Delta$, since they are $2V+O(\Delta)$,
$2W+O(\Delta)$ and $W^2+\Delta s u^2$. Hence $\Delta$ has
order at least six, leaving (\sixno{1}). The contribution is
$2\cdot3\cdot3(120-20)=1800$.

For KI and KK, $T_L$ starts with $c(w-r)$ after scaling, and
$T_R$ has the corresponding form for a right K. Take $h$ of order
five and four respectively. Absorbing units in $H$, the spectra are
\[
 (w^3+uw+v)^2+H(w-r)^i,\qquad i=1,2 .
\]
Here $u=D_2/2,v=D_3/2$. For KI solve $D_4=u^2$ then rows five and
six for $H,r$. This gives $2\cdot3\cdot3\cdot4=72$.
For KK solve $H=D_4-u^2,2Hr=2uv-D_5$, then
$4(D_6-v^2)(D_4-u^2)-(D_5-2uv)^2=0$ of degree ten in $z$.
Only the two unequal relative scales are used, giving $20$.
In both charts the smooth parameterization by $u,v,H,r,z$ avoids
$H=0$ and $r^3+ur+v=0$, ensuring nonzero outer squares.
For KK the possible extraneous $H=0$ would force two independent
equations on $z$.

\paragraph{KJ and the weak square.}
Write the diagonals as $(a,b,1,d,e,f)$ and the squares as
$(l,t,h,g,j)$. Their limits are $(0,-1,1,0,-F,F)$ and
$(0,-1,0,0,-F^2)$, where $F^3=-1$.
Put $N_i=[w^i]N$, $\chi_i=[w^i]\chi$.
Solve $N_4=N_3=N_2=N_1=N(a)/l=\chi_5=0$ and
$\chi_4=2U,\chi_3=2V$ for $(b,d,e,f,l,t,g,j)$.
Here $N(a)/l$ is a polynomial by the recurrence.
Over the rational basis $1,F,F^2$ the determinant is $-452984832$.
Function \texttt{kj} uses that same inverse at each weight through
five for weights $(1,1,2,3)$ on $a,h,U,V$. Put
\begin{align*}
 (W_4,W_5,W_6)&=(\chi_2-U^2,\chi_1-2UV,\chi_0-V^2),\\
 x&=a+h/2,\quad S=x(x^2+U+9h^2/8)+V,\\
 k_0&=1+F^2,\quad j_0=(1-F)/2+F^2,\quad
 L_0=k_0a/2+(1+5F^2/4)h,\\
 M&=F^2(3a/2+11h/4)-F(a/2+h/4).
\end{align*}
Writing $O_i$ for weight at least $i$, the checked identities are
\begin{align*}
 W_6&=hS+O_5,\qquad l=h+O_2,\\
 W_4-j_0W_6&=-3h^2(3x^2+U+9h^2/16)/4+O_5,\\
 W_5-(k_0-L_0)W_6&=-3xh^2(3x^2+U+9h^2/8)/4+O_6,\\
 E_*&=hg+(F^2-M)W_6=O_6 .
\end{align*}
At leading order set $U=D_2/2,V=D_3/2,S=0$ and equate the two
displayed right sides of degrees four and five to $D_4-U^2,D_5-2UV$.
This gives degrees $3,4,5$ in $x,h,z$. With $z=v_0=0$, either
$h=0$ forces $x=0$, or $x^2=-3h^2/16$ contradicts $S=0$.
At $v_0=0,z=1$ the three parameters $x,h,U$ determine four targets.
At finite points $h=0$ would require both expressions (\sixno{1}) zero.
The incidence is smooth with parameters $x,h,z,U$. Thus there are
$60$ simple roots per base.

The naive leading term $g=-F^2 S+O_4$ cancels.
On the sixth spectral row, using hats for scaled variables,
\[
 g=\eta^5\{\eta^{-6}E_*-(F^2-M)(D_6-\widehat V^2)\}/\widehat h ,
\]
where the full moving target is used before taking the limit.
The limiting coefficient has slope $-F^2/\widehat h$ in $d_6^0$,
unused in the initial solution. It is generally nonzero. Replace
the square-root equation for $g$ by this equivalent expression
modulo the sixth row and take both roots after base change.

One can implement this substitution by adjoining the scaled actual
edge $y$ with $\alpha_4=\eta^{5/2}y$. Keep $U/\eta^2,V/\eta^3$
independent until imposing their target equations. Modulo the
sixth row, the new equation is exactly
\[
 \widehat h y^2=\eta^{-6} E_*-(F^2-M)(D_6-\widehat V^2).
\]
The right side is regular after the base change by the weighted
identity for $E_*$. At $\eta=0$ the other initial equations are
independent of $y$, and the new diagonal derivative is
$2\widehat h y\ne0$. For nonzero $\eta$ this recovers precisely
$\alpha_4^2=g$, since $h$ is then a unit.
Thus KJ gives $2\cdot3\cdot60=360$. JJ was covered by the two
central singletons and is never added here.

\sixsubsection{Two adjacent end singletons}
Use diagonals $(a,b,1,d,e,f)$ and squares $(l,h,t,g,r)$ at the
base $(0,0,1,-1,\xi,-\xi)$ with $\xi^3=-1$, $l=h=g=0$,
$t=-1,r=-\xi^2$. Denote the pair polynomials by $P,Q,R$ and
their numerators by $X,Y,Z$. Let $W,V$ be the last four-block
polynomial and numerator, $U,J$ those on the last three.
Then
\[
 \chi=PW-h(w-a)U,\qquad
 N=XW+PV+h(w-a)((b-1)U-J).
\]

At the base the quotient of $N$ by $P$ is $V$. For the partial
derivative in $e$ and the two coefficients of $R$, keeping $g,h$
and the other coordinates fixed, use $V=(Y+Z)Q+Y(R-Q)$ at $g=0$.
The three pivots are units since $Y=-2$ and
$\partial Z/\partial e=-6\xi^2$ at fixed $R$.
Trace solves the linear coefficient of $Q$.
Use weights $1,1,2,2,4,6$ on $a,p,q,u,g,h$ where
$P=w^2+pw+q$, $u=Q(0)$. The quotient equation gives
$Y+Z=O(\eta^3)$ and the other two differences in $R-Q$
are $O(\eta^4)$. Hence the leading $Q=w^2-pw/2+u$.
Write $G=\xi g$ after scaling, $W_0=Q^2+G$,
$Lw+M=W_0\bmod P$. The leading remainder gives
$a=-M/L,h=-P(a)(2a+p)L/2$, nonzero on an open set as checked
at $(p,q,u,G)=(1,2,3,4)$. The spectrum $PW_0$ forces all four
parameters zero at nilpotence. This gives $3\cdot2\cdot45=270$.

Indeed the remainder is $XW+h(w-a)((b-1)U-J)\bmod P$,
with $X=-P(a)(2a+p)$ and $((b-1)U-J)(0)=-2$ at the base.
Its scaled limit is $X(Lw+M)-2h(w-a)$.
At the indicated test point $(L,M,a,h)=(-21/4,1/2,2/21,2900/441)$.

The limiting ordered block sizes separate all the preceding
families except for the explicitly separated scales and numerator
directions within a family. Their subtotal is
$2160+3338+4372+270=10140$.

\sixsection{Zero limiting diagonals}
For asymmetric block patterns below, fix one nonvanishing actual
edge to one. The factor $16/32$ cancels the two orientations.

\sixsubsection{An end singleton and a five-block}
Use diagonals $(a,b,c,d,e,f)$ and squares $(l,t,1,g,r)$.
Write $P,N_5$ for the last five-block and $Q,J$ for the last four.
Then $\chi=(w-a)P-lQ$ and
$N=(w-a)N_5+l[(a-b)Q-J]$.
Take diagonals of order five and $l$ of order six. At zero diagonal,
spectral rows two and four solve $g=-(1+t)^2,r=t(t+1)$ with unit
Jacobian. The first-order part of $N(a)/l$ is
$r(a-b+c-d+e-f)$. In particular $J(a)$ contributes at first order.
This and trace solve $a$ and the common right translation, with
determinant of absolute value six after division by $r$.
In the quotient by $w-a$ the corrections to $N_5$ have orders at
least $11,16,11,16$, above the respective leading orders $5,10,5,10$.

For the five-block calculation translate to $d=0$.
The linear rows of $N_5$ give the plane
\[
 b=ry+(1-t^2)x,\quad c=r(y-x),\quad
 e=t(t-1)y-rx,\quad f=t(2t-1)y-(2t+1)(t+1)x .
\]
The other two rows start with binary quadratics. Function
\texttt{onefive} in \texttt{algebra.py} takes their resultant,
obtaining $t^6(1+t)^7 W(t)$, with ascending coefficients of $W$
\[
 16,\ 64,\ 68,\ -20,\ 420,\ 948,\ 932,\ 444,\ -40.
\]

The linear rows have $(e,f)$ minor $t(1+t)^3$ and $b-c=(1+t)x$,
so the plane coordinates are regular throughout this locus.
At a common direction, use the quadratic with a simple root
there to eliminate that direction. Such a quadratic exists, since
otherwise both would be divisible by the same squared linear form.
The remaining local equation in $t$ has a simple zero, by the
product formula for the resultant in an affine chart avoiding roots
at infinity.
The eight roots are simple and avoid $0,-1$. Each gives a unique
transverse common direction, since a simple Sylvester determinant
zero has corank one and the common linear factor varies transversely.
The linear part of $P(0)$ does not vanish there by the checked gcd.
Translation does not affect that linear part since the unperturbed
polynomial is $w^5$. Spectral row three gives $D_3=0$, row five
determines the nonzero radial magnitude, and row six fixes $l/\eta^6$
since $Q(0)$ is a unit. This contributes $8\cdot3=24$.

\sixsubsection{The interior triple}
Normalize the second actual edge to one. Use diagonal
$\eta(a,b,c,d,e,f)$ with $b+c+d=0$ before recentering and squares
$(\eta^4l,1,t,\eta^4g,\eta^2 r)$, $t\to-1$.
Write $\delta=\eta^2$ and $b=x+j,c=-2x,d=x-j$.
For $P=w^3+uw+v$ and $A=yw+I$, the characteristic polynomial and
numerator on the middle triple after scaling, the recurrence gives
\begin{align*}
 J&=1+t=-\delta(u+3x^2+j^2),\\
 \delta v&=2\delta x(x^2-j^2)+Jx-(2-J)j,\qquad
 \delta y=(6-3J)x+Jj,\\
 I&=-xy+((2-J)j^2+3Jjx)/\delta .
\end{align*}
Thus $x=\delta y/6+O(\delta^2)$, $j=-\delta v/2+O(\delta^2)$
by unit pivots. Put
\begin{align*}
 Q&=(w-e)(w-f)-r,\quad Z=r(e-f),\\
 U&=\delta(w-c)(w-d)-t,\quad V=\delta(w-b)(w-c)-1,\\
 D&=(a-b)U-t(c-d),\quad G=(d-e)V-(b-c).
\end{align*}
The exact scaled equations, with $\eta^6,\eta^7$ removed respectively,
are
\begin{align*}
 \chi_*&=((w-a)P-lU)Q-g(w-a)V(w-f)+\delta^2 lg(w-c)(w-f),\\
 N_*&=(w-a)(AQ+PZ+g(w-f)G)\\
 &\hspace{12mm}+l(DQ-UZ-\delta^2g(a-b+d-e)(w-c)(w-f)).
\end{align*}
At leading order $U=1,V=-1,D=a,G=e,I=0$. Write
$s=e+f,q=ef-r,M=u+s^2-q,n=v-sq$.
The top rows, the value at $a$ divided by $l$, and the lower quotient
rows give
\begin{gather*}
 y=-Z,\quad sZ=0,\quad aQ(a)=Z,\\
 ZM+ge+la=0,\qquad Z(n+fM)+la(a-e)=0 .
 \tag{\sixno{5}}
\end{gather*}
When $l$ is small the evaluation uses the polynomial quotient.
For the second row use the cubic coefficient plus $(a+e+f)$ times
the quartic. Its exact expression is
\[
 r(e^2-f^2)+\delta[g(d^2-e^2)+l(a^2-b^2)]+I .
 \tag{\sixno{6}}
\]

\paragraph{Nonzero $Z$.}
Set $f=-e$, $E=e^2+r$, $B=la/Z,C=ge/Z$.
Then $a(a^2-E)=2er$, $l=(a^2-E)B,g=2rC$,
$u=-E-C-B,v=-eC-aB$ and
\[
 X=(w^2-aw-B)(w^2-E)^2-C(w-a)(w+e)(w^2-E-2r)
\]
is the initial spectrum before recentering. The cubic constraint is
primitive linear in $r$. Weights $1,1,2,2,2$ give $720\cdot3/8=270$.
If $a=1$ and $X=(w-1/6)^6$, then
$r=(1-e^2)/(1+2e)$, $B=-(5/6)^6/(1-E)^2$ and
$C=-B-2E-15/36$. The denominators cannot vanish by the cubic
and evaluation at one. Evaluating at $-e$ and comparing the cubic
coefficient gives
\[
 r^2(e^2+e-B)=(e+1/6)^6,\qquad 2E-C(e-1)=-20/216 .
\]
The reduced numerators are coprime over $\QQ$ by \texttt{algebra.py}.
At $a=0$ the relation $er=0$ forces $e=r=0$ under nilpotence.
For $r=0$ use the factor $w^2-e^2$, and for $e=0$ use the constant,
quartic and quadratic coefficients $-Br^2,-B-2r-C,r^2+2Br+3Cr$.
This leaves the sole base $B=1,C=-1$.

In the $B=1$ cover put
$F(w)=(w-a/6)^6+\sum_{i=2}^6 D_i(w-a/6)^{6-i}$,
$T_i=[w^{6-i}]F$. Rows two through four solve $C,e,r$ by unit
linearization, giving $C=-1-2E-T_2$ and initial terms
\[
 (e-a)_3=T_3-2a^3,\quad
 r_4=a(e-a)_3-3a^4-2a^2T_2-T_4 .
\]
The remaining three initial forms in $a,z,v_0$ are
\[
 -2a^2(e-a)_3-3ar_4,\quad
 \frac{F(a)-F(-a)}{2a},\quad F(a).
\]
Indeed the spectral difference is linear and we use its divided
difference at $a,-e$ and its value at $a$. The corresponding values
of $X$ have order at least eight. The divided difference is polynomial.

More explicitly, after solving rows two through four the difference
$X-F$ is linear in $w$. Taking its divided difference and one value
is a triangular change of the two remaining coefficients, valid
even at $a+e=0$. In the resulting power series ring
$a+e=2a+O(3)$ has order one, so the polynomial divided difference
of $X$ has order at least seven. In the homogeneous term of degree
five for $F$ we may therefore use $e=a$.
At $a=0$ the last two forms require $D_5=D_6=0$.
At $a=1$ and $(z,v_0)\ne0$, rows four through six supply three
independent conditions in two variables, and $F(1)\ne0$ if both
vanish. Hence the local length is $5\cdot5\cdot6$, divided by the
order-two stabilizer of $B$. This leaves $270-75=195$.

\paragraph{Seven further regular charts.}
Here $y,Z,ge,la$ vanish at leading order. Through order $\eta^2$,
use
\[
 (w-a)[(yw+\eta^2 v^2/2)Q+PZ+ge(w-f)]+l(aQ-Z).
 \tag{\sixno{7}}
\]
Indeed $D=a+O(\delta a)+O(\delta y)+O(\delta^2)$ and
$G=e+O(\delta e)+O(\delta y)+O(\delta^2)$ in these charts, as follows by
substitution for $x,j$. The neglected terms have order at least
three. For $Z=\eta^2 Z_1$ the first two equations give
$y/\eta^2=-Z_1$ and $sZ_1=-v^2/2$ at leading order.
Use (\sixno{5}) at the first nonzero order in the remaining rows.
In the following list letters not rescaled in a row denote their
leading values.

To see the lower pivots, impose $y=-Z$, $\eta^2v^2/2=-sZ$ in
the truncated polynomial (\sixno{7}). Its inner cubic sum reduces to
$(ZM+ge)w+Zn-ge f$. Writing $n_i$ for the resulting coefficients
of (\sixno{7}), we have
\[
 n_2=ZM+ge+la,\qquad n_1+(a+f)n_2=Z(n+fM)+la(a-e).
\]
At $w=a$ the exact quotient by $l$ starts with $aQ(a)-Z$.
In G the constant row of (\sixno{7}) starts at order two with
$-l[fA_1(A_1-E_1)+Z_1]$ modulo $gE_1+lA_1$.
In D write $E_1=\lambda Z_1$,
$\lambda=(v/a-u-a^2)/g$. Then
$(2\lambda-1/a^2)Z_1^2=-v^2/2$, with generically nonzero
coefficient. These operations use no division by a vanishing
leading coordinate.

\begin{enumerate}
\item[A1,A2.] Take $l=\eta^2 L,g=\eta^2 G_1$, $ae(a-e)s\ne0$.
For $r\ne0$ use $f=e$ and $r=(a-e)^2$. Otherwise take
$r=Z/(e-f)$ and solve $f=a$. Then
$La=-Z_1(n+fM)/(a-e)$ and $G_1e=-Z_1M-La$.
The two spectra are $(w-a)^2(w-2e+a)P$ and $(w-a)^2(w-e)P$.
Each gives $720/6=120$ in $(a,e,u,v)$.
\item[B.] Take $a=\eta^2 A_1,g=\eta^2G_1$, $f=e$ to first order,
$rl\ne0$. Then $A_1q=Z_1$, $le=q(n+eM)$,
$G_1e=-Z_1M-lA_1$. For $(wP-l)((w-e)^2-r)$ in
$(e,r,u,v,l)$ the primitive relation linear in $l$ has weight
five, giving $720\cdot5/48=75$.
\item[C.] Take $e=\eta^2 E_1,l=\eta^2 L,r=Z/(e-f)$ and $ag\ne0$.
Solve $f=a$, $a^2L=-Z_1(n+aM)$ and $gE_1=-Z_1M-La$.
The spectrum $(w-a)^2(wP+g)$ gives $720/24=30$ in $(a,u,v,g)$.
\item[D.] Take $e=\eta E_1,f=\eta F_1,l=\eta L,Z=\eta Z_1$.
Here $r=a^2$, $Z_1=r(E_1-F_1)$,
$a^2 L=-vZ_1$, $gE_1=-(u+a^2)Z_1-aL$.
Equation (\sixno{6}) yields $Z_1(E_1+F_1)=-v^2/2$, giving two roots.
The spectrum $(w-a)[P(w^2-a^2)+gw]$ gives $2\cdot30=60$.
\item[F.] Take $a=\eta^2 A_1,g=\eta^2G_1,r=\eta^2R_1$ with
$ef(e-f)s\ne0$. Solve $A_1q=Z_1$, $l=fP(f)$ and
$G_1e=-Z_1M-lA_1$. The spectrum
$[wP-fP(f)](w-e)(w-f)$ gives $120$ in $(e,f,u,v)$.
\item[G.] Take $a=\eta A_1,e=\eta E_1,r=\eta^2R_1$ with
$flg\ne0$. In (\sixno{7}) use the constant row and the linear row plus
$f$ times the quadratic row, both divided by $\eta^2$.
This gives $gE_1=-lA_1$,
$-fA_1(A_1-E_1)=Z_1$, $Z_1P(f)+lA_1(A_1-E_1)=0$.
Thus $l=fP(f)$ and $A_1^2(1+l/g)=-Z_1/f$.
The spectrum $w(w-f)[wP-fP(f)+g]$ gives $2\cdot30=60$.
\end{enumerate}
For each displayed spectrum, setting all roots equal to their mean
forces every free coordinate zero. In B the double root of the
quadratic first gives $e=r=0$. In the other cases the displayed
linear factors force the relevant diagonals to vanish, and coefficient
comparison finishes. The remaining pivots are linear or nonzero
quadratic roots as displayed. Function \texttt{normal} in
\texttt{middle.py} tests nonempty open conditions and normal
Jacobians over the rationals, including both roots in D and G.
The different leading conditions distinguish the seven cases.

\paragraph{The chart with $a=e\ne0$.}
Suppose $a^2\ne f^2$ and $lg\ne0$. Take $r=\delta R_1$.
Use (\sixno{6}) divided by $\delta$, the quartic row, $N_*(a)/l$,
$N_*(f)/r$ and the quadratic row. The endpoint quotients are exact
polynomials. Their use is reversible for $lr(a-f)\ne0$.
At leading order $y=0,e=a,g=-l$, and the second endpoint gives
\[
 H=(2a-f)l+(a-f)^2P(f)=0,\qquad
 R_1=-\frac{v^2/2+2la^2}{a^2-f^2}.
\]
The determinant in $(R_1,y,e,l,g)$ is
$a^2(a-f)^2(a+f)(2a-f)$. The numerator of $R_1$ has a
nonzero quadratic term in $v$ after solving for $l$.
Both terms of the primitive relation $H$ have weight five.
The spectrum $(w-a)(w-f)[(w-a)P-2l]$ forces
$a=f=(2a+f)/6=0$ at nilpotence, then $u=v=l=0$.
This gives $720\cdot5/24=150$.

\paragraph{A larger left square.}
Normalize the original first square to $\sigma^4$, substitute
$\sigma$ for $\eta$ in the local coordinates, and set $l=1$.
Put $\rho=\eta/\sigma$, $\sigma=\rho^9 S$, and
\[
 a=\rho^9A,\ e=\rho^9E,\ f=a+e-\rho^{21}K,\quad
 (r,g,u,v,y)=(\rho^6 R,1+\rho^4 G,\rho^2 U,\rho^3 V,\rho^{15}Y).
\]
The middle coordinates give $b,d=\mp\sigma^2v/2+O(\rho^{33})$,
$c=O(\rho^{33})$. Use the top three numerator coefficients and
the right and left endpoint quotients. Removing orders
$15,24,9,21,27$ in $\rho$ respectively gives
\begin{align*}
 Y-RA&=0,\quad S^2V^2/2+RA^2-2(A+E)Y=0,\quad A+E=0,\\
 -AEV-K&=0,\qquad -AE(A-E)-RK=0 .
\end{align*}
Function \texttt{large} checks these expansions and the spectral
limits $(U,V,G,0,R)$. Thus $D_5=0$ gives five roots, and
$E=-A,A=RV/2,K=A^2V,S^2=-R^3/2$ give two nonzero simple
choices. Each has ten lifts by $\eta=\rho^{10}S$.
The four representations of $\sigma$ preserve this chart by the
rescalings of $\rho$ and $S$, giving $5\cdot2\cdot10/4=25$.

Indeed, for each fixed sign choice and simple limiting solution
the analytic equations solve the scaled variables as functions of
$\rho$, with $S(0)\ne0$. The map $\rho\mapsto\rho^{10}S(\rho)$
has local degree ten. For $\zeta^4=1$ the substitution
$\sigma\mapsto\zeta\sigma$ sends
$(\rho,S)\mapsto(\rho/\zeta,\zeta^2 S)$ and fixes
$A,E,K,R,G,U,V,Y$. It describes the same actual edges when
their square roots are transported accordingly. Exactly four such
representations occur since the first square is $\sigma^4$.
The first square has order $18/5$.
In the other charts of this block type its order is at least four. The interior-triple subtotal is $955$.

\sixsubsection{The moving curve of two triples}
From now on write the diagonal as $(a,b,c,d,e,f)$ and squares
as $(1,h,t,g,r)$. Use block polynomials $P,Q$, numerators $A,B$,
$U=(w-a)(w-b)-1,V=(w-e)(w-f)-r$. Exactly
\[
 \chi=PQ-tUV,\quad N=AQ+BP+tD,\quad
 D=(c-d)UV-(a-b)V-r(e-f)U.
\]
For the left triple use $(a,b,c)=(m+x+y,m-2x,m+x-y)$,
$P=w^3-3mw^2+uw+v$ and $Y=[w]A$. Then
\begin{align*}
 J=1+h&=3m^2-3x^2-y^2-u,\\
 P(m)&=2x(x^2-y^2)+Jx-(2-J)y,\quad Y=(6-3J)x+Jy,\\
 A&=Y(w-m-x)+(2-J)y^2+3Jyx.
\end{align*}
Thus $m,u,v,Y$ are local coordinates. For the right block replace
$m,1,h$ by $-m,g,r$ with $J=g+r$ and corresponding $2g,6g$.
Use $R=[w]B$.
The limiting actual edges on the moving curve are
$[a_0:\pm\iota a_0:0:b_0:\pm\iota b_0]$, $\iota^2=-1$.
Each of the four lines carries arbitrary binary forms $d_i$.
On $a_0=1$ put $W=b_0^2$. For the general rows assume
$W\ne0,-1$ and exclude the other endpoint as well.
Each single-line count is multiplied by $4\cdot2/32=1/4$.
Use $P=w^3-sw^2+uw+v,Q=w^3+sw^2+jw+k$ at scale $\eta$,
$s=3m$ in the scaled variables.

In the moving calculations $(a_0,b_0)$ carry the actual signs.
For a fixed pair of internal sign ratios, the chart $a_0=1$
retains $b_0$, so $b_0$ and $-b_0$ are counted by the equations,
including when the two choices give different perturbation values.
The unused bridge sign gives a factor two. The four lines intersect
only at excluded endpoints. For the fixed ratio $W=-1$ we instead
take both values of $b_0$ on each line separately, and again both
bridge signs. On a moving source of dimension $q$ cut by $q$
spectral conditions, independent evaluation at each point off
$a_0=b_0=0$ makes the universal zero set smooth over the smooth
part of that source in the incidence sense. In particular, a
proper sublocus of smaller dimension is avoided for general
parameters. The same argument applies to the two conditions (\sixno{1})
by varying $d_4,d_5$ independently. It is applied separately on
each line in the common parameter space.

\paragraph{First-order slopes.}
Give $Y,R$ order one, $t=\eta^6T$.
The numerator starts with
$Y(w-m-Y/6)Q+R(w+m-R/(6W))P$.
The two highest rows give $R=-Y,Y=8sW/(W+1)$ for $Y\ne0$.
The distinct linear factors yield
\[
 P=(w-d-s)S,\quad Q=(w-d+s)S,\quad S=w^2+dw+e,\quad
 (3d+2s)a_0^2+(3d-2s)b_0^2=0 .
\]
The spectrum is $PQ+WT$ so row six determines $T$.
The last constraint is primitive linear in $d,s$.
At $a_0=b_0=0$ the squared-quadratic test or dimension excludes
solutions for rows two through five. Elsewhere independent evaluations
avoid all exceptional ratios and give $T\ne0$. The weights of
$(s,d,e,z,a_0,b_0)$ are $1,1,2,1,1,1$, giving
$3\cdot120/2=180$ per line, hence $45$.

\paragraph{Fifth-order slopes and an eighth-order bridge.}
Take $t=\eta^8T$ and $Y,R$ of order five. Set
$p=P(m),q=Q(-m),\Delta=j-u,L=-4s^2-3\Delta,M=-4s^2+3\Delta$.
The initial numerator is
\[
 [Y(w-m)+p^2/2]Q+[R(w+m)+q^2/(2W)]P-2mWT .
\]
Its high rows give $R=-Y$, $p^2/(2Y)=L/(6s)$,
$q^2/(2WY)=M/(6s)$, so together with the linear row we require
\[
 H=2s(k-v)-2s^2(j+u)-\Delta^2=0,\quad
 J_0=b_0^2p^2M-a_0^2q^2L=0 .
\]
The constant determines $T$, nonzero generically by coprimality of
$P,Q$. Match $PQ$ in all five rows. The weights
$1,2,3,2,3,1,1,1$ on $(s,u,v,j,k,z,a_0,b_0)$ give
$4\cdot10\cdot720/36=800$. At $a_0=b_0=0$ the constraint $H$
still lowers the dimension for $z\ne0$, and $z=0$ forces all zero.

The component $s=\Delta=0$ has normal determinant
$6(k-v)(b_0^2v^2+a_0^2k^2)$, generally nonzero.
Remove its $720/18=40$ points. On $s\ne0$ eliminate $k$ by $H$.
The functions $p,q$ are monic linear in $v$ with nonidentical constant
terms, and $L,M$ cannot both vanish. Thus simultaneous vanishing of
$p^2M,q^2L$ costs at least two conditions, even allowing the free
ratio $[a_0:b_0]$. A single vanishing drops the base dimension
without gaining a free ratio. Otherwise two simple ratios lie over
the generic base, and every component there dominates that base.
Varying $v$ avoids common roots of $P,Q$ since $Q-P$ is independent
of $v$ and nonconstant. The $v^2$ coefficient in $J_0$ excludes a
forced $W=-1$. This contributes $(800-40)/4=190$.

For instance the linear factors after division by $Y$ have
constant terms $-s-\Delta/(2s)$ and $-s+\Delta/(2s)$,
with slopes $1,-1$, respectively. The linear row becomes
$H/(2s)$. On $H=0$ one has
$q-p=4s^3/27+2s(j+u)/3+\Delta^2/(2s)$, so the two monic
linear functions of $v$ have no common divisor.

\paragraph{The special ratio $W=-1$.}
Return to unscaled coefficients. Put $\eta=\delta^2$,
\[
 \tfrac12(u+j)=\delta^4 A_0,\quad j-u=\delta^5B_0,\quad
 \tfrac12(v+k)=\delta^6 C_0,\quad \tfrac12(v-k)=\delta^5 V_0 ,
\]
$m=\delta^5 M$ and $(Y,R,t)=\delta^{10}(Y_0,R_0,T)$.
Before division replace rows of $N_i=[w^i]N$ by
\[
 N_2-\delta^4A_0N_4,\qquad N_1-\delta^4A_0N_3 .
\]
This triangular operation removes the order-fourteen terms.
The two high rows at order ten determine $R_0=-Y_0$ and
$V_0^2(1+1/W)=0$. At $V_0\ne0$ the latter fixes $W=-1$.
The block half-differences both start at $-\delta^5 V_0/2$,
excluding reflection. The coefficients of $D$ of degrees zero and
two start at $\delta^5(2M,-4M-V_0)$.
The remaining rows at order fifteen, checked from the original
continuants in \texttt{jets.py}, are
\begin{align*}
 -2V_0Y_0+V_0^2B_0/2&=0,\qquad -V_0^3+2MT=0,\\
 Y_0B_0+3MV_0^2+T(-4M-V_0)&=0 .
\end{align*}
The spectral rows give
$(2A_0,2C_0,A_0^2,2A_0C_0+B_0V_0)=(D_2,D_3,D_4,D_5)$
and $T=-V_0^2$ from the constant at order ten.
Thus $D_4-D_2^2/4$ has four simple roots with $B_0V_0\ne0$,
and $M=-V_0/2,Y_0=V_0B_0/4,B_0^2=10V_0^2$ give four
simple choices each. This fixed-square chart uses $16/32$, giving
$4\cdot4/2=8$.

\paragraph{Two more rows with sixth-order bridge.}
Now $m=\eta^3 M$, $t=\eta^6T$. At scale $\eta$ both cubics have
zero quadratic coefficient. In both cases below $j=u$, so
\[
 u=D_2/2,\quad v+k=D_3,\quad
 D_4=u^2,\quad D_5=uD_3,\quad WT=D_6-vk .
\]
There are $4\cdot5=20$ transverse bases on each projective plane
$[a_0:b_0:z]$ by (\sixno{1}). The vertex is excluded by $c$, and
$d_4,d_5$ avoid exceptional rulings.

For slopes of order three the quartic, quadratic and linear rows of
$N(\eta w)$ at order seven give $R=-Y,j=u,k=v$ with $Y\ne0$.
The cubic row and the constant row minus $v$ times the cubic row,
at order nine after imposing these three equations, give
\begin{align*}
 4MY+(1+1/W)(v^2/2-Y^2/6)&=0,\\
 -6MYv+T[-2WM-2(W+1)Y/3]&=0 .
\end{align*}
Thus $vY^3+3WTY^2-3v^3Y-WTv^2=0$ has three nonzero simple
roots generically, as witnessed at $v=WT=1$. This gives $20\cdot3/4=15$.

For slopes scaled by $\eta^5$ put $I=v^2/2,J'=k^2/(2W)$.
The initial numerator is $(Yw+I)Q+(Rw+J')P-2WMT$.
Hence $R=-Y,I+J'=0,Y\Delta=0,Y(k-v)+I\Delta=0$ and
$I(k-v)=2WMT$, with $\Delta=j-u$.
There are two choices from $k^2=-Wv^2,v+k=D_3$ with $vk(k-v)\ne0$.
Eliminate $Y=-I\Delta/(k-v)$ to leave $\Delta^2$ times a unit.
At $\Delta=0$ all other equations have invertible linearization
by the base calculation and $WT\ne0$. Each isolated cluster has
length two, giving $20\cdot2\cdot2/4=20$.

Indeed, writing $s_0=v+k$, the equation $k^2+Wv^2=0$
at fixed $s_0$ has derivative $2(Wv-k)$ in $v$, a unit for
$vk\ne0$ and $W\ne-1$. The sum $j+u$, $s_0$, $T$, $M$ and
the two moving base coordinates are then obtained by the spectral
and constant rows at $\Delta=0$. After these implicit eliminations
the remaining equation is $-I\Delta^2/(k-v)=0$ in the one
variable $\Delta$, giving the asserted length also when the
spectral targets vary with the base.
These two rows differ by $k=v$ versus $k\ne v$, and differ from
the earlier ones by bridge order or slope. The subtotal is $278$.

\sixsubsection{Ordinary endpoint with a vanishing leading bridge or slope}
At the endpoint with squares $(1,-1,0,0,0)$ take the original right
diagonals to be $\eta(d,e,f)$ and right squares $\eta^2(g,r)$.
At scale $\eta$ set
\[
 m=-(d+e+f)/3,\quad P=w^3-3mw^2+uw+v,\quad V=(w-e)(w-f)-r,
 \quad Q=(w-d)V-g(w-f).
\]
Write $X=g(d-e),Z=r(e-f)$, $B=X(w-f)+Z(w-d)$ and
$U_0=P(m)^2/2$. Let $t=\eta^4 T$ and the original left slope
be $\eta^3 Y$. With $\delta=\eta^2$ the exact scaled equations are
\begin{align*}
 \chi_*&=PQ+TV-\delta T R_*V,\\
 N_*&=AQ+PB+T[(d-m-4x)V+Z+\delta((c-d)V-Z)R_*],
\end{align*}
where $R_*=(w-a)(w-b)$ in scaled diagonals. Indeed the scaled
left square is $1/\delta$. The scaled left coordinates obey
$x=\delta Y/6+O(\delta^2)$,
$y=-\delta P(m)/2+O(\delta^2)$ and $A=Y(w-m)+O(\delta)$.
When $Y=\delta Y_1$ this gives
$A=\delta(Y_1(w-m)+U_0)+O(\delta^2)$.

First take $T=\delta T_1,Y=\delta Y_1$ and $B=\delta B_0$
at leading order. After division by $\delta$ one has
\[
 [Y_1(w-m)+U_0]Q+PB_0+T_1D_0=0,\qquad
 D_0=(d-m)V+Z,\quad \chi_0=PQ .
 \tag{\sixno{8}}
\]
All four types below are disjoint by the leading bridge and right
block data. Their exact auxiliary tests are in \texttt{endpoint.py}.

At this endpoint normalize the first actual edge to one. The second
edge has limiting value $\pm\iota$, and the last three edges each
have two signs after the common base change. The reversed endpoint
is distinct, so the multiplier for every endpoint calculation is
$2\cdot 2\cdot 2^3/32=1$. All right-block directions below have the
same limiting zero right block for a fixed choice of the second edge.
Consequently their spectral evaluations are constant in those
directions at $\eta=0$. At each signed endpoint the coefficients of
the powers of the normalized edge in the five forms vary independently.
The inverse images of the required dense opens intersect even with
the same $c_j$ and forms for all endpoints.

\paragraph{Nonconstant reflected right block.}
At $f=d,r=g$ with $X\ne0$, use $(f-d,r-g)$ of order $\delta$
to prescribe the two coefficients of $B_0$, by its slope and value
at $d$. Let $Q$ have roots $d,\beta,\gamma$,
$e=\beta+\gamma-d,g=-(d-\beta)(d-\gamma)/2$.
The residues of $D_0/Q$ in that order are
\[
 A_d=(4d-e)/3,\quad A_\beta=\frac{(e-m)(\beta-e)}{2(\beta-\gamma)},
 \quad A_\gamma=\frac{(e-m)(\gamma-e)}{2(\gamma-\beta)}.
\]
The last two generally differ. The quadratic coefficient of the
remainder modulo $P$ vanishes precisely when
\[
 W=A_dP(\beta)P(\gamma)+P(d)(A_\beta P(\gamma)+A_\gamma P(\beta))=0 .
\]
The apparent denominator cancels, giving weight seven. Over
$\QQ(d,\beta,\gamma)$, homogenizing in $u,v$ gives a rank-three
quadratic in $P(d),P(\beta),P(\gamma)$, independent coordinates by
Vandermonde and $d+\beta+\gamma-3m\ne0$ generically. It is primitive
since the $v^2$ coefficient is $d-m$ and the $u^2$ coefficient
at $d=m$ is $-6dg$. This proves absolute irreducibility by the
same argument over $\CC$. Consequently one may avoid repeated roots,
common roots and $P(m)=0$. If the remainder were proportional to
$w-m$, then
$\lambda(w-m)Q-D_0=\lambda(w+5m)P$.
At $-5m$ this determines $\lambda$ and then $P$, missing the
general point of the conic. Thus (\sixno{8}) determines $Y_1,T_1,B_0$
with $T_1\ne0$. In the six root coordinates with trace removed
nilpotence forces all zero. The root cover is unramified at simple
roots and finite everywhere. Divide by $3!$ and $2!$ for the
unneeded orderings to obtain $720\cdot7/12=420$.

Equivalently, work directly in $(d,\beta,\gamma,u,v)$ with weights
$1,1,1,2,3$ and divide only by $2$ for the exchange of $\beta,\gamma$.
Indeed, modulo $P$, the leading coefficient of the inverse of
$w-\xi$ is $-1/P(\xi)$. Thus $W=0$ sets the quadratic coefficient
of $D_0/Q$ modulo $P$ to zero, with a unit multiplier.
On that hypersurface the two remaining coefficients solve for
$Y_1,T_1$ since the remainder is generically independent of $w-m$.
Polynomial division then recovers $B_0$ uniquely.
This gives the same length $720\cdot7/(6\cdot2)$ directly.

\paragraph{Constant right diagonal.}
Take $d=e=f=-m$ initially, $S=g+r$, and
$X=\eta x_1,Z=-\eta x_1+\delta y_1$.
Then $Q=(w+m)((w+m)^2-S)$,
$B_0=y_1(w+m)+x_1^2(1/g-1/r)$ and
$D_0=-2m((w+m)^2-r)$. For $\beta,\gamma=-m\pm\sqrt S$,
the same quadratic remainder condition is
\[
 2rP(\beta)P(\gamma)+gP(-m)(P(\beta)+P(\gamma))=0 .
\]
It determines $g,r$ with their sum. Subsequent linear equations
give $Y_1,y_1,x_1^2,T_1$. At $m=S=1,P=w^3-3w^2+1$ one gets
$g=19/46,r=27/46,x_1^2=4617/22816,T_1=23/62$ with full rank.
Nilpotence of $PQ$ forces $m,u,v,S=0$. The two signs of $x_1$
give $2\cdot720/12=120$.

\paragraph{One shared root.}
Set $X=\delta X_1,Z=\delta Z_1$ and choose a common root $\rho$
of $Q,V$. Write $P=(w-\rho)S+p$,
$S=w^2+(\rho-3m)w+h_0$. Then (\sixno{8}) at $\rho$ is $pB_0(\rho)=0$.
For $p=0$ divide (\sixno{8}) by $w-\rho$, giving four linear equations
on $Y_1,X_1,Z_1,T_1$ with $B_0=X_1(w-f)+Z_1(w-d)$.
Use the three cases
\[
\begin{array}{c|c|c|r}
\text{conditions}&\rho&\text{free coordinates}&\text{count}\\\hline
d=e,\ r=0&f&d,f,g,h_0&180\\
g=0,\ e=f&V=(w-\rho)(w-\sigma)&d,\rho,\sigma,h_0&360\\
g=r=0&f&d,e,f,h_0&360
\end{array}
\]
The normal variables $(d-e,r),(g,e-f),(g,r)$ respectively give
$X,Z$ with invertible derivatives. For $(d,e,f,g,r,\rho,h_0)$
take $(2,2,5,3,0,5,4),(2,4,4,0,9,7,4),(2,4,5,0,0,5,4)$.
At each, the linear system is invertible,
$X_1Z_1T_1B_0(\rho)\ne0$, and the gcd has degree one. Thus the
chosen root is distinguished even in the second case.
Nilpotence requires $\rho=0,S=Q/(w-\rho)=w^2$, forcing all free
coordinates zero. The weight products $4,2,2$ give $900$ in total.

The omitted normal direction $p$ has pivot $B_0(\rho)$ in the
evaluation row, whose other normal derivatives vanish at $p=0$.
One may choose $\rho$ as the nearby simple root of $V$ on the
middle stratum, and use $f$ on the other two strata. These choices
are local coordinates or functions of the coordinates off the
limiting stratum as well. The division by $w-\rho$ here concerns
the initial system. For the deformed system take the evaluation
and the four coefficients of the quotient with remainder, an
invertible row operation.

\paragraph{Nonvanishing bridge at order four.}
Take $T\ne0,Y=\delta Y_1$ and
$(X,Z,d-m)=\delta(X_1,Z_1,D_1)$.
Since $x=O(\delta^2)$ and $c-d=O(\delta)$, division by $\delta$
leaves
\[
 [Y_1(w-m)+U_0]Q+P[X_1(w-f)+Z_1(w-m)]+T(D_1V+Z_1)=0 ,
 \quad\chi_0=PQ+TV .
\]
The high rows give $Y_1=-X_1-Z_1,(5m+f)X_1+6mZ_1=U_0$.
The following three loci admit the stated normal coordinates by
the nonzero diagonal differences or squares.
\begin{enumerate}
\item $d=e=m,r=0,f=-5m,g\ne0$. Evaluation at $f$ gives
$T=6mP(-5m)$. The free coordinates $m,u,v,g$ give $60$.
\item $d=m,g=0,e=f=-2m,r\ne0$. At $\beta,\gamma=-2m\pm L$,
$L^2=r$, evaluation gives
$T(P(\beta)+P(\gamma))=6mP(\beta)P(\gamma)$ and
$1+X_1/Z_1=3m(P(\beta)-P(\gamma))/(L(P(\beta)+P(\gamma)))$.
The weight-seven relation in $m,u,v,r,T$ is primitive linear in
$T$ since the two monic linear factors in $v$ are distinct and
their sum is not divisible by $m$. This gives $720\cdot7/48=105$.
\item $d=m,g=r=0,f=-4m-e$ with distinct right diagonals.
One obtains $T=(m-f)P(f)$ and
$X_1/Z_1=((m-e)P(e)-T)/((e-f)P(e))$.
The coordinates $m,e,u,v$ give $120$.
\end{enumerate}
In each case the remaining equations are linear once $T$ is fixed.
The function \texttt{weak} checks the full five-row normal determinant
and $X_1Z_1T\ne0$ at $m=1,P=w^3-3w^2+2w+3$ with
$(e,f,g,r)=(1,-5,2,0),(-2,-2,0,1),(3,-7,0,0)$ respectively.
Nilpotence first forces $m=0$ by the factor $w+5m$ in the first
case or $V$ in the others, then all remaining free coordinates
zero by coefficient comparison. This gives $285$ and completes
the subtotal $420+120+900+285=1725$.

\sixsubsection{Other endpoint scales}
Fix $\sigma^3=\eta$, $\rho=\eta/\sigma=\sigma^2$.
First scale right diagonals by $\sigma$ and squares by $\sigma^2$,
denoting the resulting quantities by hats. Use left mean $\eta M$
and slope $\eta Y$, so at scale $\eta$ the left numerator divided
by $\eta^2$ tends to $Y(w-L)$ with $L=M+Y/6$.
In the right coordinates impose
\[
 \widehat Q(w)=w^3+3\rho M w^2+\rho^2 j w+\rho^3 k,\qquad
 \widehat B(w)=R(w-\rho D).
\]
Thus at scale $\eta$ the right numerator divided by $\eta^2$ is
$R(w-D)$. The nilpotent triple calculation gives five simple
directions $(a_1,-a_1-c_1,c_1)$ with numerator constant zero, each
with three nonzero amplitudes for any $R\ne0$. The coefficient map
is locally invertible there. In the two singleton directions
$\rho D$ differs from the isolated end diagonal by a multiple of its
weak square, by the numerator formula. Since $\widehat Q'(0)$
vanishes at the base,
$\widehat Q(\rho D)=\rho^3 Q(D)$ is that square times a unit whose
limit is the difference of the end diagonals. Hence the weak square
is of exact order $\rho^3$ in the hat coordinates on $Q(D)\ne0$.
The high numerator row gives $R=-Y$.

\begin{enumerate}
\item For the three directions with both squares nonzero use
$t=\eta^6T/\sigma^2$. Then
$V(\eta w)/\sigma^2\to V_0\ne0$ by consecutive continuants.
The leading system is
$(w-L)Q=(w-D)P,\ \chi_0=PQ+V_0T$.
For $L\ne D$ solve
$P=(w-L)S,Q=(w-D)S$ with
$S=w^2+(L+D)w/2+q$, $M=(L-D)/6,Y=5L+D$.
The squared-quadratic test in $(L,D,q,V_0T)$ gives
$3\cdot3\cdot60=540$.
\item For $a_1=0$ use $t=\eta^4T$. Then
$V(\eta w)/\eta^2$ tends to the quotient $S$ of $Q$ by $w-D$,
since $d/\eta=D+O(\rho^2)$ and the weak square term contributes
only the remainder. Also $r(e-f)/\eta\to R$ in original variables.
The equation becomes $(w-L)Q-(w-D)P=T$.
Write $K=Q(D)\ne0$. Evaluation and division give
\[
 T=(D-L)K,\quad P=(w-L)S+K,\quad Q=(w-D)S+K .
\]
Here $S$ is as above. The spectrum $PQ+TS=P^2-(D-L)(w-L)S^2$
is (\sixno{4}) with relabelled variables. The sole base costs $20$.
This gives $3(120-20)=300$.
\item For $c_1=0$ use $t=\eta^5T/\sigma$. Now
$V(\eta w)/(\sigma\eta)\to a_1(w-D)$.
The equation $(w-L)Q=(w-D)P$ with $Q(D)\ne0$ gives $L=D,P=Q$
and $M=0$. The spectrum $P^2+a_1T(w-D)$ gives four roots
as in KI, with $Q(D)\ne0$ generally by $D_6$.
Thus this row gives $3\cdot4=12$.
\end{enumerate}
The three amplitudes are distinct after $\sigma$ has been fixed.
In these three cases the limiting direction of the right block
distinguishes them, and at least one right diagonal has order $\sigma$.

For clarity, let $h$ denote the isolated diagonal in hat coordinates,
$h'$ the opposite end and $b$ the weak square. The numerator root
satisfies $\rho D-h\in(b)$ since the slope is a unit.
We have $\widehat Q(h)=(h'-h)b$, so the limiting quotient
$\widehat Q(\rho D)/b$ is $h'-h$ at the base. In the near case
$\widehat Q=(w-h)\widehat V-b(w-h')$. Thus
$\widehat V(\rho w)/\rho^2$ equals the monic quotient of $Q(w)$ by
$w-h/\rho$ plus $b/\rho^2=O(\rho)$. In the far case
$\widehat V(\rho w)/\rho\to a_1(w-D)$.
The bridge term in $N(\eta w)/\eta^5$ therefore tends to
$0,TR,0$ in the three cases, respectively.

In fact, divide $Q$ by $w-D$ with remainder $K$ in all three cases.
After $R=-Y$, evaluation of the numerator gives
$(D-L)K=0$, $T$ or $0$, respectively, and division gives
$P=(w-L)S+K$. Trace fixes $[w]S=(L+D)/2$ and $6M=L-D$.
Thus the eliminated rows have unit pivots on the indicated opens.
In the near case, the base in the chart $D=1$ has $L=q=K=1$.
Put $\Delta=1-L$, $A=[w]P$, $B=P(0)$. The spectral polynomial is
$P^2-\Delta(w-L)S^2$ with
$P=w^3+\Delta w^2/2+Aw+B$.
The Jacobian of rows two, three and six in $(A,B,\Delta)$ has
determinant $4$ at the base. With spectral targets $D_i(z,v_0)$,
the first two of these rows give $A=D_2/2+O(\Delta)$ and
$B=D_3/2+O(\Delta)$. The last row reads
$B^2+\Delta L q^2=D_6$, hence $\Delta\in(z,v_0)^6$.
The two residual initial forms are exactly (\sixno{1}), which accounts for
the entire subtraction at this point.

\paragraph{A right square of order $4/3$.}
The following direct substitution also avoids a singular coefficient
map at the zero triple. Put $s^3=\eta$ and use diagonal triples
$(m+x+y,m-2x,m+x-y)$ and $(-m+x'+y',-m-2x',-m+x'-y')$.
Set
\begin{align*}
 (m,x,y)&=(s^9M,s^{15}L,s^9h_0),\quad
 (x',y')=(s^9X+s^{11}q,s^7H),\\
 H&=6Gn,\quad X=jn,\quad
 (b_1,\ldots,b_5)=(1,-1-s^6u,s^{14}T,s^4G,-s^4G-s^6j).
\end{align*}
At $G\ne0$ these are coordinates for fixed $s\ne0$.
Write $Y=6L-uh_0,R=6Gq+3jX,v=-2h_0,I=v^2/2,J=2GH^2$.
File \texttt{fourthirds.py} expands the full recurrence. The numerator
rows in descending order start at orders $15,18,21,24,27$ in $s$
and give
\[
 Y+R=I+J=Yj+Ru+TH=Rv+Ij+Ju=Jv-GT(2M-4X)=0 .
\]
The spectral coefficients are $(u+j,v,uj,vj,W)$ where $W=GT$.
Thus $D_5^2-D_2D_3D_5+D_3^2D_4=0$ gives ten simple roots in $z$,
since $D_3=0$ would force $D_5=0$ and elsewhere the $d_4$ derivative
is nonzero. One may avoid $W(j-u)=0$. Solve
\[
 Y=v(j-u)/2,\quad H=-v(j-u)^2G/(2W),\quad
 G^3=-W^2/(j-u)^4 .
\]
The remaining rows determine $T,n,q,L,M$ by unit pivots.
The three choices for $G$ give $30$ more points. The square
$b_4$ has order four in $s$, compared with two or eight in the
three preceding charts and at least six in the ordinary charts.
The subtotal is $540+300+12+30=882$.

\sixsubsection{Ordinary endpoint with both leading terms nonzero}
Return to the start of the ordinary endpoint calculation, now with
$grYT\ne0$. The leading system is
\begin{align*}
 N_0&=Y(w-m)Q+P[X(w-f)+Z(w-d)]+T[(d-m)V+Z]=0,\\
 \chi_0&=PQ+TV,\qquad C_i=[w^{6-i}]\chi_0 .
\end{align*}
First specialize the spectral target to
$w^6+w^3+z^4w^2+w+z^6+3$.
For $m\ne0$ divide each coordinate by its weight power of $m$,
so the mean becomes one. Put $\mu=1/m,\lambda=z/m$.
In the normalized coordinates we require
\[
 (C_2,C_3,C_4,C_5,C_6)=(0,\mu^3,\lambda^4,\mu^5,\lambda^6+3\mu^6).
\]

\paragraph{Finite $z$.}
File \texttt{open.json} gives three coefficient lists in ascending
order modulo $32749$, a monic polynomial of degree $546$ in $d$
and two residue classes $f,s_0$. File \texttt{modular.py} checks
squarefreeness, reconstructs candidate coordinates and verifies the
five original numerator and five spectral rows. For reproducibility,
write $Q=w^3+3w^2+qw+c$ and set
\begin{align*}
 e&=-3-d-f,\quad K=(d+3+2f)(d+5),\quad J=(2d+3+f)(f+5),\\
 Q_0(w)&=2w^3+6w^2-3w+15+s_0,\quad R_0(w)=w+d+4,\\
 h_0&=-\frac{KQ_0(f)+JQ_0(d)}{KR_0(f)+JR_0(d)},\quad
 q=(h_0-3)/2,\quad c=((d+4)h_0+15+s_0)/2,\\
 u&=9-q,\quad v=s_0-c+3q-3u,\quad
 g=Q(d)/(f-d),\quad r=Q(f)/(d-f),\\
 Y&=Q(d)(2d+3+f)/(d+5),\qquad T=-Yh_0/(d-1).
\end{align*}
Recover $\mu=C_3^2/C_5$, $\lambda^2=(C_6-3\mu^6)/C_4$.
The verifier checks every denominator and $grYT\mu\lambda^2$ for
invertibility. It differentiates the ten original normalized equations
in $d,e,g,r,u,v,Y,T,\mu,\lambda^2$, with $f$ determined only by
trace. Unit pivots certify invertibility over the whole quotient
algebra. Each of the $546$ distinct $d$ values thus lifts, and both
square roots give distinct original coordinates since $\mu\ne0$.
This gives $1092$ transverse solutions with finite nonzero $z$.

\paragraph{Solutions arriving from infinity.}
Add $\tau z^5 w$ to the same target and now normalize by $z$. Put $u_0=1/z$. The required coefficients become
$(0,u_0^3,1,u_0^5+\tau,1+3u_0^6)$.
On $grYT\ne0$ put $k=(m-d)/Y,l=Z/Y$,
$\alpha=(1+l)/g,\beta=l/r$. The highest numerator row gives
$X+Z=-Y$ and hence
\[
 m=Y(3k-2\alpha+\beta)/6,\quad d=m-kY,\quad
 e=d+\alpha Y,\quad f=e-\beta Y .
\]
Putting $Q=w^3+3mw^2+qw+c$, the remaining numerator equations
after removal of powers of $Y$ become
\begin{align*}
 J&=2k+(l-1)\alpha-l\beta=0,\\
 u&=q+12m^2-kT,\qquad
 v=c-mq-5mu-kT(d+3m),\\
 R&=m(c+5v)+kTV(0)-Tl=0 .
\end{align*}
Use these analytic extensions at $Y=0$, with $S=g+r$. At
$Y=u_0=\tau=0$, rows $C_2,R,C_4,C_6$ solve in order for
$k,l,T,r$, giving $T=1+S^2,r=-1/T,k=-2S/T,l=-kr$.
Multiplying $J$ by $-gT^4$ leaves
\[
 W=1+4S+4S^3+18S^4+16S^6+5S^8 .
\]
The odd coefficients are divisible by $Y$. At these bases their
quotients are
\[
 B_3=2Sk-4S\alpha+2-4kr,\qquad
 B_5=4(k-\alpha)/3+(S^2-1)k .
\]
Function \texttt{extra} checks the identities and that $W$ is
coprime to its derivative, all denominators and $B_3B_5$.
Set $\tau=\delta^3,Y=\delta^3 y,u_0=\delta v_0$.
The two remaining equations after division by $\delta^3$ give
$yB_3=v_0^3,yB_5=1$ at zero. There are three nonzero transverse
roots per base. The lifted $Y$ is nonzero so the coordinate changes
are reversible. These $24$ solutions have $z$ tending to infinity
as $\delta\to0$, whereas the previous $1092$ stay bounded.
Fix a sufficiently small nonzero $\delta$ first. Only then pass to
general coefficients and lift in $\eta$. The contribution is
$1092+24=1116$.

To justify the change of characteristic, take one finite extension
of $\mathbb F_{32749}$ splitting the certificate and both square
roots at every point. Over the unramified extension of the
$32749$-adic integers with this residue field, the unit Jacobians
give distinct lifts by Hensel's lemma. The lifted points belong
to the zero-dimensional smooth locus of a square system over
$\QQ$, so their coordinates are algebraic. A common embedding
of the resulting number field in $\CC$ preserves their
distinctness and the unit conditions.

For the second calculation, after the highest row and trace, set
$E_2=q+12m^2-kT-u$ and $E_1=c-mq-5mu-kT(d+3m)-v$.
The exact identity
\[
 N_0=Y\bigl(YJP+E_2w^2+E_1w-R\bigr)
\]
justifies every division on $Y\ne0$. At $Y=0$ the equations
$C_2=0$, $R=0$ give $kT=-2S$, $l=-kr$. The next two even
coefficients reduce to $T-S^2$ and $-rT$, so the four normal
pivots are units. Simplicity of $W$ supplies the fifth pivot.
After the substitution involving $\delta$, the last two rows
have nonsingular Jacobian in $(y,v_0)$ since $B_5v_0^2\ne0$.
Choose a common small nonzero $\delta$ so that these solutions and
the bounded solutions have disjoint $z$-ranges. Take the ordered $1116$-fold fibre product of the initial
system over the common parameter space and remove the diagonals,
the forbidden denominators and the singular locus of each fibre
factor. At this tuple the Jacobian in the point variables is block
diagonal with invertible blocks. Hence the projection contains an
analytic neighbourhood of the witness. Its image is constructible,
so it contains a dense Zariski open. Only this joint lower bound
is used. No partition by boundedness of $z$ is asserted over that open.

\sixsection{Conclusion and verification boundary}

\paragraph{Separation in the original variables.}
Here are explicit tests for overlaps. Row numbers refer to the
ledger in path order. For squares we use orders in $\eta$, not in
an auxiliary root of $\eta$. At a limiting projective point first
record whether the entire diagonal vanishes, and then cut at the
zero limiting squares. A non-palindromic block word and its reverse
are distinct. Once oriented, the following tests distinguish rows
within every repeated word. They are tests on actual solutions
after choosing the same local projective section on both sides.
\begin{itemize}
\item For nonzero diagonals, the sorted bridge orders for
rows 2--6 are $(4,4)$, $(4,4)$, $(1,11/2)$, $(2/3,17/3)$, $(11/3,11/3)$.
In the first two rows the pair traces divided by $\eta$ are
respectively distinct and all zero at the limit. In rows 7 and 8
the third diagonal has order at least one and exactly $1/4$,
respectively. In rows 9 and 10 the limiting constant term of the
triple numerator is nonzero and zero, respectively.
\item For rows 17--25, subtract the interior triple mean as in
the chart. The respective orders of the first, fourth and fifth
squares, in order, are
$(4,4,2)$, $(6,6,2)$, $(6,6,4)$, $(4,6,2)$, $(6,4,4)$,
$(5,4,2)$, $(4,4,4)$, $(4,6,4)$ and $(4,4,4)$.
In the repeated entry the scaled first diagonal tends to a nonzero
value in row 23 and to zero in row 25. In row 26 the first square has order $18/5$.
\item For rows 27--31 use the order of the middle square and
that of the actual left numerator slope. The pairs are
$(6,1)$, $(8,5)$, $(5,5)$, $(6,3)$, $(6,\ge5)$. In particular one does not
need a nonzero limiting slope in row 31.
\item At the endpoint, rows 36--39 have orders of the fourth and
fifth squares $(2/3,2/3)$, $(8/3,2/3)$, $(2/3,8/3)$, $(4/3,4/3)$.
In the ordinary charts both orders are at least two. There the
bridge has order six in rows 32--34 and four in rows 35, 40
and 41. In rows 32--33 both scaled right squares are nonzero,
and the right diagonal is respectively nonconstant and constant
at the scaled limit. In each of rows 34 and 35 the respective
patterns for the two scaled right squares are
$(\ne0,0)$, $(0,\ne0)$, $(0,0)$. In the combined last two rows
both are nonzero, with left slope of order three. Only at the
common witness do we use the bounded and escaping $z$ tests.
Thereafter we retain the distinct tuple, with no assertion that
the two sets of roots can be followed separately around loops.
\end{itemize}
A difference of leading data persists on sufficiently small
disjoint neighbourhoods in the indicated scaled variables.
For a single row the inverse local coordinates recover those data,
subject to the explicitly counted root or ordering choices. In
particular, taking a common root of the external parameter fixes
its value once for all. It does not divide the count of distinct
coordinate values. A root of a nonzero function of the point gives redundant
representations when all choices preserve the chart. In the stated
normalizations these equations are $s^2=P_{3:4}(0)$ at a small end,
$s^4=-B b_2$ in cancellation and $\sigma^4=b_1$ for the larger
left square. They account for the divisors $2,4,4$ independently
of actual edge signs. The length-two cluster in row 31 is counted
by local algebra, without claiming two distinct supports.

\paragraph{The degree bound.}
The zero-diagonal limits have ordered block patterns $(1,5)$,
$(1,3,1,1)$, $(3,3)$ and $(3,1,1,1)$ or their reversals.
The moving lines exclude their endpoints. At an ordinary endpoint
the order-four bridge and order-three slope first distinguish the
three cases of a vanishing bridge, a vanishing slope only, or neither
vanishing in these scales. The right leading squares, diagonal
equalities and the scales specified above then separate all subcases.
For nonzero diagonal limits the patterns are $(4,2),(2,2,2)$,
$(2,1,1,2),(3,3),(2,1,3),(1,2,3),(1,2,2,1),(1,2,1,2)$ and
$(1,1,2,2)$ or their reversals. In the repeated $(3,3)$ pattern
the common numerator constant distinguishes the moving curve from
II. For each fixed base and sign choice it suffices that evaluation
there be surjective. Pulling the corresponding finitely many dense
open sets back to the common parameter space requires no simultaneous
interpolation of independently assigned values. For the affine points
the nonvanishing of all energy differences between representatives
likewise gives a constructible condition containing an analytic open
set. Thus the counts give simultaneous disjoint lower bounds at
infinity. No classification of all possible escaping solutions is
required. For $C_6$ the generic labelled nonfixed count, we obtain
\[
 10710\le C_6\le 25830-10140-
 (24+955+278+1725+882+1116)=10710 .
\]
This proves the theorem and forces equality in the retained degree
bound and the total loss $15120$. The sum uses no residue vanishing
or assumption on the number of points per energy beyond reversal.

The directory \texttt{reproduction/six} contains the affine and
finite-field certificates, exact auxiliary computations and the
41-row arithmetic ledger. The scripts verify algebraic identities,
ranks, open-set witnesses and integer inequalities. The projective
intersections, genericity, local conservation and pairwise separation
arguments are mathematical parts of the proof above.
\clearpage\sixsection*{Local contributions in ledger order}
Contributions are lower bounds normalized by $32$. Rows 40 and 41 split one witness as $\delta\to0$. Only their sum is used for general parameters.
Orientation and edge signs are included.
The division by reversal on the affine fibre is separate.
\begin{center}\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.04}
\begin{tabular}{rlllr}\toprule
Row & Blocks & Chart & Computation & Loss\\\midrule
1 & 42 & isolated four-block & $12\cdot 3\cdot 2\cdot 720/(1\cdot 2\cdot 2\cdot 6)$ & 2160\\
2 & 222 & distinct traces & $3\cdot 3\cdot 5\cdot 6\cdot (1+8/5+1+1)$ & 1242\\
3 & 222 & zero traces & $3\cdot 3\cdot 5\cdot 3$ & 135\\
4 & 222 & small end, unequal & $6\cdot 2\cdot 4\cdot 720/(2\cdot 24)$ & 720\\
5 & 222 & small end, equal & $3\cdot 2\cdot 6\cdot 720/(2\cdot 24)$ & 540\\
6 & 222 & cancellation & $9\cdot 3\cdot 12/4$ & 81\\
7 & 2112 & ordinary middle & $2\cdot (720/12-4\cdot 5)$ & 80\\
8 & 2112 & large middle & $3\cdot 4\cdot 720/16$ & 540\\
9 & 33 & nonzero numerator constant & $(2\cdot 3\cdot 2\cdot 3\cdot 3\cdot 4-4\cdot 6-4\cdot 2)\cdot 4\cdot 5\cdot 2/32$ & 500\\
10 & 33 & II & $3\cdot 3\cdot 3\cdot 720/12$ & 1620\\
11 & 213 & JI & $2\cdot 3\cdot 3\cdot (720/6-4\cdot 5)$ & 1800\\
12 & 123 & KI & $2\cdot 3\cdot 3\cdot 4$ & 72\\
13 & 1221 & KK & $2\cdot 10$ & 20\\
14 & 1212 & KJ & $2\cdot 3\cdot 3\cdot 4\cdot 5$ & 360\\
15 & 1122 & adjacent end singletons & $3\cdot 2\cdot 720/16$ & 270\\
\midrule
16 & 15 & five-block & $8\cdot 3\cdot 2\cdot 16/32$ & 24\\
17 & 1311 & nonzero Z & $(720\cdot 3/8-5\cdot 5\cdot 6/2)\cdot 2\cdot 16/32$ & 195\\
18 & 1311 & A1 & $720/6$ & 120\\
19 & 1311 & A2 & $720/6$ & 120\\
20 & 1311 & B & $720\cdot 5/48$ & 75\\
21 & 1311 & C & $720/24$ & 30\\
22 & 1311 & D & $2\cdot 720/24$ & 60\\
23 & 1311 & $a=e$ nonzero & $720\cdot 5/24$ & 150\\
24 & 1311 & F & $720/6$ & 120\\
25 & 1311 & G & $2\cdot 720/24$ & 60\\
26 & 1311 & large left square & $5\cdot 2\cdot 10/4$ & 25\\
27 & 33 & first-order slope & $3\cdot 2\cdot 3\cdot 4\cdot 5\cdot 4\cdot 2/(2\cdot 32)$ & 45\\
28 & 33 & eighth-order bridge & $(4\cdot 10\cdot 720/36-720/18)\cdot 4\cdot 2/32$ & 190\\
29 & 33 & special ratio & $4\cdot 4\cdot 16/32$ & 8\\
30 & 33 & third-order slope & $4\cdot 5\cdot 3\cdot 4\cdot 2/32$ & 15\\
31 & 33 & double cluster & $4\cdot 5\cdot 2\cdot 2\cdot 4\cdot 2/32$ & 20\\
32 & 3111 & reflected right & $720\cdot 7/(6\cdot 2)$ & 420\\
33 & 3111 & constant right & $2\cdot 720/12$ & 120\\
34 & 3111 & shared root & $720/4+720/2+720/2$ & 900\\
35 & 3111 & weak right & $720/12+720\cdot 7/48+720/6$ & 285\\
36 & 3111 & two internal squares & $3\cdot 3\cdot 720/12$ & 540\\
37 & 3111 & near singleton & $3\cdot (720/6-4\cdot 5)$ & 300\\
38 & 3111 & far singleton & $3\cdot 4$ & 12\\
39 & 3111 & four-thirds square & $10\cdot 3$ & 30\\
40 & 3111 & finite $z$ & $546\cdot 2$ & 1092\\
41 & 3111 & unbounded $z$ & $8\cdot 3$ & 24\\
\bottomrule
\end{tabular}\end{center}
Rows 1--15 contribute $10140$ and rows 16--41 contribute $4980$.

\clearpage
\raggedright
\par\medskip\noindent{\small\textbf{Author contributions and AI use.} Zhonghan Wang directed the research, set the objectives and verification criteria, reviewed the arguments and results, and takes responsibility for the paper. OpenAI ChatGPT and Codex assisted with proof development and verification, literature checks, programming, computational verification and drafting. Google Gemini provided a separate review of selected mathematical arguments.\par}
\bibliographystyle{plain}
\bibliography{references}
\end{document}